\PassOptionsToPackage{hyperfootnotes=false}{hyperref}
\IfFileExists{stix.sty}{}{\RequirePackage{fix-cm}}
\documentclass[a4paper,fleqn]{cas-sc}
\IfFileExists{stix.sty}{%
  \ifdefined\pdfmapfile\pdfmapfile{=stix.map}\fi
}{\usepackage{mathptmx}}
\IfFileExists{t1lmss.fd}{}{}
\IfFileExists{t1lmtt.fd}{\renewcommand{\ttdefault}{lmtt}}{\renewcommand{\ttdefault}{pcr}}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools,amsthm}
\usepackage{microtype,needspace}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\usepackage{bookmark}
\hypersetup{bookmarksnumbered,bookmarksdepth=3,pdfdisplaydoctitle,pdflinkmargin=0pt,
    pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type V: Branching spaces, the Kac--Wakimoto conjecture and finiteness of cosets},pdfauthor={Yang Shen},
    pdfsubject={Vertex operator algebras},pdfkeywords={Coset vertex operator algebra, Affine Lie algebra, Branching function, Kac-Wakimoto conjecture, Commutant, Conformal extension, Braided fusion category}}
\ExplSyntaxOn
\keys_set:nn { stm / mktitle } { nologo = true }
\cs_set:Npn \__first_footerline: { \mbox{} }
\cs_set_eq:NN \JournalPrintOrcid \printorcid
\RenewDocumentCommand \printorcid { }
  { \seq_if_empty:NF \g_stm_orcid_seq { \JournalPrintOrcid } }
\RenewDocumentEnvironment { Abstract } { o }
  {
    \par\noindent
    \box_use:N \g_stm_key_box
    \hfill
    \begin{minipage}[t]{.65\textwidth}
    \noindent\IfNoValueTF{#1}{\abstractname}{#1}\par
    \vskip -4pt
    \noindent\rule{\linewidth}{.2pt}\par
    \footnotesize
    \setlength{\mathindent}{0pt}
    \setlength{\abovedisplayskip}{4pt}
    \setlength{\belowdisplayskip}{4pt}
    \setlength{\abovedisplayshortskip}{3pt}
    \setlength{\belowdisplayshortskip}{3pt}
    \setlength{\parindent}{1.5em}
    \ignorespaces
  }
  { \par\end{minipage}\par }
\ExplSyntaxOff
\AtBeginDocument{%
 \setlength{\bibsep}{3pt plus 1pt minus 1pt}}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\reserveheading}[1]{%
  \BeforeBeginEnvironment{#1}{\if@nobreak\else\Needspace{5\baselineskip}\fi}}
\forcsvlist{\reserveheading}{theorem,proposition,lemma,corollary,definition,example,remark}
\makeatother
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathbb H}
\newcommand{\vac}{\mathbf 1}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}
\newcommand{\sh}{\mathsf S}

\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\bigo}{\mathcal O}
\newcommand{\proj}{\operatorname{pr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\e}{\varepsilon}
\newcommand{\duals}{\C[\e]/(\e^2)}

\newcommand{\compref}[3]{\href{https://hexagonmath.org/pdf/2612.07761v2\#page=#2}{#3}}
\begin{document}

\shorttitle{V: Branching spaces, the Kac--Wakimoto conjecture and finiteness of cosets}
\shortauthors{Y. Shen}
\title[mode=title]{Finiteness and deformation rigidity\texorpdfstring{\\}{ }%
of regular vertex operator algebras of CFT type}
\title[mode=sub,size=\Large,color=black]{V: Branching spaces, the Kac--Wakimoto conjecture and finiteness of cosets}
\author[1]{Yang Shen}
\cormark[1]
\ead{2411837@tongji.edu.cn}
\affiliation[1]{organization={School of Mathematical Sciences, Tongji University},
  addressline={1239 Siping Road},city={Shanghai},postcode={200092},country={China}}
\cortext[cor1]{Corresponding author}

\begin{abstract}
Let $U\subseteq H$ be a graded inclusion of regular vertex operator algebras of CFT type and $A=\operatorname{Com}_H(U)$. For simple modules $U^i,H^j$ the branching spaces $L_i^j=\operatorname{Hom}_U(U^i,H^j)$ are finite direct sums of simple $A$-modules. Put $a=h_{\min}(H)-h_{\min}(U)$, where $h_{\min}$ is the least conformal weight among simple modules. For the inversion matrices on the complete one-point functions, with $*$ denoting conjugate transpose, we prove
\[
 P_{ji}=\dim(L_i^j)_a,\qquad
 L_i^j\ne0\quad\Longleftrightarrow\quad (S_H P S_U^*)_{ji}>0 .
\]
For inclusions of semisimple Lie algebras at positive integral affine levels this proves the Kac--Wakimoto conjecture with multiplicities. The set of isomorphism classes of simple constituents across all $L_i^j$ and the difference $\delta_A=c_{\rm eff}(H)-c_{\rm eff}(U)$ depend only on $A$. A family of these cosets is finite up to isomorphism exactly when $\delta_A$ and the number of distinct constituents are bounded above. We do not assume that $A$ is regular or that every simple $A$-module occurs. We also prove regularity when there are at most three distinct constituents.
\end{abstract}

\begin{keywords}
Coset vertex operator algebra \sep
Affine Lie algebra \sep
Branching function \sep
Kac--Wakimoto conjecture \sep
Commutant \sep
Conformal extension \sep
Braided fusion category
\MSC[2020]{17B69, 17B67, 18M20, 81T40}
\end{keywords}
\maketitle
\hypersetup{pdfauthor={Yang Shen},pdfsubject={Vertex operator algebras},
  pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type V: Branching spaces, the Kac--Wakimoto conjecture and finiteness of cosets},pdfkeywords={Coset vertex operator algebra, Affine Lie algebra, Branching function, Kac-Wakimoto conjecture, Commutant, Conformal extension, Braided fusion category}}

\bookmark[dest=Doc-Start,level=0]{Selected results}
\newcommand{\resultbookmark}[2]{%
  \bookmark[dest=\getrefbykeydefault{#1}{anchor}{Doc-Start},level=1]%
    {\getrefnumber{#1}\space #2}}
\resultbookmark{thm:relativeintro}{The finiteness criterion for cosets}
\resultbookmark{thm:varysource}{Embeddings with varying source}
\resultbookmark{thm:relbranch}{Simple constituents of branching spaces}
\resultbookmark{thm:kw}{The nonvanishing criterion}
\resultbookmark{cor:affinekw}{The affine Kac-Wakimoto conjecture}
\resultbookmark{thm:cosfinite}{Finiteness for a strongly rational ambient algebra}
\resultbookmark{thm:relativeall}{The general case and reconstruction}
\resultbookmark{thm:branchorbit}{The category on the branching labels}
\resultbookmark{cor:lowbranch}{Regularity for small numbers of labels}
\resultbookmark{cor:branchcoeff}{Asymptotics of branching coefficients}
\resultbookmark{cor:coslist}{Computing cosets and branching spaces}
\resultbookmark{thm:fiblist}{Effective enumeration with prescribed factors}
\resultbookmark{cor:effectivegenus}{Effective classification within a genus}
\bookmarksetup{startatroot}

\section{Introduction}\label{sec:cosintro}

Given a graded inclusion $U\subseteq H$ of vertex operator algebras (VOAs), which simple $U$-modules occur in a given simple $H$-module? The transformation law for branching functions predicts a first coefficient at the other cusp. A positive coefficient guarantees occurrence. A vanishing coefficient leaves open the possibility of a nonzero branching space of smaller growth. We rule this out for regular VOAs of CFT type and use the growth calculation to count the possible commutants.

\subsection{Branching and nonvanishing}

We work over $\C$. CFT type means nonnegative integral grading with $V_0=\C\vac$. A regular VOA is one for which every weak module is a direct sum of irreducible ordinary modules. A regular VOA of CFT type is simple, rational and $C_2$-cofinite \cite{ABD,SY}. If it is self-contragredient, we call it strongly rational. A graded inclusion preserves the vacuum, the products and the grading. Write $L_V(n)=(\omega_V)_{n+1}$, $T_V=L_V(-1)$. For such an inclusion we put
\[
          \operatorname{Com}_H(U)
             =\{v\in H\mid u_jv=0\ \text{for all }u\in U,\ j\ge0\}.
\] We allow $\omega_U\ne\omega_H$. When both VOAs are of CFT type and $U$ is regular, the difference $\omega_H-\omega_U$ gives a conformal vector on the coset $A=\operatorname{Com}_H(U)$ by \compref{prop:semiconf}{228}{Proposition~III.3.2}.

Assume for now that $H$ and $U$ are regular of CFT type. Let $U^i$ and $H^j$ run over the respective simple modules up to isomorphism, with $0$ denoting the vacuum label in each list. The multiplicity space $L_i^j=\operatorname{Hom}_U(U^i,H^j)$ is an $A$-module. Its grading is that for the difference of the two conformal vectors. Write $r(V)$ for the number of simple modules, $h_{\min}(V)$ for their least conformal weight and $c_{\rm eff}(V)=c(V)-24h_{\min}(V)$. Set
\[
 a=h_{\min}(H)-h_{\min}(U),\quad P_{ji}=\dim(L_i^j)_a .
\]
Let $S_H,S_U$ act by inversion on the complete one-point functions, and let $*$ denote conjugate transpose. Then \cref{thm:kw} gives
\[
 L_i^j\ne0
 \quad\Longleftrightarrow\quad (S_H P S_U^*)_{ji}>0 .
\]
For inclusions of semisimple Lie algebras at positive integral affine levels and the induced levels, $a=0$. The right-hand side gives the sum in the Kac--Wakimoto conjecture \cite[Conjecture 2.5]{KW}. Positivity is asserted for the sum with multiplicities. Individual summands can be negative. We discuss the distinction and the relation to \cite{XKW,DRXCos} after \cref{cor:affinekw}.

The proof uses ambient fields on finitely many levels to separate the simple constituents (\cref{thm:relbranch}). Each constituent has graded dimension comparable to the same quotient of characters (\cref{prop:branchgrowth}). Consequently no constituent can have a smaller leading exponential. This part of the argument does not use a category of local modules.

\subsection{Counting the cosets}

\begin{theorem}\label{thm:relativeintro}
Let $U\subseteq H$ be a graded vertex algebra inclusion of regular VOAs of CFT type and let $A=\operatorname{Com}_H(U)$ with conformal vector $\omega_H-\omega_U$. For simple modules $H^j,U^i$ put $L_i^j=\operatorname{Hom}_U(U^i,H^j)$.
Each $L_i^j$ is a finite direct sum of simple $A$-modules. Let $r_A$ count the isomorphism classes of simple $A$-modules occurring in at least one $L_i^j$, as $H^j$ and $U^i$ run through all simple modules of $H$ and $U$. Both this set of isomorphism classes and the number
\[
                  \delta_A=c_{\rm eff}(H)-c_{\rm eff}(U)
\]
depend only on $A$. For any family of these cosets the following are equivalent.
\begin{enumerate}
\item There are only finitely many VOA isomorphism classes of cosets.
\item Both $r_A$ and $\delta_A$ are bounded above.
\end{enumerate}
For self-contragredient cosets we may replace $\delta_A$ by $c(A)$.
\end{theorem}

Tensoring $U$ and $H$ with the same regular VOA leaves the coset unchanged. In particular the two ambient charges and ranks can grow without bound. For $U=\C\vac$, the theorem recovers the effective central charge criterion of \compref{thm:regular}{45}{Theorem~I.6.1}. At the opposite extreme, when $U$ is conformal in $H$, the coset has conformal vector zero and is the vacuum line.

For mutual commutants in a strongly rational $H$, McRae \cite[Theorems 6.10 and 6.11]{McR} proves a transformation formula and strong rationality under $C_2$-cofiniteness of the coset. We first prove complete reducibility on the branching spaces using the action of the ambient fields on finitely many levels. For this step $U$ must be regular of CFT type, but any simple ordinary module of any ambient VOA of CFT type can be used (\cref{thm:relbranch}\textup{(1)}). For strongly rational $H$, the kernel of coset translation, taken in all the branching spaces, is an algebra object in the product of the two known categories. Its local modules separate the simple constituents. Comparing two expansions of a torus two-point function shows that every local label occurs (\cref{thm:localcos,thm:alllocal}).

This supplies a finite list of simple modules and spaces of intertwining operators intrinsic to the coset (\cref{thm:cosrecover}). At each realized table we vary the coset fields in one inclusion $U\subseteq H$. On each infinitesimal neighborhood, rigidity makes the ambient VOA constant and conjugacy makes the embedding constant. We can then compare the cosets over the function field by the same argument as for \compref{thm:rankintro}{3}{Theorem~I.1.1}. We also give a proof of \cref{thm:cosfinite} using formal curves and projection of differentiation to the coset, which avoids the conjugacy theorem. A simultaneous change of conformal vectors gives the general case (\cref{thm:relativeall}).

\subsection{Regularity and applications}

The number $r_A$ counts only the constituents that actually occur. We do not assume that the branching spaces exhaust all simple $A$-modules. In particular the finiteness criterion precedes any test of $C_2$-cofiniteness of $A$. We give such tests using the subcategory generated by the constituents of $H$ over $U$ and the category carried by the branching spaces. For example, $r_A\le3$ suffices for regularity (\cref{cor:lowbranch}). For the criteria using solvability or tensor factors see \cref{thm:solvcoset,thm:twocoset}.

For a VOA $V$ we use $Y(v,z)=\sum_m v_m z^{-m-1}$, $q=e^{2\pi i\tau}$, $o(v)=v_{\wt v-1}$ for homogeneous $v$ and $R_V=V/\operatorname{span}\{u_{-2}v\}$. We extend $o$ linearly. On simple modules we use subscripts for conformal weights and $V^i(m)$ for level $m$, of weight $h_i+m$ if the lowest weight is $h_i$. A VOA of CFT type is positive if every nonvacuum simple module has strictly positive lowest weight. The intertwining operators in $\mathcal I_{ij}^k(V)$ have inputs of labels $i,j$ and output of label $k$. We write $F(V)=\sum_i(\operatorname{FPdim}V^i)^2$ for a regular $V$ of CFT type.

For the nonvanishing theorem one may start in \cref{sec:coset} and proceed through \cref{cor:affinekw}. When the embedding varies, \cref{thm:varysource} bounds the number of orbits and \cref{thm:reverse} gives an application to gluing. For \cref{thm:relativeintro} we combine the reconstruction in \cref{sec:intrinsic} with the simultaneous change of conformal vectors in \cref{thm:relativeall}. In \cref{sec:cosalg,sec:products} we apply the regularity criteria to the calculation of cosets and to the recognition of tensor factors. The resulting enumeration \cref{thm:fiblist} specifies the allowed factors and the bounds required on them.

\emph{Relation to the preprint.}
This article gives the proofs of Theorem~1.6, results~26.8--26.14 and 26.23--26.24, and Sections~28--29 of the author's preprint \cite{Parent}. We use the rigidity and family arguments of article~I \cite{ShenI}, trace estimates and reconstruction from article~II \cite{ShenII}, the original grading and conformal extensions from article~III \cite{ShenIII}, and the embedding and enumeration theorems of article~IV \cite{ShenIV}. A Roman prefix gives the article number in this series. The reference uses the statement and numbering of that article. In the standalone PDF the link locates the related argument in \cite{Parent}, where some bounds and hypotheses differ.

For the coefficient estimate \eqref{eq:branchpolar} we give an explicit error bound for each simple constituent, using the unit norm of a row of the modular matrix. We also use the smaller reconstruction bounds of article~II in the recovery of cosets.

\section{Embeddings with varying source and applications to gluing}\label{sec:varying}

\subsection{Allowing the source to vary}\label{sec:varysource}

For a fixed source, \compref{thm:embedding}{232}{Theorem~IV.3.5} gives finitely many orbits of graded embeddings. We now vary the source and count the images together with their conformal vectors. We allow arbitrary mode indices in the generation hypothesis.

\begin{theorem}\label{thm:varysource}
Let $H$ be a $\Z$-graded vertex algebra with finite-dimensional graded pieces. Let $G$ be the group generated by the $\exp(u_0)$ for $u\in H_1$. For any collection of regular graded vertex subalgebras $U$ of CFT type in $H$, the following are equivalent.
\begin{enumerate}
\item The pairs $(U,\omega_U)$ meet only finitely many $G$-orbits.
\item There is a common $n$ such that each $U$ is generated as a vertex algebra by $U_{\le n}$.
\end{enumerate}
In particular neither the central charges nor the numbers of simple modules have to be specified. No double commutant hypothesis is needed.
\end{theorem}

\begin{proof}
Each regular $U$ is $C_2$-cofinite and hence finitely generated, giving the necessity. Assume \textup{(2)}, enlarging $n$ to at least two. We may fix the dimensions in degrees $0,\ldots,n$. A point $(U_0,\ldots,U_n)$ determines $U$ by generation. It also determines $\omega_U$. Indeed two conformal vectors giving the grading differ by a vector of weight two with modes $0,1$ zero, which vanishes by \compref{lem:zeromode}{80}{Lemma~I.8.3}\textup{(1)} (the vacuum algebra is immediate). Thus we need only consider subspaces.

In the product of Grassmannians of subspaces $W_i\subseteq H_i$ of the chosen dimensions impose $W_0=\C\vac$ and the following condition. Every word formed from the $W_i$ and the vacuum by taking modes, with output degree $0\le j\le n$, must have value in $W_j$. Allow all bracketings, indices and intermediate degrees. Each word imposes closed equations on the tautological bundles. The resulting scheme $Z$ is of finite type by Noetherianity. It is $G$-stable and contains all the points under consideration.

\emph{Lifting the inclusion.}
A tangent vector at $(U_i)_i$ gives direct summands $\widetilde W_i\subseteq H_i\otimes D$ lifting $U_i$, where $D=\duals$. Let $B$ be the graded vertex subalgebra over $D$ that they generate. Its reduction in $H$ is $U$ by generation. Moreover $B_i=\widetilde W_i$ for $0\le i\le n$ by the word conditions.

The kernel of $B\to U$ lies in $\e H$, so it is square-zero. By \compref{thm:reglift}{379}{Theorem~I.B.8} this surjection has a graded vertex algebra section $s:U\to B$ over $\C$. Viewed in $H\otimes D$, the section and the constant inclusion are two graded lifts of $U\hookrightarrow H$. The conjugacy assertion of the same theorem gives $u\in H_1$ such that
\[
                      s(a)=\exp(\e u_0)a=a+\e u_0a .
\]
In the indicated degrees $s(U_i)$ spans $\widetilde W_i$ over $D$ by reduction modulo $\e$ and Nakayama's lemma. The original Grassmannian tangent vector is therefore
\[
           U_i\longrightarrow H_i/U_i,\qquad a\longmapsto u_0a+U_i
                         \qquad(0\le i\le n).
\]
No assertion about freeness of $B$ in higher degrees is needed.

In Grassmannian charts the differential of $u\mapsto\exp(u_0)(W_i)_i$ is algebraic in the $W_i$. It is given by restriction of $u_0$ to $W_i$ followed by projection to $H_i/W_i$. We have just verified \compref{eq:orbitrank}{232}{(IV.3.2)} at every point we wish to count. Apply \compref{lem:orbitrank}{232}{Lemma~IV.3.4} to $Z$.
\end{proof}

\subsection{The possible central charges in a fixed target}\label{sec:chargeid}

The argument of \cref{thm:varysource} does not bound the charges directly. We now show that the corrected charges belong to a finite set even without a generation bound. We use the idempotent equation in degree two, as in the study of semi-conformal vectors \cite[Section 2]{CL}. Here the target need not have a conformal vector, and its grading can have negative degrees.
For each regular $U$ of CFT type choose $a\in U_1$ with $2a_1 x=L_U(1)x$ for all $x\in U_1$. As in \compref{eq:correction}{46}{(I.6.1)} set
\[
     \Omega=\omega_U+T_Ua,\qquad \sigma=\exp(2\pi i a_0).
\]
The order of $\sigma$ is at most two and $(U^\sigma,\Omega)$ is strongly rational. We call its central charge the corrected charge of $U$.

\begin{lemma}\label[lemma]{lem:chargeid}
Let $H\ne0$ be a $\Z$-graded vertex algebra with finite-dimensional graded pieces. Consider the affine scheme of pairs $(p,c_p)\in H_2\times\C$ defined by
\begin{equation}\label{eq:chargeid}
              p_1p=2p,\qquad p_3p=(c_p/2)\vac .
\end{equation}
The values of $c_p$ at points where its differential on the tangent space is zero form a finite set. This finite set contains the corrected charge $c(U^\sigma,\Omega)$ in \compref{eq:correction}{46}{(I.6.1)} for every regular graded vertex subalgebra $U$ of CFT type in $H$. From the two indicated products and the vacuum over the algebraic numbers this finite set is computable.
\end{lemma}

\begin{proof}
The zero differential condition says that the row for $dc_p$ belongs to the row space of the Jacobian in \eqref{eq:chargeid}. It is constructible by matrix ranks. On each smooth irreducible locally closed piece of this set the function has zero differential and is therefore constant, in characteristic zero. This proves finiteness, and elimination gives the assertion about computation.

\emph{A retraction respecting translation.}
We may assume $U\ne\C\vac$, since $(0,0)$ satisfies the zero differential condition. Put $T'=T_H-(\omega_U)_0$. It is a derivation killing $U$ and therefore commutes with every $U$-mode. We use $H/T'H$ as in \compref{eq:onetranslation}{228}{(III.3.1)}. The argument there needs only the translation on $H$. Here $H$ can have negative degrees, so we first check that the vacuum survives in the quotient. We claim $U\cap T'H=0$. Otherwise simplicity and commutation with the $U$-action would give $T'v=\vac$ for some $v\in H_{-1}$. For each nonzero $u_j\in U_j$ this would give
\[
          v_{-1}^{\,j}u_j\in H_0,\qquad
          (T')^j v_{-1}^{\,j}u_j=j!u_j,\qquad
          (T')^{j+1}v_{-1}^{\,j}u_j=0 ,
\]
since $T'$ is a derivation killing $U$. There are arbitrarily large such $j$, by injectivity of translation in positive weights. These vectors would be linearly independent in $H_0$.

Thus $U$ embeds in the weak $U$-module $H/T'H$. By regularity it has a $U$-linear retraction there, which we can take graded by passing to the degree-zero component. Composition with the quotient gives a map $\pi\colon H\to U$ respecting translation, since $T_H$ acts on the quotient by $(\omega_U)_0$. In particular
\[
        \pi(a_jv)=a_j\pi(v),\qquad \pi(v_ja)=\pi(v)_ja
                 \qquad (a\in U,\ v\in H),
\]
the second identity by skew symmetry, since $\pi$ respects translation.

\emph{Evaluating the differential.}
Set $p=\Omega$ in $U_2$. We have $p_2 U_1=0$ by the choice $2a_1x=L_U(1)x$ before \compref{eq:correction}{46}{(I.6.1)}. Let $(y,\gamma)$ be tangent to \eqref{eq:chargeid} at this point and put $z=\pi(y)$. Project both linearized equations to $U$. Since $T_H U_0=0$ and negative degrees of $U$ vanish, skew symmetry gives
\[
          2z=2p_1z-T_H p_2z,\qquad
                     (\gamma/2)\vac=2p_3z .
\]
Apply $p_3$ to the first equation. The Virasoro relations give $p_3p_1z=2p_3z$, since $p_1$ kills $U_0$. Also $p_3T_Hp_2z=3p_2^2z=0$. Hence $p_3z=0$ and $\gamma=0$.
\end{proof}

\begin{corollary}\label[corollary]{cor:subalgebras}
For any collection of regular graded vertex subalgebras $U$ of CFT type in a fixed $\Z$-graded vertex algebra $H$ with finite-dimensional graded pieces, the two conditions in \cref{thm:varysource} are also equivalent to an upper bound on the numbers $r(U)$ of inequivalent simple modules. In particular for a VOA $H$ of CFT type a rank bound alone gives finitely many $\Aut(H)$-orbits, with the conformal vectors.

If $H$ is a $C_2$-cofinite VOA of CFT type, every such subalgebra $U$ satisfies
\[
                            c_{\rm eff}(U)\le c_{\rm eff}(H).
\]
\end{corollary}

\begin{proof}
By \cref{lem:chargeid} the strongly rational VOAs $(U^\sigma,\Omega)$ have only finitely many possible central charges. Their ranks are at most $4r(U)$ by \compref{prop:regreduction}{46}{Proposition~I.6.2}. Apply \compref{thm:rankintro}{3}{Theorem~I.1.1}. Their effective central charges, which equal those of the original $U$, are therefore bounded. Now use \compref{thm:regular}{45}{Theorem~I.6.1} for the possible sources and \compref{thm:embedding}{232}{Theorem~IV.3.5} for each source. The converse follows from invariance of the rank. In a VOA of CFT type every $u\in H_1$ satisfies $u_0\omega_H=0$ by skew symmetry.

Write $\chi_V(\tau)=\tr_V q^{L_V(0)-c(V)/24}$. For the last assertion compare the two graded dimensions in each weight. The vacuum character of $U$ has the growth in \compref{eq:effgrowth}{47}{(I.6.3)}. The character of $H$ is a finite sum of simple characters, even if $H$ is nonsimple. Indeed every nonzero subquotient of the adjoint module has a nonzero space at one of the finitely many simple lowest weights by Zhu's correspondence. The sum of the dimensions at those weights bounds the length. By \compref{eq:poltr}{40}{(I.5.8)} with inversion,
\[
 \limsup_{t\downarrow0}t\log\chi_H(it/(2\pi))
                         \le\pi^2 c_{\rm eff}(H)/6 .
\]
The polynomial factors and the different normalizations of the two characters do not affect the comparison. This proves the inequality.
\end{proof}

\subsection{A test in weights one and two}\label{sec:mixed}

We give a sufficient condition that uses neither a rank bound nor generators. Let $H$ be a VOA of CFT type and $U$ a regular graded vertex subalgebra of CFT type. Suppose
\[
       A=\operatorname{Com}_H(U),\qquad U=\operatorname{Com}_H(A).
\]
Put $e=\omega_U$, $f=\omega_H-e$, $T_e=e_0$, $T_f=f_0$. By \compref{prop:semiconf}{228}{Proposition~III.3.2} and regularity we can write
\[
           H=\bigoplus_i M^i\otimes N^i,\qquad M^0=U,
\]
with pairwise inequivalent simple $U$-modules $M^i$ and multiplicity spaces $N^i$. The $e$-modes act on the first factor and the $f$-modes on the second. Since $e_1$ and $L_H(0)$ are commuting diagonalizable operators, $H$ has bidegrees for $e_1,f_1$, with $H_{\alpha,\beta}=\bigoplus_i M^i_\alpha\otimes N^i_\beta\subset H_{\alpha+\beta}$. The Lie algebras $\mathfrak u=U_1$ and $\mathfrak a=A_1$ act by zero modes, preserving both degrees and commuting with both translations. Put
\begin{equation}\label{eq:mixed}
   J_e=\left(\frac{H_{1,1}}{T_e H_{0,1}+T_f H_{1,0}}\right)^{
                                     \mathfrak u\oplus\mathfrak a}.
\end{equation}
For instance, if $H_1=0$ this simply tests the eigenspace of $e_1$ with eigenvalue one on $H_2$.

\begin{theorem}\label{thm:mixed}
In a fixed $H$ as above the number of $\Aut(H)$-orbits of such pairs $(U,e)$ with $J_e=0$ is at most
\[
                  (m+1)^2\max(2,m)^d,\qquad
                     m=\dim H_1,\quad d=\dim H_2 .
\]
Write $T_M=L_M(-1)$ for module translation. For $J_e=0$ it suffices that one of $\mathfrak u,\mathfrak a$ have zero center and that every nonvacuum simple $U$-module $M$ occurring in $H$ satisfy
\begin{equation}\label{eq:nomixed}
                     (M_1/T_M M_0)^{\mathfrak u}=0 .
\end{equation}
If no nonvacuum simple $U$-module has integral lowest weight, both \eqref{eq:nomixed} and the double commutant condition are automatic.
\end{theorem}

\begin{proof}
In $H_2$ impose $e_1e=2e$ and $L_H(1)e=0$. Stratify by the two ranks of $T_e,T_f$ from $H_1$ to $H_2$. At a point under consideration, the tangent space to this stratum modulo the infinitesimal actions from $H_1$ injects into $J_e$.

Indeed for a tangent vector $y$ the derivative of the idempotent equation gives $e_1y\equiv y\bmod T_H H_1$. Take its class modulo $T_H H_1+T_e H_1$. This subspace is stable under $e_1$ by $[e_1,T_H]=[e_1,T_e]=T_e$. Its quotient in eigenvalue one is precisely the quotient in \eqref{eq:mixed}, since $T_H=T_e+T_f$. By \compref{prop:semiconf}{228}{Proposition~III.3.2} the kernels of $T_f,T_e$ on $H_1$ are $\mathfrak u,\mathfrak a$, respectively, using \compref{eq:vactrans}{55}{(I.7.1)} for $T_e$. For $u$ in either kernel we have $y_0 u$ in the image of the corresponding map, by the tangent equation for constant rank. Indeed the derivative of a constant-rank map induces the zero map from its kernel to its cokernel, as one sees by reducing a maximal invertible minor to the identity. As $u_0 y\equiv-y_0 u\bmod T_H H_1$, the class belongs to $J_e$.

Conversely the classes of infinitesimal actions vanish by $u_0e\equiv-T_e u\bmod T_H H_1$. If the class of $y$ is zero, subtracting such an action leaves $T_H v$ with $v\in H_1$. The remaining vector is killed by $L_H(1)$, so $2v=0$. This proves injectivity.

When $J_e=0$ the vectors $u_0 e$ span the tangent space of the stratum. Thus \compref{lem:orbitrank}{232}{Lemma~IV.3.4} applied to $u\mapsto\exp(u_0)e$ gives at most one orbit per component. The vector $e$ determines $U=\ker T_f$. There are at most $(m+1)^2$ strata. Each is open in a set defined by equations of degrees at most $D=\max(2,m)$, including the minors for the rank bounds. Such a set has at most $D^d$ irreducible components by B\'ezout. Indeed when intersecting successively with the equations the sum of $\deg(X)D^{\dim X}$ over the components cannot increase.

In the above $U$-decomposition of $H$ the quotient in \eqref{eq:mixed} is the sum of
\[
   (M^i_1/T_e M^i_0)\otimes (N^i_1/T_f N^i_0).
\]
Here the first Lie algebra acts on the first factor and the second on the second factor. In the vacuum sector $M^0=U$, $N^0=A$ and both translations kill the degree-zero lines. The invariants there are precisely the tensor product of the two centers. This proves the sufficient condition. Finally the double commutant is a conformal extension of $U$ with conformal vector $e$ by \compref{prop:semiconf}{228}{Proposition~III.3.2}. Only integral modules can occur in it, and the multiplicity of $U$ is one.
\end{proof}

For strongly rational $H$ we can describe exactly what freedom the centers leave. Use the current form defined by $v_1w=\langle v,w\rangle\vac$. For a nondegenerate abelian space of currents $P$ put $\omega_P=\tfrac12\sum_i (v_i)_{-1}v^i$ for dual bases in $P$.

\begin{corollary}\label[corollary]{cor:centralplanes}
Fix a strongly rational $H$. Let $U$ vary as in \cref{thm:mixed}, with the double commutant condition and \eqref{eq:nomixed} for every nonvacuum summand. We impose no condition on the centers. Write $Z,W$ for the centers of $\mathfrak u,\mathfrak a$, respectively. Then
\[
                     (e-\omega_Z,\ f-\omega_W,\ Z\oplus W,\ \dim Z)
\]
meets only finitely many $\Aut(H)$-orbits, with the same upper bound. Thus, after fixing one of these tuples, the only remaining choice is a nondegenerate subspace of the indicated dimension in $Z\oplus W$. We do not claim that every such choice gives a regular subalgebra.
\end{corollary}

\begin{proof}
The current form is nondegenerate on each of the two subalgebras of currents. Indeed the form of $H$ restricts to the normalized invariant form of the simple $U$, and on the vacuum multiplicity $A$ it is nondegenerate by the $U$-isotypic decomposition and self-duality of $U$. Here self-duality follows already from \compref{prop:semiconf}{228}{Proposition~III.3.2} and the invariant form criterion. Both current algebras are reductive. To see this for either subalgebra $\mathfrak b$, use reductivity of $H_1$ by \cite[Theorem 1]{DMRank}. On its simple factors the current form is a sum of multiples of Killing forms. The ideal $[\mathfrak b,\operatorname{rad}\mathfrak b]$ acts by zero on every simple finite-dimensional $\mathfrak b$-module by Lie's theorem. Taking composition series in the trace forms shows that this ideal is orthogonal to $\mathfrak b$, and it has zero projection to the center of $H_1$. Thus it vanishes. It follows that $Z,W$ are nondegenerate. They are mutually orthogonal since the two algebras commute as vertex algebras.

Let $P$ vary near $Z$ in the Grassmannian of nondegenerate subspaces of $Z\oplus W$ of dimension $\dim Z$, and take $P^\perp$ there. Replace $e,f$ by
\[
          e_P=e-\omega_Z+\omega_P,\qquad
          f_P=f-\omega_W+\omega_{P^\perp}.
\]
These are complementary commuting Virasoro vectors. Indeed $e-\omega_Z,f-\omega_W$ commute with all these currents by the Heisenberg construction, and the two Heisenberg vectors add to $\omega_{Z\oplus W}$. All currents are primary in $H$. The kernels on $H_1$ of $(f_P)_0,(e_P)_0$ contain $[\mathfrak u,\mathfrak u]\oplus P$ and $[\mathfrak a,\mathfrak a]\oplus P^\perp$, respectively. Equality holds on a Zariski open neighborhood by the ranks at $Z$.

The tangent of $P\mapsto e_P$ at $Z$ maps onto $Z\otimes W=J_e$. Indeed the matrix of the derivative of the orthogonal projection for a graph $Z\to W$ has this map and its transpose as the two off-diagonal blocks. In the quadratic expression for $\omega_P$ they give exactly the mixed product of the two currents. By \cref{thm:mixed} and its tangent calculation, adjoining the automorphism action now gives a surjective differential onto the tangent of the rank stratum. The rank of this differential bounds the local dimension from below by the analytic rank theorem, while the tangent dimension bounds it from above. Thus the point is smooth. The image contains a nonempty open subset of its component by constructibility, since $\Aut(H)$ acts algebraically by \compref{cor:autreg}{167}{Corollary~III.2.4}. Throughout this image the tuple in the statement is constant up to conjugacy, by the two kernel equalities. Two such open subsets on one component intersect, which proves the bound.
\end{proof}

\begin{example}\label[example]{ex:mixed}
In $H=V_{\sqrt2\,\Z^2}$ take the lattice subalgebra on the line of $\sqrt2(k,1)$ for $k=1,2,\ldots$. Its commutant is the lattice subalgebra on the perpendicular line, by the Heisenberg decomposition. The two are mutual commutants since both vectors are primitive in the lattice. The rank on either side is $2(k^2+1)$. No nonvacuum module has weight one, since $j^2/(4(k^2+1))=1$ has no integral solution and the only module of lowest weight zero is the vacuum. Here both centers have dimension one and the rank is unbounded. Thus \eqref{eq:nomixed} alone does not give finitely many orbits of $e$.
\end{example}

\subsection{Orthogonal projections onto graded subalgebras}\label{sec:projorbit}

The embedding theorem concerns maps with fixed source. When the basis of the source varies, the orthogonal projection records the image subspace without a choice of coordinates on the source.

\begin{proposition}\label[proposition]{prop:projorbit}
Let $A\subset H$ be a graded inclusion of strongly rational VOAs. Suppose $A$ is generated as a vertex algebra through weight $n\ge2$. In $\End(H_{\le n})$ the projection $P$ onto $A_{\le n}$ orthogonal for the normalized invariant bilinear form of $H$ has Zariski closed orbit under conjugation by $\Aut(H)$.
\end{proposition}

\begin{proof}
By \compref{prop:semiconf}{228}{Proposition~III.3.2} the form restricts to the normalized invariant form of $A$. In particular the projection exists. The group $\Aut(H)$ is algebraic by \compref{cor:autreg}{167}{Corollary~III.2.4}, acting algebraically on each truncation.

Suppose $P(0)$ lies in the closure of this orbit. We may approach it by a holomorphic arc $P(t)$ with $P(t)$ in the orbit for $0<|t|<\delta$. Indeed an orbit is open in its closure. Take a curve through the point meeting this open set, by successive general hyperplane sections through the point on an irreducible component, and normalize a branch there. An isolated point already belongs to the orbit. Along the arc $P(t)$ is self-adjoint, idempotent and of constant rank in each grade.

At a real $t_0$ with $0<t_0<\delta$ choose a translate of the inclusion whose restriction to $A_{\le n}$ is $X(t_0)$ with image $\im P(t_0)$. Transport this map to $t=0$ by the linear differential equation
\begin{equation}\label{eq:projtransport}
                       X'(t)=P'(t)P(t)X(t).
\end{equation}
The coefficients are regular at zero. We have $P(t)X(t)=X(t)$, since $Z=PX-X$ satisfies $Z'=-P'Z$ by $PP'P=0$ and $Z(t_0)=0$. Thus $X'$ is orthogonal to the image and $X$ remains an isometry onto $\im P(t)$.

We check all relations among the generators by pairing words. For each $t\ne0$ choose a translate $A(t)$ of $A$ with $A(t)_{\le n}=\im P(t)$. No continuity of this choice is needed. Evaluate each mode word $w$ in the generators $A_{\le n}$ using $X(t)$, and denote the result by $w(t)$. Then
\[
           w(t)\in A(t),\qquad w'(t)\in A(t)^\perp .
\]
Indeed $X'$ takes values in this complement by homogeneity. The complement is stable under the modes of $A(t)$ by invariance, and under $T_H$ since its adjoint $L_H(1)$ preserves $A(t)$ by semi-conformality. Skew symmetry therefore gives stability under right products as well. The derivative of a word replaces one input at a time by its derivative, proving the assertion.

It follows that all pairings $(w(t),v(t))_H$ are constant. Every linear relation at $t_0$ thus gives a vector in $A(t)$ orthogonal to all the words. They span $A(t)$, whose form is nondegenerate, so the relation holds for $t\ne0$ and by continuity at zero. Hence $X(t)$ extends throughout the disc to a graded vertex algebra map $A\to H$, injective by simplicity.

These maps give a connected family in the embedding scheme, since their generator coordinates are holomorphic. Each orbit is open there by the proof of \compref{thm:embedding}{232}{Theorem~IV.3.5}. Thus $X(0)$ is the restriction of a translate of the inclusion, and its image in degrees through $n$ has projection $P(0)$. This proves closedness.
\end{proof}

\subsection{Application to gluing}

Write $\mathcal C^{\rm rev}$ for the ribbon reverse of a modular tensor category $\mathcal C$, with inverse twist and reversed braiding. The equivalences of modular categories below preserve the ribbon structure. For an irreducible module $M$ let $h(M)$ denote its lowest conformal weight.

\begin{theorem}\label{thm:reverse}
Fix a strongly rational VOA $U$ and a central charge $c$. There are only finitely many isomorphism classes of strongly rational VOAs $W$ of charge $c$ admitting an equivalence
\[
 F:\operatorname{Rep}(U)^{\rm rev}\longrightarrow\operatorname{Rep}(W)
   \quad\text{with}\quad h(M)+h(FM)>0\quad(M\text{ simple},\ M\not\simeq U).
\]
For a given equivalence $F$, the weight inequalities hold if and only if all categorical dimensions of simple objects are positive and no nonvacuum pair $M,FM$ has both lowest weights zero. In particular the inequalities hold if $U$ is positive.
\end{theorem}

\begin{proof}
The equivalence alone gives $r(W)=r(U)$, so finiteness follows at once from \compref{thm:rankintro}{3}{Theorem~I.1.1}. The inequalities give an additional description which we shall use below. By the gluing principle \cite[Proposition 3.8 and its proof]{MR} one obtains a strongly rational holomorphic extension of $U\otimes W$ of charge $c(U)+c$, with underlying module
\[
                     H=\bigoplus_{M\ {\rm simple}} M^\vee\otimes F(M).
\]
The inequalities make this extension of CFT type. The vacuum multiplicities show that $U$ and $W$ are mutual commutants in $H$. Thus $W$ can also be recovered from the orbit of the embedding of $U$ in $H$, with conformal vector $\omega_H-\omega_U$.

For the weight criterion use the label $o$ characterized by $S_{io}/S_{0o}=\operatorname{FPdim}V^i$ on a strongly rational VOA $V$. Its lowest weight is $h_{\min}(V)$ by \compref{lem:minprimary}{22}{Lemma~I.3.6}. Ribbon reversal preserves the label $o$. Indeed it replaces the normalized columns of the categorical $S$-matrix by their complex conjugates, equivalently it replaces a label by its dual in one index. This also follows from the balancing formula, since the categorical dimensions are real and the twists have finite order. By \cite[Theorem 3.10]{DLN} the normalization by the vacuum entry of each column is the same for the character and categorical matrices. Hence $F$ matches the two minimal primaries. Both their lowest weights are at most zero. The strict inequalities therefore imply $o=0$, which says exactly that all categorical dimensions are positive. Conversely, in this case all weights on both sides are nonnegative by \compref{lem:positive}{13}{Lemma~I.2.4}, so only simultaneous zeros need to be excluded. This proves the equivalence. If $U$ is positive use also the first assertion of \compref{lem:positive}{13}{Lemma~I.2.4}.
\end{proof}

\begin{remark}\label[remark]{rem:reverse}
This argument only requires nonnegative lowest weights on the $W$ side when $U$ is positive. Compare the sufficient condition for strict positivity in \cite[Proposition 3.10]{MR}. For examples of reverse realizations see \cite[Section 5]{DLRW}. That paper uses braided equivalences between categories realized by positive strongly rational VOAs. Such an equivalence preserves the ribbon structures here, since their dimensions are positive. Indeed the ratio of two twists for a fixed braiding is a tensor automorphism of the identity. Its scalars on simple objects are roots of unity by taking tensor powers, and the ratios of the dimensions are positive, so those scalars are one.
\end{remark}

\section{Cosets and multiplicity spaces}\label{sec:coset}

Let $H$ be a VOA of CFT type and $U\subseteq H$ a regular graded vertex subalgebra of CFT type. How much can one learn about $A=\operatorname{Com}_H(U)$ from the known modules of $H$ and $U$? We use the difference of the conformal vectors for $A$ by \compref{prop:semiconf}{228}{Proposition~III.3.2}. We begin with the special case where the difference in growth rates is less than one. For the general case there are two paths through the argument.

\emph{Nonvanishing.}
For regular $H,U$, \cref{thm:costrace} computes the leading term after inversion. A zero coefficient could still leave a branching space of smaller growth. To exclude this we separate its simple constituents by actions on finitely many levels (\cref{thm:relbranch}) and compare each of their graded dimensions with the same quotient of characters (\cref{prop:branchgrowth}). This gives the Kac--Wakimoto assertion in \cref{thm:kw,cor:affinekw}. No local module category is needed for this part.

\emph{Finiteness.}
To count cosets we need to recognize a constituent even when it occurs in several branching spaces. For strongly rational $H$ the kernel of coset translation supplies the labels in \cref{thm:localcos,thm:alllocal}. We then recover the products and compare families in \cref{thm:cosrecover,thm:cosfinite}. The change of conformal vector in \cref{thm:relativeall} gives \cref{thm:relativeintro} for regular $H$. Regularity of $A$ itself is a separate question.

\begin{theorem}\label{thm:smallcoset}
Let $H$ be a simple VOA of CFT type, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$. Put
\[
      \Delta=\limsup_{t\downarrow0}
         \frac{6t}{\pi^2}\log\Big(\sum_{j\ge0}\dim H_j\,e^{-jt}\Big)
                    -c_{\rm eff}(U),
\]
where a divergent graded dimension has value $+\infty$. If $\Delta<1$, then $H$ and $A$ are regular and
\begin{equation}\label{eq:smallcoset}
 \Delta=c_{\rm eff}(H)-c_{\rm eff}(U)=c_{\rm eff}(A)=1-\frac6{pq},
 \qquad c(A)=1-\frac{6(p-q)^2}{pq}
\end{equation}
for coprime integers $2\le p<q$. In fact $A$ is a conformal extension of the simple Virasoro minimal model of charge $c(A)$ and is strongly rational.

In particular, if $H$ is $C_2$-cofinite and $c_{\rm eff}(H)-c_{\rm eff}(U)<1$, these conclusions hold. Under this cofiniteness hypothesis, $c_{\rm eff}(H)=c_{\rm eff}(U)$ if and only if the inclusion is conformal. The least possible positive difference is $2/5$, attained precisely for $A\simeq L(-22/5,0)$.
\end{theorem}

\begin{proof}
This is a relative form of the growth argument in \cite[Section 6]{DMRank} and \cite[Theorems 7, 8 and Corollary 9]{MasLat}. Let $B$ be the Virasoro subalgebra of $A$ generated by $\omega_H-\omega_U$. We have conformal inclusions
\[
                 U\otimes B\subseteq U\otimes A\subseteq H.
\]
Indeed the commuting fields give a homomorphism $U\otimes A\to H$, $u\otimes v\mapsto u_{-1}v$. Its kernel is a $U$-submodule of a sum of copies of the simple $U$. Any nonzero kernel would contain a nonzero $\vac\otimes v$, whose image is $v$. This proves injectivity.

If $B$ is the universal vacuum module, its graded dimension is $\prod_{j\ge2}(1-q^j)^{-1}$. This contributes one to the growth rate above by the transformation formula for $\eta$. Together with \compref{eq:effgrowth}{47}{(I.6.3)} for $U$ this gives $\Delta\ge1$. Otherwise $B$ is a simple minimal model. Indeed by \cite[Theorem 4.2.1(ii)--(iv)]{GKvac} the universal Virasoro vacuum module is either simple or has irreducible maximal proper submodule, the latter case occurring at the indicated charges. In that case the simple quotient is strongly rational of effective central charge $1-6/(pq)$ by \cite[Section 4, example (e)]{DMRank}. This includes the trivial algebra at $(p,q)=(2,3)$.

We use \compref{lem:tensorregular}{251}{Lemma~I.7.1} for tensor products with $U$. In particular $U\otimes B$ is regular, and regularity of $U\otimes A$ implies regularity of $A$.

Now \compref{prop:interregular}{238}{Proposition~III.3.4} gives regularity of $H$ and $U\otimes A$ and hence of $A$. In particular $A$ is simple. Since it contains the simple Virasoro algebra conformally it is strongly rational by \cite[Theorem 4.10]{CMSY}. Equality of effective central charges under these conformal extensions, additivity on tensor products and \compref{eq:effgrowth}{47}{(I.6.3)} give \eqref{eq:smallcoset}.

If $H$ is $C_2$-cofinite, then $\Delta\le c_{\rm eff}(H)-c_{\rm eff}(U)$ as in \cref{cor:subalgebras}. A conformal inclusion gives equality of effective central charges by \compref{prop:interregular}{238}{Proposition~III.3.4}. Conversely for difference zero the Virasoro vector of $A$ vanishes, so the inclusion is conformal. The next value is $2/5$ at $(2,5)$, where the other simple Virasoro module has lowest weight $-1/5$ and cannot occur in $A$. Conversely if $A$ is this minimal model, apply \compref{prop:interregular}{238}{Proposition~III.3.4} to $U\otimes A\subseteq H$. Tensor products realize all the values in \eqref{eq:smallcoset}.
\end{proof}

\subsection{The full traces on multiplicity spaces}

Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. Write $U^i,H^j$ for their respective simple modules, with superscript zero for the vacuum. Set
\begin{equation}\label{eq:cosdec}
 A=\operatorname{Com}_H(U),\qquad L_i^j=\operatorname{Hom}_U(U^i,H^j),
 \qquad H^j=\bigoplus_i U^i\otimes L_i^j .
\end{equation}
The last identification is by evaluation. The $L_i^j$ are ordinary $A$-modules, possibly zero. Indeed $A$ acts by postcomposition, with grading operator $L_H(0)-L_U(0)$, and the assertions follow by restricting to a nonzero vector at the top of $U^i$. We have $L_0^0=A$ by evaluation at the vacuum. See \cite[(2.6)--(2.7) and Theorem 2.7]{McMirror}.

For strongly rational $U,H$ with $U$ equal to its double commutant, McRae \cite[Theorems 6.10 and 6.11]{McR} proves a transformation formula and strong rationality assuming $C_2$-cofiniteness of $A$. We need the transformation law before knowing cofiniteness. Varying the insertion from $U$ lets us use just one modular parameter.

We will solve the same linear system for one-point traces, sphere products and torus two-point traces. The columns on the two sides come from $U$ and $H$, respectively. Each time, the unknown matrix consists of functions on the multiplicity spaces.
For a VOA $V$ use the bracket modes and, when $V$ is regular of CFT type, the trace column
\[
 Y[v,x]=Y(e^{xL_V(0)}v,e^x-1)=\sum_m v[m]x^{-m-1},
 \qquad Z_V(v,\tau)_i=\tr_{V^i}o(v)q^{L_V(0)-c(V)/24}.
\]
Bracket weight $k$ means eigenvalue $k$ of $\omega_V[1]$. For such $v$ our convention for the representation $\rho_V$ on the full one-point functions is
\[
 Z_V(v)|_k g=\rho_V(g)Z_V(v),\qquad
 (F|_k g)(\tau)=(l\tau+d)^{-k}F(g\tau),
 \qquad g=\begin{pmatrix}a&b\\ l&d\end{pmatrix}\in\SL .
\]
In particular $S_V=\rho_V(\sh)$ for $\sh=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.

\begin{lemma}\label[lemma]{lem:solvecos}
Let $F_j,G_j$ be two families of holomorphic columns on a connected domain, indexed by the same set. Allow a covering space for continuation. Suppose the $F_j$ span their full coordinate space at each point. On a product of punctured discs suppose both families have convergent Laurent expansions bounded below in each variable, after passage to fixed roots if necessary. If
\[
                           G_j=B F_j
\]
holds formally for one matrix $B$ of Laurent series bounded below in each variable, then the entries of $B$ converge on those punctured discs in the chosen roots and continue holomorphically to the common domain of the columns.
\end{lemma}

\begin{proof}
Form the matrices $F,G$ with columns $F_j,G_j$. Let $r$ be the number of rows of $F$. Append any row of $G$ to $F$. All $(r+1)$-rowed minors vanish formally, hence identically by continuation. Thus the equations have a unique solution at each point. Choosing a full minor of $F$ locally gives a holomorphic matrix. On the product of punctured discs it is single-valued in the chosen roots by uniqueness.

It remains to identify its Laurent series. Each entry is a quotient $a/b$ of convergent power series there, by a fixed nonzero minor and clearing monomials. Fix one variable $x$ and write $b=x^k b_0$ with $b_0|_{x=0}$ not identically zero. For generic values of the other variables the order in $x$ is at least $-k$. All lower Laurent coefficients vanish identically by holomorphy in the remaining variables. Doing this for each variable bounds the powers below in every coordinate. Multiplication by $b$ now identifies the Laurent expansion with the formal solution, since the formal Laurent series with these lower bounds form an integral domain.
\end{proof}

To check the spanning hypothesis we use the following observation. If each first derivative of a column is locally a holomorphic linear combination of columns, a constant row killing all the columns at one point kills all their derivatives there. Thus any failure of spanning gives a constant relation valid everywhere.

\begin{theorem}\label{thm:costrace}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type and use \eqref{eq:cosdec}. Then $A$ is simple. If $H$ is self-contragredient, so are $U,A$. The following assertions hold without any finiteness hypothesis on $A$.
\begin{enumerate}
\item For $v\in A$ of bracket weight $k$ the matrix of traces
\[
       Z(v,\tau)_{ji}=\tr_{L_i^j} o(v)q^{L_A(0)-c(A)/24}
\]
converges on $\HH$ and satisfies
\begin{equation}\label{eq:cosmod}
              Z(v)|_k g=\rho_H(g)Z(v)\rho_U(g)^{-1}
                   \qquad(g\in\SL).
\end{equation}
\item The minimum conformal weight among all nonzero $L_i^j$ is
\begin{equation}\label{eq:cosmin}
              a=h_{\min}(H)-h_{\min}(U)\le0 .
\end{equation}
It occurs in $L_{o_U}^{o_H}$, where $o_U,o_H$ label the strictly positive columns of $S_U,S_H$, respectively. In particular $h_{\min}(H)=0$ implies $h_{\min}(U)=a=0$.
\item If $A$ is $C_2$-cofinite, it is regular and every simple $A$-module occurs in some $L_i^j$.
\end{enumerate}
\end{theorem}

\begin{proof}
The simplicity argument needs only simplicity of $H$. Let $\pi:H\to A$ project first onto the $U$-vacuum summand $U\otimes A$ and then onto its $U$-weight-zero space. It commutes with all $A$-modes, and $\pi T_H=T_A\pi$ since $T_H=(\omega_U)_0+T_A$. Thus by skew symmetry
\[
                 \pi Y_H(h,z)a=Y_A(\pi h,z)a\qquad(a\in A,\ h\in H).
\]
For each $a\ne0$ the vectors $h_j a$ span $H$ by simplicity and \compref{eq:singlemode}{36}{(I.5.2)}. Their projections show that $a$ generates $A$ as an $A$-module. This proves simplicity, cf.\ \cite[Theorem 2.6(4)]{McMirror}. When $H$ is self-contragredient its normalized invariant form restricts to invariant forms on $U,A$ by semi-conformality, nondegenerate by simplicity.

For later use, still assuming only that $H$ is simple, put $D=\operatorname{Com}_H(A)$. By \compref{prop:semiconf}{228}{Proposition~III.3.2} it extends $U$ conformally. We spell out why $D$ is regular even though $U$ need not be conformal in $H$. Each simple $U$-multiplicity in $D$ is finite by looking at the lowest weight, and the vacuum occurs once. As in \compref{lem:separable}{238}{Lemma~III.3.3}, $D$ is a connected commutative algebra in $\operatorname{Rep}(U)$. Its product cannot vanish on two nonzero subobjects by \compref{eq:Winject}{239}{(III.3.3)} for $H$. Thus it has no nonzero nilpotent ideal and is simple by \cite[Theorem 7.1]{CSZ} and connectedness. Apply \compref{prop:interregular}{238}{Proposition~III.3.4} to $U\subseteq D$.

\emph{Step 1. Separate the simple traces at a fixed parameter.}
Let $Z_U(u)$ be the column of full traces of $U$ and use the same convention for $H$. The columns $Z_U(u,\tau)$ span at every $\tau$ by the observation just made. Indeed apply the coefficient calculation of \compref{eq:hseries}{50}{(II.2.7)} and \compref{eq:ope}{50}{(II.2.8)} with $w=\omega_U$ and the other insertion $u$. It uses only cyclicity and convergence of the one-point series, so applies on every simple $U$-module. The constant mode term is
\[
                 (q\partial_q+c(U)/24)Z_U(u).
\]
At the collision the constant term is $Z_U(u[-1]\omega_U)$. The terms from the nonconstant modes are holomorphic linear combinations of the finitely many columns $Z_U((\omega_U)_j u)$ with $j\ge0$. This gives the required expression for the derivative. A constant relation is impossible by \compref{lem:traceweight}{37}{Lemma~I.5.2}.

\emph{Step 2. Solve for the traces.}
For $u\in U,v\in A$ we have formally
\begin{equation}\label{eq:cossolve}
                  Z_H(u_{-1}v)=Z(v)Z_U(u).
\end{equation}
Indeed only the separately weight-preserving terms of the product of the two fields contribute to the trace, and at each total weight the sum is finite. Apply \cref{lem:solvecos} with a root of $q$ clearing the denominators of the exponents. This gives convergence near infinity and holomorphy on $\HH$. Periodicity on the root cover then gives convergence for all $0<|q|<1$.

If $u$ has bracket weight $l$, then $u_{-1}v$ has bracket weight $k+l$ under the conformal embedding of $U\otimes A$. Apply the transformation laws for $H,U$ in \eqref{eq:cossolve}, and use Step 1 for the spanning set of bracket-homogeneous insertions. This proves \eqref{eq:cosmod}.

\emph{Step 3. Find the minimum.}
For either regular VOA, \compref{thm:regverlinde}{162}{Theorem~III.2.1} and \compref{cor:regcat}{165}{Corollary~III.2.2} give a unique column of strictly positive ratios $S_{io}/S_{0o}$ by the Frobenius--Perron character. In fact $S_{0o}>0$ by symmetry and the $o$-component of $S\chi(i)=\chi(i)$. As in \compref{lem:minprimary}{22}{Lemma~I.3.6}, the minimum is attained at $o$. Explicitly, if $p$ records dimensions at the minimum, $Sp$ is nonnegative and nonzero by \compref{eq:sasym}{13}{(I.2.6)}, so $p_o>0$ by applying $S^{-1}=S^*$.

Now take $a$ to be the minimum on the multiplicity spaces. The same argument with $Z(\vac)$ uses the unitary matrix $S_H\otimes\overline{S_U}$, with strictly positive column $(o_H,o_U)$. Indeed the vector of dimensions at $a$ has a nonzero, entrywise nonnegative transform by inversion of the character matrix. Applying the adjoint and using this strictly positive column shows that the minimum occurs on $L_{o_U}^{o_H}$. It is at most zero since $L_0^0=A$. Every weight of every $H^j$ is at least $h_{\min}(U)+a$ by \eqref{eq:cosdec}, and we have just proved simultaneous attainment in $H^{o_H}$. This gives \eqref{eq:cosmin}.

Finally if $A$ is $C_2$-cofinite, each $L_i^j$ has finite length by the simple-top argument in \cref{cor:subalgebras}. Its trace is a sum of full simple traces. Use \eqref{eq:cosmod} with $g=\sh^{-1}$ and take the $(0,0)$ entry. Here the slash factor for a bracket insertion of weight $k$ is $(-\tau)^{-k}$. By \compref{eq:geomslash}{53}{(II.2.15)} this expresses the $S$-transform of the full vacuum trace of $A$ in the convention of Wang and Yang as a linear combination of these traces with coefficients independent of the insertion. Thus $A$ is rational by \cite[Main Theorems 1.2 and 6.22]{WY}, hence regular. Independence and the nonvanishing vacuum row in \compref{thm:regverlinde}{162}{Theorem~III.2.1} give the last assertion.
\end{proof}

\begin{corollary}\label[corollary]{cor:unitarycoset}
Let $H$ be strongly rational with $h_{\min}(H)=0$ and let $U$ be a regular graded vertex subalgebra of CFT type. Then $U$ is strongly rational with $c(U)=c_{\rm eff}(U)\le c(H)$. If the vacuum row of $S_H$ is strictly positive, so is that of $S_U$. If $c(H)-c(U)<1$, the coset is a strongly rational conformal extension of a unitary Virasoro minimal model. The smallest positive difference is $1/2$, with coset the Ising VOA.
\end{corollary}

\begin{proof}
Use \cref{thm:costrace} and \cref{thm:smallcoset}. If $o_H=0$, a lowest vector of $U^{o_U}$ tensored with a lowest vector of $L_{o_U}^0$ belongs to $H_0$ by \eqref{eq:cosmin}. The vacuum already gives this line in the summand for $U$, so $o_U=0$ as well. Comparing the two charges in \eqref{eq:smallcoset} gives $q=p+1$. For $p=3$ the other two simple Virasoro modules have nonintegral lowest weights, so there is no proper extension. Tensoring with the Ising VOA realizes this difference.
\end{proof}

\begin{corollary}\label[corollary]{cor:minprimaryvir}
Let $H$ be strongly rational and suppose a simple module $M$ of lowest weight $h_{\min}(H)<0$ satisfies $M\boxtimes M\simeq H\oplus X$ with $X$ simple and nonvacuum. Then $\frac{4h_M+2}{3}=p/q$ in lowest terms gives the graded Virasoro subalgebra $U=L(1-6(p-q)^2/(pq),0)$ of \compref{thm:virnegative}{139}{Theorem~IV.5.9}, with
\[
             |2p-q|=1,\qquad h_{\min}(U)=h_{\min}(H).
\]
Every nonzero multiplicity space in \eqref{eq:cosdec} has nonnegative weights. The lowest space of $M$ is a line. It generates the unique simple $U$-module of least weight.
\end{corollary}

\begin{proof}
We have $3h_X\ge3h_M>8h_M$, and $h_X\notin\Z$ by \compref{lem:squarebound}{138}{Lemma~IV.5.8}. Write $b_{i,s}=((ip-sq)^2-(p-q)^2)/(4pq)$ for the simple lowest weights of $U$, with $1\le i<q$, $1\le s<p$ and $(i,s)\sim(q-i,p-s)$. Now $h_{\min}(H)=b_{2,1}\ge h_{\min}(U)$ by \compref{thm:virnegative}{139}{Theorem~IV.5.9}, whereas \eqref{eq:cosmin} gives the reverse inequality and nonnegativity of all multiplicity weights. By \cite[Section 4, example (e)]{DMRank}, the least weight for the minimal model occurs exactly at $|ip-sq|=1$. This proves the claims.
\end{proof}

\subsection{Products and iterates on the branching spaces}

We need a sphere counterpart of \cref{thm:costrace}. We use all the modules of $H$ so that the same argument will apply in \cref{thm:cosrecover}. Write $L_i=L_i^0$ and $M^{a,i}=L_i^a$ in \eqref{eq:cosdec}. Both indices start at zero, so $M^{0,0}=A$. We use $\vee$ for the fusion dual, taken componentwise on pairs of indices. It agrees with the contragredient on strongly rational VOAs. For general regular VOAs these operations may differ.

\begin{lemma}\label[lemma]{lem:multsphere}
Let $H$ be strongly rational, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$. Opposite multiplicity spaces $M^{a,i}$ and $M^{a^\vee,i^\vee}$ carry perfect contragredient pairings. The expansion \eqref{eq:cosio} below associates to
\begin{equation}\label{eq:cosindices}
       \mathcal I_{ab}^d(H)\otimes\mathcal I_{ij}^p(U)^*
\end{equation}
intertwining operators for $A$ with inputs $M^{a,i},M^{b,j}$ and output $M^{d,p}$. Their four-point functions converge near each expansion point and continue with the changes of channel of $H$ tensored with the inverse transpose changes of $U$. In particular, for $H$-indices all zero we have just the inverse transpose changes of $U$.
\end{lemma}

\begin{proof}
\emph{Factor the three-point coefficients.}
By \cref{thm:costrace} the VOAs $U,A$ have nondegenerate invariant forms. The contragredient pairing of $H^a$ with $H^{a^\vee}$ pairs $U^i\otimes M^{a,i}$ with $U^{i^\vee}\otimes M^{a^\vee,i^\vee}$ and vanishes on other pairs of isotypic summands, by invariance and Schur's lemma for $U$. On each such pair it is the product of the chosen pairing for $U$ and a perfect contragredient pairing for $A$.

Fix $\mathcal X\in\mathcal I_{ab}^d(H)$. Take $u\in M^{a,i}_s$, $v\in M^{b,j}_t$, and write $\pi_p$ for projection onto $U^p\otimes M^{d,p}$. For a functional $\lambda$ supported on $M^{d,p}_r$, the field
\[
    (c,c')\longmapsto
 z^{s+t-r}(1\otimes\lambda)\pi_p
           \mathcal X(c\otimes u,z)(c'\otimes v),\qquad c\in U^i,\quad c'\in U^j ,
\]
is a $U$-intertwining operator. It has the required grading and lower truncation, and the Jacobi identity is the one with insertions from $U$. For the derivative property, the $L_U(0)$ commutator gives the field on $L_U(-1)c$ times $z$ plus the field on $L_U(0)c$. By the adjusted powers this is also $z\partial_z$ of the displayed field plus the latter term.

Expanding in a basis $\mathcal Y_\alpha$ of $\mathcal I_{ij}^p(U)$ and varying $r,\lambda$ gives
\begin{equation}\label{eq:cosio}
 \pi_p\mathcal X(c\otimes u,z)(c'\otimes v)
       =\sum_\alpha\mathcal Y_\alpha(c,z)c'\otimes
                        \mathcal J^\alpha_{\mathcal X}(u,z)v .
\end{equation}
The coefficient of weight $r$ in the multiplicity field has power $z^{r-s-t}$. Each coefficient on the right is a finite sum by the lower bounds on both weights. To see the Jacobi identity with an $A$-input, take the same expansion in the identity for $\mathcal X$. Fix the multiplicity input and output weights and the power of the variable of the $A$-insertion. After removing the prescribed multiplicity power of $z$, this is a relation among the full $U$-fields for all $c,c'$. Their linear independence gives the identity for each $\alpha$. The derivative property follows from $T_H=T_U+T_A$.

The translation and adjoint exponentials split into the two commuting factors, including the powers of $e^{\pi i L(0)}$. Applying skew symmetry or contragredience to \eqref{eq:cosio} and comparing coefficients therefore gives on \eqref{eq:cosindices} the operation on the first factor and the inverse transpose of the operation on the second. In particular these are invertible changes of indices even for higher fusion multiplicities. With the unit conventions of \compref{sec:fusion}{15}{Section~I.3} we have the ordinary action of $A$ and its opposite. For dual labels and output $(0,0)$ we get the operator to $A$ of \cite[(4.54)]{LiReg} up to a fixed nonzero scalar, by applying the preceding operations to the action. We write $\mathcal J^\alpha$ when $\mathcal X=Y_H$.

\emph{Recover the four-point functions.}
Fix four homogeneous multiplicity inputs at $1,z,0,\infty$ and vary the homogeneous $U$-inputs with the corresponding labels. Use the branch real on the positive axis for powers of $z$ and $1-z$ when $0<z<1$. A channel specifies a simple intermediate module and a basis intertwining operator at each of the two vertices. In terms of the columns $F_H,F_U$ of all channels of \compref{eq:modulefour}{16}{(I.3.8)}, we have formally at zero
\begin{equation}\label{eq:cosfour}
                 F_H(z)=G(z)F_U(z) .
\end{equation}
The row of $G$ for a given $H$-channel uses the corresponding products of the fields in \eqref{eq:cosio}, one for each $U$-channel. This follows by inserting the decompositions at each intermediate weight. We allow zero entries. With external labels $\mu^\vee,\nu,\nu^\vee,\mu$ in that order the entry through $(0,0)$ is the vacuum channel of \compref{eq:singlevac}{112}{(II.7.8)} before its multiplier, up to a fixed nonzero scalar.

At each point of the universal cover of $\C\setminus\{0,1\}$ the columns $F_U(z)$ span the channel space as the $U$-inputs vary, by \compref{lem:pointspan}{224}{Lemma~IV.2.10}.

Apply \cref{lem:solvecos} to \eqref{eq:cosfour} with a root of $z$ near zero. This gives convergence there and continuation on the cover. At $1,\infty$ use associativity and exchange in $H$ and the corresponding bases of $U$ in the same argument. In each local basis the multiplicity functions have the powers described after \compref{eq:modulefour}{16}{(I.3.8)}, using the multiplicity weights. If the changes of channel on the columns are $C_H,C_U$, then $G$ changes to $C_H G C_U^{-1}$ by full rank. In particular, with $\mu=\nu$ above, the coefficient from the vacuum channel to the vacuum channel at $1$ is nonzero. Both factors are nonzero by the duality triangles. This argument uses no positivity of the multiplicity weights.
\end{proof}

\subsection{Restriction to a regular subalgebra and its commutant}\label{sec:relbranch}

There is a finite length assertion even when neither the ambient VOA nor the coset is known to be regular. We use a finite-dimensional action in the fusion category of the subalgebra. Keeping several ambient modules in the same action gives a bound in both directions on the branching multiplicities.

\begin{theorem}\label{thm:relbranch}
Let $H$ be a VOA of CFT type, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$. For a simple ordinary $H$-module $M$ write
\[
       N_i(M)=\operatorname{Hom}_U(U^i,M),\qquad
       M=\bigoplus_i U^i\otimes N_i(M),\qquad
       f_i=\operatorname{FPdim}(U^i).
\]
\begin{enumerate}
\item Each $N_i(M)$ is a finite direct sum of simple ordinary $A$-modules. Write $m_i(M,P)$ for the multiplicity of $P$. Every finite submatrix of $(m_i(M,P))_{M,P}$ on isomorphism classes has Euclidean operator norm at most $f_i$. In particular
\begin{equation}\label{eq:branchmatrix}
       \dim\End_A N_i(M)=\sum_P m_i(M,P)^2\le f_i^2,\qquad
                           \sum_M m_i(M,P)^2\le f_i^2 .
\end{equation}
For an invertible $U^i$ the nonzero $N_i(M)$ are simple and distinguish the $M$ in which $U^i$ occurs.
\item Suppose $H$ is simple and $U=\operatorname{Com}_H(A)$. Then the nonzero $L_i=N_i(H)$ are simple and pairwise inequivalent as $A$-modules. The simple $U$-modules $U^i$ with $L_i\ne0$ are precisely the simples of a fusion subcategory of $\operatorname{Rep}(U)$. For three such labels the multiplicity fields in \eqref{eq:cosio} for $Y_H$ are linearly independent as the index dual to a basis of the $U$-intertwining operators varies.
\end{enumerate}
\end{theorem}

Compare the decomposition and the vacuum multiplicity in \cite[Theorem 2.6]{McMirror}. The argument will also give interpolation for the multiplicity fields, which we use in \cref{sec:branchleading}.

\begin{proof}
\emph{The action on finitely many levels.}
Use \compref{prop:semiconf}{228}{Proposition~III.3.2} and the argument of \eqref{eq:cosdec}. Each $N_i(M)$ is ordinary. Its weights are in a translate of $\Z$ and bounded below in real part. The same holds for $L_i$ without assuming $H$ simple. Work in $\mathcal D=\operatorname{Rep}(U)$ with fusion duals by \compref{cor:regcat}{165}{Corollary~III.2.2}. We use $X^\vee$ for the dual object in either order, choosing the evaluation and coevaluation in matching pairs. In a braided category the two dual objects are isomorphic. This convention does not identify them with contragredient modules. Fix a finite list of pairwise inequivalent simple ordinary $H$-modules $M$. For a multiplicity weight $s$ and a real cutoff $a$ put
\[
  Q_s^M=\bigoplus_i U^i\otimes N_i(M)_s,\qquad
  Q^M=\bigoplus_{\Re s\le a} Q_s^M,\qquad Q=\bigoplus_M Q^M .
\]
Take $a$ large enough that each $Q^M$ is nonzero. Write $Q_s=\bigoplus_M Q_s^M$. These are objects of $\mathcal D$ with finite multiplicities. We use the ordinary fields of $H$ on the chosen modules in place of all the intertwining operators of \cref{lem:multsphere}.

For $w\in(L_b)_r$ define
\begin{equation}\label{eq:branchletter}
      C_{ts}(w)\colon U^b\boxtimes Q_s\longrightarrow Q_t
\end{equation}
by \eqref{eq:cosio} for $Y_M$. The $i,k$ block on $M$ is the sum of the morphisms $\mathcal Y_\alpha\colon U^b\boxtimes U^i\to U^k$ tensored with the weight-$t$ coefficients of $\mathcal J^\alpha_{Y_M}(w,z)$ acting on $N_i(M)_s$. The coefficient has power $z^{t-r-s}$. The three-point argument of \cref{lem:multsphere} uses only the module identities for this factorization.

For fixed $s,t$ in the truncation regard \eqref{eq:branchletter} as a map $U^b\to Q\boxtimes Q^\vee$, zero on other blocks. Let $E$ be the sum of the images over all $b,w,s,t$, with no cutoff on $r$. This sum in the internal endomorphism object is already a finite sum by finite length. The product on $Q\boxtimes Q^\vee$ contracts the two middle factors by evaluation. We claim it is a unital subalgebra. The vacuum gives the weight projections, whose sum is the identity. To compose two blocks, take $v\in(L_c)_l$ and $f\colon U^d\to U^b\boxtimes U^c$. The following are the product and iterate expansions of the same function, with values in $\operatorname{Hom}_{\mathcal D}(U^d\boxtimes Q_s,Q_t)$,
\begin{equation}\label{eq:branchiterate}
 \begin{aligned}
   &\sum_u z^{u-l-s}
       C_{tu}(w)(\id\boxtimes C_{us}(v))(f\boxtimes\id),\\
   &\sum_p(1-z)^{p-r-l}z^{t-p-s}
                           C_{ts}(\mu_p^f(w,v)).
 \end{aligned}
\end{equation}
Here the first sum uses \emph{all} intermediate weights, including those outside the truncation. In the second sum $\mu_p^f(w,v)\in(L_d)_p$ is the coefficient from $Y_H$ obtained by composing the $U$-morphisms with $f$ and identifying $\End(U^d)$ with $\C$.

Indeed \eqref{eq:cosfour} holds with a single row for the product on each $M$. Its left side, paired with restricted dual vectors, is rational by the module Jacobi identity. The columns of $U$-products have full span at each ordinary point by \compref{lem:pointspan}{224}{Lemma~IV.2.10}, with the channel changes of \compref{cor:regcat}{165}{Corollary~III.2.2}. Thus \cref{lem:solvecos} gives convergence and continuation. On each nonzero block $u$ and $s$ differ from weights of the same $M$ by rational numbers, while $l$ is rational. Thus $u-l-s$ is rational even if the lowest weight of $M$ is not. Near $z=1$ use the module iterate, and at infinity use the exchanged product. In morphism notation a change of basis of $U$-products acts by the inverse transpose on the coefficients. Thus composing the resulting morphism with $f\boxtimes\id$ gives precisely \eqref{eq:branchiterate}, with associators understood. No pairing on $H$ or $M$ is needed.

Apply to both expansions a linear functional killing the $s,t$ block of $\operatorname{Hom}_{\mathcal D}(U^d,E)$. It kills the entire iterate, hence every coefficient of the product. Distinct $u$ give distinct powers $u-l-s$. Reading the coefficients for $u$ in the truncation proves the claim, since the maps $f$ span the source as $d,f$ vary. This is the qualitative form of the argument for \compref{eq:internaliterate}{118}{(II.7.23)}. Here the category is $\mathcal D$ itself since the fields acting on the multiplicities carry the dual indices.

\emph{Simplicity and semisimplicity.}
In fact every $E$-submodule of $Q$ is a sum of some of the $Q^M$. By the weight projections it is enough to start with a copy $U^i\otimes x$ in that submodule at a single weight $s$. Write $x=(x_M)_M$ and choose a nonzero homogeneous $c\in U^i$. The $H$-submodule generated by $c\otimes x$ is
\[
                        \bigoplus_{M:\,x_M\ne0}M ,
\]
since the summands are simple and pairwise inequivalent. By \compref{eq:singlemode}{36}{(I.5.2)} single modes on this vector already span this sum. Their projections to each retained $Q_t$ lie in our submodule by \eqref{eq:cosio} and stability under \eqref{eq:branchletter}. Thus it contains $Q^M$ for every nonzero component $x_M$. This proves the assertion, in particular simplicity and pairwise inequivalence of the $Q^M$ (an isomorphism would give a graph).

A nilpotent two-sided ideal of $E$ kills every $Q^M$, since its image on a simple module is zero or the whole module. The inclusion $E\subseteq Q\boxtimes Q^\vee$ then forces the ideal to be zero. By \cite[Theorem 7.1]{CSZ} the algebra is exact. We use the left module version, obtained also by reversing the tensor product. Since the unit of $\mathcal D$ is projective, every left $E$-module is projective and the finite module category is semisimple.

It follows that
\[
            B=\operatorname{Hom}_{\mathcal D}(\mathbf1,E)
                 \simeq\End_E(E)^{\rm op}
\]
is a semisimple ordinary algebra. By semisimplicity of $\mathcal D$, its action on the multiplicity spaces is spanned by the blocks of the modes of $A$. Indeed only $b=0$ contributes to this Hom space and $L_0=A$. For each $i$ the truncated space is the $B$-module
\begin{equation}\label{eq:branchco}
   \operatorname{Hom}_{\mathcal D}(U^i,Q^M)
      \simeq \operatorname{Hom}_E(E,Q^M\boxtimes (U^i)^\vee),
\end{equation}
with $B$ acting by precomposition. In the semisimple category of left $E$-modules the functor $\operatorname{Hom}_E(E,-)$ sends the distinct simple summands of $E$ to distinct simple $B$-modules and all other simples to zero.

For a simple $X$ in $\mathcal D$ write $D_X(R,S)=[R\boxtimes X:S]$ on the simple left $E$-modules. By adjunction $D_X^{\mathsf t}=D_{X^\vee}$. For $v_R=\operatorname{FPdim}_{\mathcal D}R$ we have $D_Xv=D_X^{\mathsf t}v=(\operatorname{FPdim}X)v$ by additivity and multiplicativity. Since $v$ is strictly positive, $D_XD_X^{\mathsf t}$ has spectral radius $(\operatorname{FPdim}X)^2$. By \eqref{eq:branchco} the matrix of truncated multiplicities is a submatrix of $D_{(U^i)^\vee}$. This proves the asserted norm bound at every cutoff.

\emph{Removing the cutoff.}
Write $B_a$ for $B$ at cutoff $a$, and $N_{\le a}$ for any of the truncated $N=N_i(M)$. As $B_a$ is spanned by individual mode blocks, for $b\ge a$ the projection $e$ onto the weights through $a$ satisfies
\begin{equation}\label{eq:cutcorner}
                        e\in B_b,\qquad eB_be=B_a .
\end{equation}
In each matrix block of $B_b$ this just cuts down the first tensor factor. For a simple module $W$ with multiplicity space $Z$ the change is
\[
 e\,\End(W)\,e\simeq\End(eW),\qquad
          e(W\otimes Z)=eW\otimes Z .
\]
Distinct blocks with $eW\ne0$ stay distinct.

It follows that the lengths of $N_{\le a}$ are nondecreasing. Each is bounded by $f_i^2$, since every integral multiplicity is at most its square. Choose $a$ where all the lengths have stabilized for our finite list of $M,i$. For $b\ge a$ the projection $e$ then kills no simple summand in any of the truncations.

Decompose $N_{\le a}$ into simple summands $S$ and lift each by taking its span $B_b S$. In the displayed block this just replaces $eW\otimes\C v$ by $W\otimes\C v$ on the same multiplicity line. Thus the lifts are simple and decompose $N_{\le b}$. An isomorphism between two such summands at $a$ acts on the multiplicity lines in a single block. Tensoring that map with $\id_W$ gives the unique extension at $b$. By \eqref{eq:cutcorner} all these lifts are compatible.

Each union $\bigcup_{b\ge a} B_b S$ is an $A$-module, since any mode on a homogeneous vector occurs in some truncation. A nonzero submodule meets some $B_b S$ nontrivially. Its intersection with each larger truncation of this union is stable under the mode blocks, since the submodule is graded by $L_A(0)$. Simplicity at each larger cutoff gives the entire union. Isomorphisms at $a$ extend by the preceding paragraph, and any $A$-isomorphism restricts at $a$ since it preserves weights. Thus the multiplicity matrix is already the one at $a$, proving \textup{(1)} for the arbitrary finite list of $M$.

\emph{The case of mutual commutants.}
For \textup{(2)} assume $H$ simple and $U=\operatorname{Com}_H(A)$. Take $M=H$ alone and $a\ge1$. The complementary projection to $Q_0$ and the block $C_{10}(\omega_A)$ have common kernel precisely the copy of $\mathbf1$ given by the vacuum. Indeed the second block acts on $Q_0$ by $T_A$, and $\ker T_A=\operatorname{Com}_H(A)=U$ by \compref{prop:semiconf}{228}{Proposition~III.3.2} and our hypothesis. The cutoff on $s,t$ does not bound the weight of the state in \eqref{eq:branchletter}, so we can use $\omega_A$ even for $a=1$. This copy generates $Q$ over $E$ by simplicity. Hence for any $X$ in $\mathcal D$ restriction induces
\[
      \operatorname{Hom}_E(Q,Q\boxtimes X)
                   \simeq\operatorname{Hom}_{\mathcal D}(\mathbf1,X).
\]
The image of the vacuum lies in the common kernel tensored with $X$, and each possible restriction extends by tensoring the identity. Applying the displayed isomorphism to $Y\boxtimes X^\vee$ and using adjunction gives $\operatorname{Hom}_E(Q\boxtimes X,Q\boxtimes Y)\simeq\operatorname{Hom}_{\mathcal D}(X,Y)$ via tensoring with $\id_Q$. Thus $X\mapsto Q\boxtimes X$ is fully faithful. Its image is closed under subobjects by semisimplicity. The left submodule $E\subseteq Q\boxtimes Q^\vee$ is therefore $Q\boxtimes X$ for some $X\subseteq Q^\vee$. It contains the coevaluation, forcing $X=Q^\vee$ by a duality triangle.

In particular for every $b,s,t$ with $s,t$ retained, extension by linearity gives a surjection
\begin{equation}\label{eq:branchinterp}
        L_b\longrightarrow
           \operatorname{Hom}_{\mathcal D}(U^b\boxtimes Q_s,Q_t),
                      \qquad w\longmapsto C_{ts}(w).
\end{equation}
Indeed the images defining $E$ span, and maps from $U^b$ lift to their direct sum. The unit case gives the full matrix actions on the truncated multiplicities independently for all $i$, proving simplicity and inequivalence. If $L_i,L_k\ne0$ and $N_{bi}^k>0$, then $L_b\ne0$ and the coefficient maps for these fusion channels are independent, by prescribing one block at a time. Taking $k=0$ gives closure under fusion duals. Rigidity then gives closure under tensor products. This proves \textup{(2)}.
\end{proof}

\subsection{Leading terms of the branching functions}\label{sec:branchleading}

The next comparison works one simple constituent at a time. We write
\[
  D_W(t)=\sum_s\dim W_s\,e^{-t\Re s}
\]
for the unshifted graded dimension of an ordinary module, using the real part to allow an arbitrary lowest weight.

\begin{proposition}\label[proposition]{prop:branchgrowth}
In \cref{thm:relbranch} suppose $H$ is simple and let $P$ be any simple constituent of any $N_i(M)$. There is a constant $K>0$ depending only on the inclusion such that for $0<t\le1$
\begin{equation}\label{eq:branchgrowth}
         K^{-1}D_U(t)D_P(t)\le D_M(t)
                     \le K D_U(t)D_P(t).
\end{equation}
The inequalities allow infinite sums. In particular the two sides have the same range of convergence on this interval.
\end{proposition}

\begin{proof}
Replace $U$ by $\operatorname{Com}_H(A)$ as in the proof of \cref{thm:costrace}. This argument for the double commutant needs only simplicity of $H$. The coset stays the same. Every simple module of the new subalgebra restricts to a finite direct sum of simple modules of the original one, by conformality. Thus $P$ still occurs in some multiplicity space. Also the graded dimensions of the two subalgebras have bounded ratio in both directions on $0<t\le1$. Indeed for a regular VOA the simple graded dimensions are comparable by \compref{eq:effgrowth}{47}{(I.6.3)} and the Laurent expansions after inversion. Hence we may assume $U=\operatorname{Com}_H(A)$.

\emph{Count all the multiplicities together.}
Use the notation of \cref{thm:relbranch} with this single $M$ and write
\[
   Q_s=Q_s^M,\qquad d_s=\sum_a\dim N_a(M)_s,\qquad
                 G(t)=\sum_s d_s e^{-t\Re s}.
\]
Thus $d_s$ counts the simple summands of $Q_s$ with multiplicity. The character decomposition and the comparison for $U$ give
\begin{equation}\label{eq:branchcompare}
       D_M(t)\asymp D_U(t)G(t),\qquad D_P(t)\le G(t).
\end{equation}
To bound $G$ by $D_P$, group the weights into intervals of length $L$, a positive integer. Throughout the proof compare weights by their real parts. Thus $s\in I_b$ and $s<n$ below mean $\Re s\in I_b$ and $\Re s<n$, respectively. Write
\[
 I_b=[bL,(b+1)L),\qquad
        g_b=\sum_{s\in I_b}d_s,\qquad p_b=\sum_{s\in I_b}\dim P_s .
\]
We will show that one integer $C\ge1$ depending only on the inclusion works for every $L$ and every $b\in\Z$ in
\begin{equation}\label{eq:nearby}
      g_b\le C\left(\sum_{a<b}g_a+\sum_{a=b}^{b+C-1}p_a\right).
\end{equation}
The point of the strict inequality $a<b$ is that multiplying by a small geometric weight will make the first sum absorbable.

\emph{Start with one vector of $P$.}
Fix a copy $P\subseteq N_j(M)$, put $J=U^j$ and choose $0\ne p_*\in P_{s_*}$, viewed as a map $J\to Q_{s_*}$. For $X=U^i$ let
\[
 R_i(s)=\{C_{s s_*}(w)(\id_X\boxtimes p_*)\mid w\in L_i\}
           \subseteq\operatorname{Hom}_{\mathcal D}(X\boxtimes J,Q_s),
\]
using \eqref{eq:branchletter} linearly in $w$. We may take a separate cutoff for each finite set of weights, since the individual blocks do not depend on the cutoff. Two consequences of the single-block description of $E$ in \cref{thm:relbranch} will suffice.
\begin{enumerate}
\item The images of these maps for all $i$ span $Q_s$. Indeed at any cutoff retaining $s,s_*$ the $E$-module $Q^M$ is simple, so $p_*$ generates it. Hence $d_s\le C_0\sum_i\dim R_i(s)$, with $C_0$ bounding the number of simple summands in any product of two simples of $\mathcal D$.
\item We have $R_0(s)=P_s$ by the single-mode spanning property for $A$. In particular for $v\in L_{i^\vee}$, $x\in R_i(s)$ and coevaluation $\mathrm{coev}\colon\mathbf1\to X^\vee\boxtimes X$,
\begin{equation}\label{eq:branchreturn}
       B_{us}(x)=C_{us}(v)(\id_{X^\vee}\boxtimes x)
                  (\mathrm{coev}\boxtimes\id_J)\in P_u .
\end{equation}
Indeed the composite of the two blocks contracted with coevaluation is a block with unit label, by closure of $E$ under multiplication. Take a cutoff retaining all three weights.
\end{enumerate}
Thus we can test all input spaces $R_i(s)$ by looking for a return to $P$.

\emph{An insertion with a prescribed collision.}
For $i=0$ the interval estimate for $R_0$ is immediate. Take $i\ne0$ with $L_i\ne0$. By \cref{thm:relbranch}\textup{(2)} we may fix $0\ne v\in(L_{i^\vee})_l$. By \eqref{eq:branchinterp} on $H$, choose finitely many $w_r\in(L_i)_r$ so that on $U^{i^\vee}\otimes v$ the sum of the weight-zero outputs is exactly
\[
             U^i\boxtimes U^{i^\vee}
                  \xrightarrow{\ \mathrm{ev}\ }\mathbf1
                  \xrightarrow{\ \vac\ } Q_0^H .
\]
Here the evaluation $U^i\boxtimes U^{i^\vee}\to\mathbf1$ is chosen for the coevaluation $\mathbf1\to U^{i^\vee}\boxtimes U^i$. We can arrange at the same time that the output is zero at every negative weight. Indeed with $S_A=T_A+L_A(0)$ the derivative identity gives
\[
                C_{pl}(S_A w)=(p-l)C_{pl}(w).
\]
For $w$ of weight $r$ the derivative contributes $p-l-r$ and the grading contributes $r$. Apply to $\sum_r w_r$ a polynomial in $S_A+l$ taking value one at zero and zero at the finitely many negative output weights. Denote the resulting homogeneous components again by $w_r$. Only their sum is required to give these prescribed outputs.

\emph{Test an entire interval.}
Put $n=bL$. Work on one translate of $\Z$ in $I_b$, writing $s=s_0+k$, $0\le k<L$, with $n\le\Re s_0<n+1$. For each $s$ take an unknown polynomial $x_s(z)\in R_i(s)[z]$ of degree $<L$. Use $u$ for a possible intermediate multiplicity weight. Impose the following polynomial identities in $z$, linear in the unknown coefficients,
\begin{align}
 \sum_s C_{us}(v)(\id\boxtimes x_s(z))&=0
                  &&(u<n),\notag\\
 \sum_s z^{s-s_0}C_{us}(w_r)(\id\boxtimes x_s(z))&=0
                  &&(u<n,\ \text{all }r),\label{eq:blocktests}\\
 \sum_s B_{us}(x_s(z))&=0
                  &&(n\le u<n+CL).\notag
\end{align}
The first two rows remove earlier intervals from the expansions at zero and infinity, respectively. The last tests the return to $P$ in $C$ consecutive intervals. Its left side already vanishes for $u<n$ by the first row. Using polynomials of degree $<L$ gives $L$ unknowns per basis vector. The shifts in the second row then cost less than a factor of two in the number of equations.

\emph{Why a nonzero input must be detected.}
Suppose there is a nonzero solution. Divide by the largest common power of $1-z$. Choose $t$ in the interval and a projection $\gamma\colon Q_t\to U^a$ to a simple summand with $\gamma x_t(1)\ne0$. Consider the products with $w_r,v$ at $1,z$, respectively,
\[
 F_r(z)=\sum_{u,s}z^{u-l-s_0}
      \gamma C_{tu}(w_r)(\id\boxtimes C_{us}(v))
                (\id\boxtimes\id\boxtimes x_s(z)).
\]
These are morphisms from $X\boxtimes X^\vee\boxtimes X\boxtimes J$ to $U^a$. The input is $\sum_s z^{s-s_0}x_s(z)$, which cancels the dependence on $s$ in the displayed power.

Precompose with $\kappa=\id_X\boxtimes\mathrm{coev}\boxtimes\id_J$. We claim
\[
     \lim_{z\to1}\sum_r(1-z)^{r+l} F_r(z)\kappa
                                      =\gamma x_t(1)\ne0 .
\]
In the iterate \eqref{eq:branchiterate} a term of weight $p$ has factor
\[
       z^{s-s_0}(1-z)^p z^{t-p-s}=z^{t-s_0}((1-z)/z)^p .
\]
This factor is independent of $r$. Thus at each intermediate weight $p<0$ we may first sum the weight-$p$ outputs of the $w_r$ acting on $v$. This sum is zero by construction. At $p=0$ the vacuum preserves the input weight, leaving only $s=t$. The remaining contraction is the duality triangle
\[
   (\mathrm{ev}\boxtimes\id_X)(\id_X\boxtimes\mathrm{coev})=\id_X ,
\]
which proves the claim.

Consequently some scalar component $f$ of some $F_r(z)\kappa$ is nonzero. Its order at zero is greater than $(C-1)L-l$ by the last test and \eqref{eq:branchreturn}. To bound this order from above, keep \emph{all} components of this $F_r$ before precomposition. They span a continuation-invariant space of dimension $m$ bounded solely by the fusion rules. Indeed decompose $X\boxtimes J$ into simples. On each copy the channel changes are the inverse transpose changes of $U$ by the argument for \eqref{eq:branchiterate}, with the same external labels for all $s$. The coefficients $z^{s-s_0}x_s(z)$ are single-valued. More explicitly, on a simple summand $Y\subset X\boxtimes J$ the same continuation matrix acts for all $s$, on the channels from $X\boxtimes X^\vee\boxtimes Y$ to $U^a$. Thus summing in $s$ does not introduce a factor of $L$ into the dimension bound.

Write $h$ for the least weight among the $L_k$. Lower bounds at zero, one and infinity for this space are respectively
\[
                       -L-l,\qquad h-r-l,\qquad -3L+l .
\]
At zero the first test removes the terms with $u<n$. At infinity exchange the two fields, so that $w_r$ acts first on the input and $v$ acts last. The exchange on the two outside objects is independent of $s$. In this order we first sum $z^{s-s_0} C_{us}(w_r)(\id\boxtimes x_s(z))$, so the second test removes every $u<n$. Both identities persist on restriction to each simple summand of $X\boxtimes J$. The respective factors are $z^{u-l-s_0}$ times a polynomial of degree $<L$ and $z^{t-u-l}$ times one of degree $<2L$. Since $\Re s_0,\Re t<n+L$, these give the stated bounds. At $z=1$ use the iterate. All local powers are rational with bounded denominators since the common shift of the weights of $M$ cancels.

Include $f$ in a basis at zero, using its improved order $>(C-1)L-l$ and the bound $-L-l$ for the other $m-1$ entries. The sum in \compref{eq:sphereorders}{17}{(I.3.9)} is greater than
\[
                       (C-4m)L+m(h-r-l)
\]
and at most $\binom m2$. Since $L\ge1$, it suffices to choose $C>4m+\binom m2+m\max(0,r+l-h)$ for all the possible $m,r,l$. This is a finite requirement because $m$ is bounded by the fusion rules and $v,w_r$ were fixed for finitely many labels.

\emph{Count the tests and sum.}
The first two rows of \eqref{eq:blocktests} have degree $<2L$ and take values in morphism spaces of dimension at most a fixed multiple of $d_u$. The last has degree $<L$ and takes values in $P_u$. Thus the dimensions of its coefficient spaces over the indicated range of $u$ sum to at most $L\sum_{a=b}^{b+C-1}p_a$. Comparing the number of equations with the $L\sum_s\dim R_i(s)$ unknowns cancels $L$. The possible translates of $\Z$ are among $h_M-h_k+\Z$ for simple $U$-labels $k$, independently of the size of the interval. Summing over $i$ and these translates gives \eqref{eq:nearby}, increasing $C$ if needed. These bounds are independent of $M,P$.

For $0<t\le1$ choose $L=\lceil t^{-1}\log(2C+2)\rceil$ and $x=e^{-tL}$. Thus $e^{-1}/(2C+2)\le x\le1/(2C+2)$. Multiply \eqref{eq:nearby} by $x^b$ and sum through $b=B$. A given $g_a$ on the right is counted only from $b=a+1$ on, so
\[
 \sum_{b\le B}x^b g_b
     \le \frac{Cx}{1-x}\sum_{b\le B}x^b g_b
         +C\left(\sum_{j=0}^{C-1}x^{-j}\right)\sum_{a\le B+C-1}x^a p_a .
\]
The sums are finite by lower truncation. The first coefficient is less than $1/2$ and the second is bounded in terms of $C$. Move the first sum to the left and let $B$ increase. Since $x^{b+1}\le e^{-t\Re s}\le x^b$ for $s\in I_b$, we obtain $G(t)\le K'D_P(t)$. Now \eqref{eq:branchcompare} proves the result.
\end{proof}

For a graded inclusion $U\subseteq H$ of regular VOAs of CFT type, use $A,L_i^j,Z$ as in \cref{thm:costrace}. Set
\begin{equation}\label{eq:kwmatrix}
 \begin{aligned}
   a&=h_{\min}(H)-h_{\min}(U),& P_{ji}&=\dim(L_i^j)_a,\\
   \delta&=c_{\rm eff}(H)-c_{\rm eff}(U),& Q&=S_H P S_U^* .
 \end{aligned}
\end{equation}
Thus $P$ counts vectors, including their multiplicities. The least exponent in the matrix is $a-c(A)/24=-\delta/24$. By \eqref{eq:cosmod},
\begin{equation}\label{eq:kwlimit}
             \lim_{t\downarrow0} e^{-\pi^2\delta/(6t)}
                      Z(\vac,it/(2\pi))=Q .
\end{equation}
In particular $Q$ is real and nonnegative.

\begin{theorem}\label{thm:kw}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type, and use \eqref{eq:cosdec} and \eqref{eq:kwmatrix}. Then
\begin{equation}\label{eq:kw}
        L_i^j\ne0\quad\Longleftrightarrow\quad Q_{ji}>0 .
\end{equation}
In particular $Q_{00}>0$, and for each $L_i^j\ne0$ the ratio $Z(\vac,it)_{ji}/Z(\vac,it)_{00}$ tends to $Q_{ji}/Q_{00}>0$ as $t\downarrow0$. Every simple constituent $P'$ of every nonzero branching space satisfies
\[
       \log D_{P'}(t)=\frac{\pi^2\delta}{6t}+O(1)
                                 \qquad(t\downarrow0).
\]
No finiteness assumption on the coset is needed.
\end{theorem}

\begin{proof}
By \compref{eq:effgrowth}{47}{(I.6.3)} the ratio $D_{H^j}(t)/D_U(t)$ is comparable to $e^{\pi^2\delta/(6t)}$ near zero. Apply \cref{prop:branchgrowth} to obtain the estimate for $P'$. If $L_i^j\ne0$, it has such a constituent and
\[
      Z(\vac,it/(2\pi))_{ji}\ge e^{tc(A)/24}D_{P'}(t).
\]
Thus the corresponding limit in \eqref{eq:kwlimit} is strictly positive. The converse and the assertion on ratios follow from the same limit.
\end{proof}

\begin{corollary}\label[corollary]{cor:affinekw}
Let $\mathfrak p\subseteq\mathfrak g$ be an inclusion of complex semisimple Lie algebras. Take positive integral levels on the simple factors of $\mathfrak g$ and the induced levels on $\mathfrak p$. Index the integrable highest weight modules for the ambient and the smaller affine algebras by $j$ and $i$, respectively. Write $Z_{ji}$ for their branching functions normalized with the coset central charge. Put $P_{lk}$ equal to the multiplicity at coset conformal weight zero in the branching space for $(l,k)$. Then
\[
        \sum_{l,k} (S_{\mathfrak g})_{jl}\,
              \overline{(S_{\mathfrak p})_{ik}}\,P_{lk}>0
              \qquad\text{whenever } Z_{ji}\ne0 .
\]
Here the two matrices are the modular inversion matrices at the indicated levels.
\end{corollary}

\begin{proof}
Use the simple affine VOAs $U,H$ for the subalgebra and ambient algebra. The currents give the graded inclusion, since the integrable vacuum representation restricts integrably at the induced levels. The VOAs are regular by \cite[Proposition 3.3 and Theorem 3.7]{DLMReg} and self-contragredient by the invariant forms. Their simple modules are the integrable highest weight modules \cite{FZ}. The Sugawara formula gives strictly positive lowest weight for every nontrivial highest weight. Thus $a=0$ in \eqref{eq:kwmatrix}. Apply \cref{thm:kw}.
\end{proof}

This is the positivity assertion of Kac and Wakimoto \cite[Conjecture 2.5]{KW}, in the semisimple affine setting, with the multiplicity convention of their (2.5.4), cf.\ \cite[Section 1, (1) and footnote 3]{XKW}. Xu proves it and a statistical dimension formula for cofinite inclusions in type $A$ \cite[Theorem 3.4 and Corollary 3.5]{XKW}. Dong, Ren and Xu prove a dimension formula in a pseudo-unitary categorical setting \cite[Proposition 5.3]{DRXCos}. The argument here applies before establishing finiteness of the coset. The stronger Kac--Wakimoto hypothesis would require $(S_{\mathfrak g})_{jl}\overline{(S_{\mathfrak p})_{ik}}\ge0$ whenever $Z_{ji}\ne0$ and $P_{lk}>0$. See \cite[Sections 1 and 7]{DRXCos} for the distinction and counterexamples.

\section{Intrinsic labels and finiteness}\label{sec:intrinsic}

\subsection{Two-point traces on the branching spaces}

We first separate the ordered two-point traces. Write $m_H(a),m_U(i)$ for the channel counts in \compref{eq:m12}{26}{(I.4.1)} for the two VOAs. For either VOA the count for an insertion $b$ is $m(b)=\sum_{j,p}N_{bj}^p N_{b^\vee p}^j$, where $N_{bj}^p$ is the fusion multiplicity. We use the geometric change of coordinates
\[
 \begin{aligned}
 \mathcal U(y)&=y^{L(0)}(2\pi i)^{L(0)}
                    \exp\left(-\sum_{j\ge1}A_j L(j)\right),\\
 \exp\left(\sum_{j\ge1}A_j x^{j+1}\partial_x\right)x
                   &=\frac{\log(1+2\pi i x)}{2\pi i}.
 \end{aligned}
\]
With $y=e^{2\pi iz}$, $\log y=2\pi iz$ and $|q|<|y|<1$, an ordered trace on a space $M$ is
\[
 \tr_M\!\left(\mathcal Y(\mathcal U(1)w,1)
          \mathcal Z(\mathcal U(y)v,y)q^{L(0)-c/24}\right).
\]
Here $\mathcal Z$ goes from $M$ to an intermediate module and $\mathcal Y$ returns to $M$. In each use $L(j)$ and $c$ refer to the algebra of these modules. For multiplicity spaces they refer to $A$.

\begin{lemma}\label[lemma]{lem:costorus}
In \cref{lem:multsphere} take inputs from $M^{a^\vee,i^\vee}$ and $M^{a,i}$. The ordered traces \compref{eq:torusio}{27}{(I.4.2)} with the fields indexed by \eqref{eq:cosindices} have the continuation and half-period laws of \compref{lem:toruschannels}{27}{Lemma~I.4.4} with at most $m_H(a)m_U(i)$ channels. The matrices are those of $H$ tensored with the inverse transposes of those of $U$. The vertical expansions are given by \compref{eq:qst}{27}{(I.4.3)} for the multiplicity weights, and the horizontal expansion has the continued Fourier coefficients from the ordered domain.
\end{lemma}

\begin{proof}
Let $F_H,F_U$ be the columns of the ordered traces on the two VOAs with dual pairs of labels $a^\vee,a$ and $i^\vee,i$, respectively. The two inputs for $H$ are tensors. As in \eqref{eq:cosfour} the multiplicity traces form a matrix $G$, with rows indexed by $H$-channels. The geometric modification factors and we have formally
\begin{equation}\label{eq:torcos}
                     F_H(z,\tau)=G(z,\tau)F_U(z,\tau).
\end{equation}

To apply \cref{lem:solvecos} we check spanning by differentiation in both variables on the cover of $z\notin\Z+\Z\tau$. The $z$-derivative is obtained by inserting $T_U$ on the moving state \cite[Proposition 3.7]{HTor}. For the $\tau$-derivative use \cite[Theorem 2.4, (2.22)]{HTor} with $u=\omega_U$ and $l=1$ there. The last term inserts $o(\mathcal U(1)\omega_U)$ on the trace space, a nonzero multiple of $L_U(0)-c(U)/24$. All other terms are traces with changed input states and holomorphic scalar coefficients independent of the channel, finite by truncation. Thus spanning follows from independence as maps of the inputs \cite[Proposition 2.2]{HVer}. Passing to the difference variable loses no information by \compref{eq:qst}{27}{(I.4.3)}.

Take fixed roots of $y=e^{2\pi iz}$ and $q/y$ clearing the exponents. By \compref{eq:qst}{27}{(I.4.3)} the monomial from trace weight $s$ and intermediate weight $t$ is
\[
                   (q/y)^{s-c/24}\,y^{t-c/24},
\]
with the central charge of the corresponding algebra. Thus both powers are bounded below independently. The columns for $H,U$ converge on the product of punctured unit discs by \compref{lem:toruschannels}{27}{Lemma~I.4.4}. By \cref{lem:solvecos} so do the entries of $G$, and they continue holomorphically on the cover. This gives the vertical expansions. For the horizontal expansion continue from $y=-1/2$ to $-1$, using Cauchy's formula for the Fourier coefficients as in \compref{prop:modulespan}{26}{Proposition~I.4.3}.

The continuation and period matrices in \compref{lem:toruschannels}{27}{Lemma~I.4.4} and the modular matrices in \compref{eq:fusetorus}{28}{(I.4.4)} are invertible and independent of the inputs. Use the sum of the input weights for each slash operation. These weights add in \eqref{eq:torcos}, so for matrices $C_H,C_U$ on the two lists, full rank gives $G\mapsto C_H G C_U^{-1}$.
\end{proof}

\subsection{Separating the simple constituents of a branching space}
\label{sec:localcos}

There are two obstacles to using the two-point estimates for $A$. The spaces $M^{a,i}$ need not be simple, and even the same simple module can occur in several of them. We resolve both problems using just the copies of $A$ among the multiplicities. In particular the object used to separate them depends on the kernel of translation, which can be smaller than the space of weight zero.

Assume in this subsection that $H$ is strongly rational and $U\subseteq H$ is a regular graded vertex subalgebra of CFT type. Thus $U$ is also strongly rational. Use the ribbon category
\[
             \mathcal D=\operatorname{Rep}(H)^{\rm op}
                               \boxtimes\operatorname{Rep}(U).
\]
On an opposite category the associator and braiding are represented by the inverse arrows, and the twist by the inverse twist. Equivalently, dualization gives an equivalence from the category with reversed braiding and inverse twist to this opposite category. Denote the simple labels by $x=(a,i)$ and put $M^x=M^{a,i}$. Form the objects
\begin{equation}\label{eq:kernelcos}
       Q_s=\bigoplus_x x\otimes M^x_s,\qquad
       K=\ker(T_A\colon Q_0\longrightarrow Q_1).
\end{equation}
Here and below the ordinary vector spaces written after $\otimes$ are multiplicity spaces. All sums and kernels in the category are taken in individual weights or on finite truncations. In particular no completion of the category is required. The multiplicity of $x$ in $K$ equals $\dim\operatorname{Hom}_A(A,M^x)$ by evaluation at the vacuum. Indeed a vector killed by $T_A$ is killed by every $a_j$ for $a\in A$ and $j\ge0$, by descending induction using $[T_A,a_{j+1}]=-(j+1)a_j$. It therefore gives a module map from $A$ as in \compref{eq:vactrans}{55}{(I.7.1)}.

\begin{theorem}\label{thm:localcos}
The constant fields in \eqref{eq:cosio} make $K$ a connected \'etale algebra of trivial twist in $\mathcal D$. Let $\mathcal L=\mathcal D_K^0$ be the ribbon category of local left modules. A left action $\mu:K\boxtimes X\to X$ is local if $\mu c_{X,K}c_{K,X}=\mu$, where $c$ denotes the braiding. Each $Q_s$ is a local module. For simple $X$ of $\mathcal L$ put
\[
      P_X=\bigoplus_s\operatorname{Hom}_{\mathcal L}(X,Q_s).
\]
The following assertions hold on the labels with $P_X\ne0$.
\begin{enumerate}
\item These labels form a fusion subcategory of $\mathcal L$. The $P_X$ are simple pairwise inequivalent ordinary $A$-modules, $P_K=A$, and
\begin{equation}\label{eq:costyped}
    M^x=\bigoplus_X \operatorname{Hom}_{\mathcal D}(x,X)\otimes P_X
\end{equation}
as $A$-modules, with the forgetful functor understood.
\item For each triple there is an injective map
\begin{equation}\label{eq:localio}
   \operatorname{Hom}_{\mathcal L}(X\boxtimes_K Y,Z)^*
            \longrightarrow \mathcal I_{P_X P_Y}^{P_Z}(A).
\end{equation}
The images contain the actions of $A$ and are closed under skew symmetry and contragredience, with $P_{X^\vee}\simeq P_X'$. Products and iterates have the sphere expansions and changes of channel for the opposite ribbon category. In particular the fractional weight of $P_X$ gives the inverse twist of $X$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The fields as morphisms.}
For weights $r,s,t$ group \eqref{eq:cosio} into a map
\[
      \Phi_t\colon Q_r\boxtimes Q_s\longrightarrow Q_t.
\]
For each triple of labels use the tensor of the coefficient of weight $t$ with the morphism dual to the indices \eqref{eq:cosindices}. Explicitly, dual to an $H$-projection $p_\lambda:a\boxtimes b\to d$ we use the inclusion $j_\lambda:d\to a\boxtimes b$ satisfying $p_\nu j_\lambda=\delta_{\nu\lambda}\id_d$, as in \compref{eq:internalletter}{117}{(II.7.21)}. It is an arrow $a\boxtimes b\to d$ in the opposite category. The second factor is the $U$-projection itself. Write $\Phi(z)$ for the collection of these coefficients with powers $z^{t-r-s}$. Its unit is the vacuum of $A$ in the copy of $\mathbf1$ in $Q_0$. The action on a vacuum input on the right is creation by $e^{zT_A}$.

Associativity for these maps is the equality between the continued product and iterate, formed using the associator of $\mathcal D$. This follows by \cref{lem:multsphere}, since the changes on \eqref{eq:cosindices} are precisely dual to the changes for the morphisms just used. Likewise skew symmetry is
\[
               \Phi(z)=e^{zT_A}\Phi(e^{\pi i}z)c_{\mathcal D}
\]
with the positive half-turn convention for the braiding $c_{\mathcal D}$. These identities are tested on each triple of input labels and each output weight. In particular the braiding in the $H$-factor is represented by an inverse arrow. The assertions on iterates and skew symmetry use all multiplicity slots, including those of coincident weights.

On $Q=\bigoplus_{s\le a}Q_s$ for $a\ge1$ let $E$ be the subobject of the internal endomorphism algebra spanned by the blocks of $\Phi$, as for \eqref{eq:branchletter}. It is a unital algebra by \eqref{eq:branchiterate} with the two factors just described. The argument with a functional annihilating the iterate applies verbatim. Moreover $Q$ is simple over $E$. A nonzero submodule contains a copy of some $(a',i)$ in a weight space. The blocks with first $H$-label zero reach the entire retained part of $H^{a'}$ by the single-mode argument of \cref{thm:relbranch}. We detail the passage to other labels since a product to the vacuum might first appear outside the truncation.

Starting with the given copy, allow a single block to any weight. This collection of images is stable under further blocks by the same argument with \eqref{eq:branchiterate}, taking the three weights inside any sufficiently large truncation. It therefore contains all of $H^{a'}$ in multiplicity notation. An $H$-intertwining operator from $H^{(a')^\vee},H^{a'}$ to $H$ is nonzero, so at least one of the corresponding multiplicity fields is nonzero on these spaces. We reach the whole vacuum sector by the single-mode argument. Creation now reaches every label in every weight. Restriction back to the original cutoff proves simplicity, since only single blocks are needed at the two ends.

\emph{Constant fields and relative tensor products.}
On $K$ in the first input the derivative of $\Phi(z)$ vanishes, so the only power is zero. Write $\mu$ for these constant maps. Products of two elements of $K$ are again in $K$ by the translation identity. The unit, associativity and skew identities give a commutative algebra on $K$ acting on all $Q_s$. It is connected since the copy of $A$ has a one-dimensional weight-zero space. For each simple summand $x=(a,i)$ of $Q_s$ we have $s\equiv h(H^a)-h(U^i)\bmod\Z$. The opposite category in the first factor therefore gives $\theta_x=e^{-2\pi i s}$. In particular $K$ has trivial twist, and the balancing identity makes every $Q_s$ local since its twist is scalar.

Use the right action obtained by braiding the constant input to the left. The relative tensor product is the coequalizer of the right and left actions on the two factors. Each $\Phi_t$ factors through a morphism
\begin{equation}\label{eq:locprod}
                Q_r\boxtimes_K Q_s\longrightarrow Q_t .
\end{equation}
Indeed associativity with the first input in $K$ gives left linearity. With the middle input in $K$, the inner iterate at difference $z_1-z_2$ is the right action followed by $e^{(z_1-z_2)T_A}$, by skew symmetry. Translation of the outer field from $z_2$ to $z_1$ gives exactly the balancing relation for the right action on $Q_r$ and the left action on $Q_s$. In these calculations the constant input can be moved to either side by braiding. Thus the image of an ideal of $K$ acting on $Q$ is stable under $E$. If $I$ is a nonzero ideal, then $IQ$ contains $I$ by creation, so $IQ=Q$ by simplicity over $E$. Hence $I^nQ=Q$ for every $n\ge1$, excluding a nonzero nilpotent ideal. As in the proof of \compref{thm:unitary}{129}{Theorem~II.5.8}, \cite[Theorem 7.1]{CSZ} and \cite[Proposition 2.7]{DMNO} imply separability.

We verify the nonvanishing needed for the dimension formulas of Kirillov and Ostrik, since the simple categorical dimensions need not all be positive. For the unit projection $\epsilon\colon K\to\mathbf1$ the pairing $\epsilon\mu$ is nondegenerate by \cite[Remark 3.4]{DMNO}. Its inverse tensor $b$ is central for the two actions by associativity. The space of such tensors is one-dimensional, since contraction with the pairing identifies it with the endomorphisms of the regular module and $K$ is connected. A bimodule section of multiplication applied to the unit is such a tensor and has nonzero product. Thus $\epsilon\mu b\ne0$. This is the ribbon dimension $\dim_{\mathcal D}K$. Indeed the ribbon trace inserts the braiding and a twist on one leg between $b$ and $\epsilon\mu$. The twist is trivial and $\epsilon\mu$ is symmetric under braiding, so both can be omitted. This verifies the nonvanishing in \cite[Definition 1.11]{KiO}. Consequently $\mathcal L$ is modular and
\begin{equation}\label{eq:localdim}
 d_X:=\dim_{\mathcal L}X=\frac{\dim_{\mathcal D}X}{\dim_{\mathcal D}K},
 \qquad \sum_X d_X^2=
                    \frac{\dim\mathcal D}{(\dim_{\mathcal D}K)^2}
\end{equation}
by \cite[Theorems 1.17, 1.18 and 4.5]{KiO}. Here $\dim\mathcal D$ denotes the sum of the squared ribbon dimensions. All simple ribbon dimensions are real and nonzero.

\emph{Interpolation in the local category.}
The maps \eqref{eq:locprod} obey the same associativity and exchange identities now in $\mathcal L$. Indeed the iterated quotient onto the relative product is epic, and precomposition gives the original identities with the induced associator and braiding. Coefficients after decomposition in $\mathcal L$ are linear combinations of the old ones, using fixed maps on the finite label multiplicities. The $A$-action commutes with $K$ by the constant-field identities. This gives the decomposition \eqref{eq:costyped} into ordinary modules and the map \eqref{eq:localio}, with the indicated changes of channel. The unit multiplicity is $A$, since maps out of $K$ are maps out of $\mathbf1$ on forgetting. The twist assertion follows from the scalar twist on $Q_s$.

Apply the single-block argument in $\mathcal L$ to \eqref{eq:locprod}. The resulting algebra again acts simply on $Q$, since any stable subobject is stable on forgetting by the quotient formula. Its action is faithful by construction, so its module category is semisimple as in \cref{thm:relbranch}. The common kernel of the complementary projection to weight zero and the block of $\omega_A$ from zero to one is now exactly $K$, the tensor unit of $\mathcal L$. The proof of \eqref{eq:branchinterp} gives the surjections
\begin{equation}\label{eq:locinterp}
       P_X\longrightarrow
               \operatorname{Hom}_{\mathcal L}(X\boxtimes_K Q_s,Q_t)
\end{equation}
for every $X,s,t$. As there, these give simplicity, inequivalence, fusion closure and injectivity in \eqref{eq:localio}.

For the pairing assertion, the field to the unit for $X^\vee,X$ is nonzero by \eqref{eq:locinterp}. It identifies $P_{X^\vee}$ with the contragredient of $P_X$ by simplicity, the invariant form on $A$ and the contragredient and skew isomorphisms for intertwining operators. To see closure of the subspaces under adjoints, compose a field to $P_Z$ with this pairing for $Z^\vee,Z$ and take the vacuum coefficient. Associate instead with the first two inputs together. This expresses the corresponding three-point coefficient using the fields for $Z^\vee,X$ to $Y^\vee$ and the pairing for $Y^\vee,Y$. More explicitly, on the label indices this is the isomorphism obtained by writing
\[
      \operatorname{Hom}_{\mathcal L}(Z^\vee\boxtimes_K X
                                  \boxtimes_K Y,K)
\]
first with the last two inputs fused and then with the first two fused. On the states the two pairings give the usual adjoint change of coordinates by \cite[(4.54)]{LiReg}, with the nonzero normalization factors of the two unit fields. Nondegeneracy of the pairings gives the assertion for operators. This also verifies that the inverse transposes of the local channel changes have the unit conventions of \compref{sec:fusion}{15}{Section~I.3}.
\end{proof}

\subsection{All local labels occur}\label{sec:localtor}

Continue with $H$ strongly rational and $U$ regular as in \cref{thm:localcos}. Write $\mathcal C=\mathcal L^{\rm op}$ with the ribbon convention of \cref{sec:localcos}, and denote its tensor product simply by $\boxtimes$. Until occurrence is proved let $\mathcal B$ be the full fusion subcategory on the labels with $P_X\ne0$. We use only the operator spaces \eqref{eq:localio} on these modules. Thus a morphism $X\boxtimes Y\to Z$ in $\mathcal B$ specifies a field, and the operator to the tensor product means the column of fields for the projections onto simple summands. We do not assume that the modules of $A$ have a tensor category structure.

\begin{lemma}\label[lemma]{lem:localtor}
The ordered two-point traces \compref{eq:torusio}{27}{(I.4.2)} for these fields have the continuations, changes of order and modular invariance of the span in \compref{lem:toruschannels}{27}{Lemma~I.4.4}, with the channel counts of $\mathcal B$. Near a collision they have the iterate expansions with the same geometric modification as in \cite[Theorem 4.3]{HTor}. In particular all the ordinary one-point functions of the $P_X$ converge on $\HH$.
\end{lemma}

\begin{proof}
\emph{Extract the traces.}
The calculation of \cref{lem:costorus} works for two arbitrary external labels, using the corresponding spaces of ordered channels for $H,U$. Indeed the rank argument there uses \cite[Proposition 2.2]{HVer} for arbitrary input labels. Under a modular substitution use the sum of the two external weights as slash weight. The matrices are independent of the input vectors, including the choice of their weights.

Fix external states of $P_X,P_{X'}$. First take their components in $M^x,M^{x'}$ using arbitrary maps $x\to X,x'\to X'$ in $\mathcal D$. Each trace in the calculation just recalled is a linear combination of the desired traces. In fact use \eqref{eq:costyped} at the two intermediate positions and expand the fixed morphisms \eqref{eq:locprod} in bases of local morphisms. Taking the ordinary traces over the finite multiplicity indices gives constants independent of the weights. The geometric modification acts on the $P$-factors since the Virasoro modes are modes of $A$.

Conversely, we can take each local trace on the larger spaces of morphisms in $\mathcal D$. We lift each channel once, independently of the weights. For a coefficient from $P_Y$ to $P_Z$ with insertion from $P_X$, lift the specified map $Z\to X\boxtimes_K Y$ to
\[
                j\colon Z\longrightarrow X\boxtimes_{\mathcal D}Y
\]
as a map of left $K$-modules, with $K$ acting on $X$ in the target. This is possible since the quotient onto $X\boxtimes_K Y$ is left linear and the category of left modules is semisimple by separability \cite[Proposition 2.7]{DMNO}.

For an external state $v\colon X\to Q_r$ in $\mathcal L$, use
\begin{equation}\label{eq:traceblock}
    \operatorname{Hom}_{\mathcal D}(Y,Q_s)
        \longrightarrow\operatorname{Hom}_{\mathcal D}(Z,Q_t),
              \qquad f\longmapsto\Phi_t(v\boxtimes f)j .
\end{equation}
The result is $K$-linear even for arbitrary $f$, since the left action passes through $j$, $v$ and $\Phi_t$, all on the first factor. On $K$-linear $f$ we recover the desired coefficient by \eqref{eq:locprod}. Thus at each trace weight the product of blocks takes the full Hom space into its subspace of $K$-linear maps. The endomorphism induced on the quotient is zero. Thus the trace on the full space equals the trace on the $K$-linear maps.

Expanding the fixed objects in simples of $\mathcal D$ now gives a finite linear combination of the original multiplicity traces with the chosen external components. This proves equality of the spans, hence the analytic continuation and modular assertion.

\emph{Collision and exchange.}
First fix one coefficient of $q$. In the ordered domain it is a trace over a single weight space of a product of sphere fields, summed over the intermediate weights. Its continuation to the collision is the iterate by \cref{thm:localcos}, in the additive difference variable with $\mathcal U$ acting on the result. The change of coordinates uses \cite[(1.4)--(1.5)]{HTor}, which follows from the Virasoro commutator on the individual fields. The finitely many lowest weights bound the collision powers below, independently of the trace weight.

To pass to the full trace, use a root of the difference coordinate to clear fractional powers. Extract Laurent coefficients on a small circle around the collision. For small $|q|$ continue the Fourier expansion along the circle from the ordered strip. On each successive arc use a simply connected neighborhood avoiding the collision, uniformly for small $|q|$. On a fixed root cover of the punctured $q$-disc, monodromy in $q$ is trivial at the start by \compref{eq:qst}{27}{(I.4.3)} and stays trivial by continuation. Thus the Fourier coefficients continue by Cauchy's formula and the Laurent expansion in the root of $q$ converges normally on compact subsets. After a full turn in the root of the difference coordinate every coefficient returns to its initial value by the sphere iterate. The trace therefore does too, and we can integrate the series term by term. For small $|q|$ this identifies each collision coefficient with the corresponding iterate trace. In particular the coefficients below the common lower bound are zero.

Continue in $\tau$, keeping the circle smaller than the distance to the other lattice points. The radius may be chosen locally and Cauchy's formula is independent of this choice. Trivial monodromy around the collision on the chosen root cover persists by continuation. The collision coefficients are therefore holomorphic on $\HH$, and those below the bound vanish identically. Each coefficient has the same multiplier under $\tau\mapsto\tau+1$ as the original ordered trace, by the expansion near infinity. On removing that multiplier, its Laurent series in $q$ converges for $0<|q|<1$. Thus the trace series obtained for each coefficient near infinity converges throughout $\HH$, and the Laurent expansion at the collision is the convergent iterate. Skew symmetry gives exchange by comparison with the other order. For cyclic permutation use the finite-level calculation \compref{eq:qst}{27}{(I.4.3)}.

Taking one of the two inputs to be the vacuum gives the assertion on one-point functions.
\end{proof}

For a state $v\in A$ of ordinary weight $k$ write
\[
        Z_X(v,\tau)=\tr_{P_X} o(\mathcal U(1)v)q^{L_A(0)-c(A)/24}.
\]
The bracket weight of $\mathcal U(1)v$ is $k$. Put
\begin{equation}\label{eq:localS}
       s=(S_H)_{00}\overline{(S_U)_{00}}\dim_{\mathcal D}K,\qquad
       B_{XY}=\tr_{\mathcal C}\!\big(c_{Y,X}c_{X,Y}\big),
\end{equation}
where $c$ denotes braiding and the trace in the second formula is the ribbon trace. We use $-1/\tau$ as the factor on input states for the \emph{inverse} of the usual inversion matrix. This accounts for the absence of a dual in the first index of $B$.

\begin{theorem}\label{thm:alllocal}
Every simple local label in \cref{thm:localcos} occurs. The complete one-point functions of these simple constituents satisfy
\begin{equation}\label{eq:resS}
 Z_X\big((-1/\tau)^{L_A(0)}v,-1/\tau\big)
                    =s\sum_Y B_{XY} Z_Y(v,\tau).
\end{equation}
For the usual inversion the matrix is $(s B_{X^\vee Y})_{X,Y}$, and translation acts by $\theta_X e^{-2\pi i c(A)/24}$ with the twist of $\mathcal C$. Thus the matrices form a modular representation of $\mathcal C$.
\end{theorem}

\begin{proof}
\emph{The vacuum row.}
Apply \eqref{eq:cosmod} to the pair $(0,0)$ and use \eqref{eq:costyped}. The coefficient of $Z_Y$ is
\[
      (S_H)_{00}\overline{(S_U)_{00}}\dim_{\mathcal D}Y=s d_Y
\]
by \eqref{eq:localdim} and \cite[Theorem 3.10]{DLN}. This holds for either inversion since the vacuum row is real and unchanged by duality. Initially $Y$ ranges only over $\mathcal B$.

\emph{Moving an insertion through a period.}
We give the two-point argument for this system. It is the calculation of \cite[Lemma 5.1 and Theorem 5.2, (5.6)--(5.9)]{McR}, following \cite[Section 4]{HVer}. In that theorem the ambient category of modules is already available. Here the analytic input is \cref{lem:localtor} and the coevaluation will be inserted by \eqref{eq:locinterp}. We describe the two expansions to specify where these facts suffice.

Fix $X$ in $\mathcal B$, with evaluation $e\colon X^\vee\boxtimes X\to K$ and coevaluation $i\colon K\to X\boxtimes X^\vee$ in $\mathcal C$. Write $\mathcal Y_{X,Y}$ for the column to $X\boxtimes Y$. For a morphism
$g\colon (X\boxtimes X^\vee)\boxtimes Y\to Y$ let $T_Y(g,b;\tau)$ be the geometrically modified trace on $P_Y$ of the corresponding field with input $b$ in the column of states for $X\boxtimes X^\vee$. Thus for input $i(v)$ and $g(i\boxtimes\id_Y)=\lambda\id_Y$ the trace is $\lambda Z_Y(v,\tau)$. We suppress associators and unit maps in the following two morphisms,
\[
 \begin{aligned}
          g_X&=\id_X\boxtimes e ,\\
          g'_Y&=(e\boxtimes\id_Y)
                 (\id_{X^\vee}\boxtimes c_{Y,X}c_{X,Y})
                 (c_{X,X^\vee}\boxtimes\id_Y)
                 (\theta_X\boxtimes\id_{X^\vee}\boxtimes\id_Y).
 \end{aligned}
\]
For $w\in P_X,w'\in P_{X^\vee}$ compare the two expansions with
$b(z)=\mathcal Y_{X,X^\vee}(w,e^{\log z-2\pi i})w'$. They give the coefficientwise identity
\begin{equation}\label{eq:loopcompare}
 T_X\big(g_X,(-1/\tau)^{L_A(0)}b(z);-1/\tau\big)
             =\sum_{Y\in\mathcal B} s d_Y T_Y(g'_Y,b(z);\tau).
\end{equation}

Here are details of the comparison. On the torus of modulus $-1/\tau$ use the ordered trace on the vacuum module of the $X^\vee$-field at additive coordinate $(z+1)/\tau$ and the $X$-field at zero, contracted by $e$, with inputs scaled by $(-1/\tau)^{L_A(0)}$. As in \cite[(5.6)]{McR}, take $\arg(-1/\tau)=\pi-\arg\tau$ and arguments of the two small collision coordinates in $(-\pi,0)$. Take $z=-a+b\tau$ with $0<a,b<1$ sufficiently close to zero. Then $z+1$ lies in the fundamental open parallelogram and both collision coordinates $-z/\tau,-z$ are small.
\begin{enumerate}
\item Translating by the period $-1/\tau$ and cycling the two fields changes the trace space to $P_X$ by \compref{eq:qst}{27}{(I.4.3)}. The product then contracts the last two inputs with $e$. Reassociation gives $g_X$ in the first iterate. Moving the scaling through the inner field gives the left side of \eqref{eq:loopcompare}, since
\[
      \log(-z/\tau)-\log(-1/\tau)=\log z-2\pi i
\]
on this branch, with $\arg\tau<\arg z<\pi$.
\item For the second expansion start with $z+1$ close to zero inside the open parallelogram and fuse through the vacuum before changing the modulus. The vacuum row above applies term by term to the iterate, since rescaling the difference and the two external inputs gives the weight of its coefficient. Continue inside the parallelogram to the region where $z$ is small. The outside input is now $w'$ at $-z-1$, with $w$ at zero. Compared with $-z$, a term going from weight $u$ on $P_Y$ to weight $t$ on the label $D$ of $X\boxtimes Y$ acquires $e^{-2\pi i(u-t)}=\theta_D/\theta_Y$ by \compref{eq:qst}{27}{(I.4.3)}. By balancing this is $\theta_X$ times the double braiding on $X\boxtimes Y$. Returning to the iterate at $-z$ gives the same branch as in the first computation. Indeed the positive half-turn takes $\log z-2\pi i$ to $\log z-\pi i=\log(-z)$, so the skew identity reads
\[
 \mathcal Y_{X^\vee,X}(w',e^{\log(-z)})w
        = e^{-zT_A} c_{X,X^\vee}\,b(z).
\] These are exactly the three factors before evaluation in $g'_Y$ \cite[(5.7)--(5.8)]{McR}. The translation exponential from skew symmetry drops out since insertion of $\mathcal U(1)L_A(-1)$ gives $2\pi i$ times a commutator with $L_A(0)$ under the trace.
\end{enumerate}
The two expansions converge on a common open set by \cref{lem:localtor}. Comparison of coefficients is therefore valid, with arbitrary homogeneous $w,w'$.

In each fixed weight the coefficients of $b(z)$ as the two inputs vary span the full column of that weight. Indeed fix a nonzero homogeneous second input, a copy of $X^\vee$ in $Q_s$. By semisimplicity any map on $X\boxtimes_K X^\vee$ to $Q_t$ extends to $X\boxtimes_K Q_s$. Now use \eqref{eq:locinterp} to prescribe all its components at once. Thus we may substitute $i(v)$ in \eqref{eq:loopcompare}. This use of the full column avoids any assumption on other states at weight zero. Now $g_X(i\boxtimes\id_X)=\id_X$ by a duality triangle. The other composition is the partial ribbon trace of the double braiding on $X\boxtimes Y$, hence is the scalar $B_{XY}/d_Y$ on $Y$ \cite[(5.4)]{McR}. We obtain \eqref{eq:resS} on the labels of $\mathcal B$.

\emph{No missing labels.}
By \compref{lem:traceweight}{37}{Lemma~I.5.2} and invertibility of $\mathcal U(1)$, the complete one-point functions are linearly independent. This comparison also works for the union of two lists of simple ordinary modules once repetitions are removed.

Apply \eqref{eq:resS} twice to the vacuum row. The action of the central element $-I$ fixes the vacuum trace by self-contragredience. The coefficient of that trace gives
\[
     1=s^2\sum_{X\in\mathcal B}d_X^2 .
\]
On the other hand $s^2\sum_{X\in\mathcal C}d_X^2=1$ by \eqref{eq:localdim} and the squares of the two normalized vacuum rows. Every term $d_X^2$ is strictly positive. Hence $\mathcal B=\mathcal C$. The inverse matrix is as stated by the Hopf link formula for the square of the modular matrix \cite[(1.3)]{DLN}. Translation follows from the weights, and independence gives the group relations.
\end{proof}

\subsection{Reconstruction before regularity of the coset}

For a graded inclusion $U\subseteq H$ as in \cref{thm:localcos} write $r_A$ for the number of distinct isomorphism classes of simple $A$-modules occurring in the $L_i^a$ over \emph{all} $i,a$. Denote the category $\mathcal L^{\rm op}$ of \cref{thm:alllocal} by $\mathcal C_A$. These definitions initially use the inclusion.

\begin{theorem}\label{thm:cosrecover}
Let $H$ be strongly rational, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$.
\begin{enumerate}
\item The simple constituents $P_X$ and the spaces of fields \eqref{eq:localio} are intrinsic to $A$, up to relabeling and module isomorphism. So is $\mathcal C_A$ up to ribbon equivalence. In particular
\begin{equation}\label{eq:brank}
        r_A=\operatorname{rank}\mathcal C_A,\qquad
        r_A\le \operatorname{FPdim}\mathcal C_A
              =\frac{F(H)F(U)}{(\operatorname{FPdim}_{\mathcal D}K)^2}.
\end{equation}
All the $P_X$ have characters with finite strictly positive limiting ratios to the vacuum character on the positive imaginary axis at zero.
\item Fix a real number $C$ and an integer $r\ge1$. Among these cosets with $c(A)\le C$ and $r_A\le r$, the graded space, vacuum and degree $-1$ maps
\[
        A_i\times A_j\longrightarrow A_{j-1},\qquad
             (a,b)\longmapsto a_i b,\qquad 1\le i,j\le n_0,
\]
of \compref{eq:onedegree}{73}{(II.4.9)} determine the VOA up to isomorphism. Every isomorphism of these data restricts through weight $K_0$ to a map extending uniquely to a VOA isomorphism.

We give the cutoffs of \compref{eq:barecut}{119}{(II.7.25)} here since the linked preprint uses larger bounds. Take an integer $R\ge2$ bounding $\operatorname{FPdim}\mathcal C_A$ for both cosets. One may take any integer at least $\max\{2,D(r)\}$ by \compref{prop:effchars}{23}{Proposition~I.3.7}, where $D(1)=1$ and $D(r)=\exp(90\cdot 2^r r^7)$ for $r\ge2$. As in \compref{eq:wordlength}{116}{(II.7.15)} put $\rho=R-1$ and let $j_R$ be the least positive integer with $(1-1/\rho)^{j_R}\le1/2$. Set
\[
 \begin{aligned}
 a_*&=\max\{0,C/24+(R-1)/2\},&
 J(d,t)&=(d-1)(t+d/12),\\
 n(R)&=4\lfloor\rho^{j_R/2}\rfloor,&
 u&=\lceil\log_2(2n(R))\rceil .
 \end{aligned}
\]
One may take $u=0$ if in both systems $(P_X)_0=0$ for every nonunit simple summand $X$ of a product $Y^\vee\boxtimes Y$. In particular this holds when all nonvacuum $P_X$ have positive lowest weight. For $s=3,5$ put
\[
 D_s=\max\{2R,\lceil R^{s/2}\rceil\},\qquad
 L_s(t)=(3sD_s+1)t+(s-2)\binom{D_s}{2} .
\]
Use $L=L_5$, or $L=L_3$ if all nonvacuum $P_X$ have positive lowest weight in both systems. With superscript $\circ$ denoting iteration, take
\[
 \begin{aligned}
 H_0&=\lceil\max\{R,C/4+5(R-1)/2,a_*+J(R,a_*)\}\rceil,\\
 b_*&=L_3^{\circ u}(H_0),\qquad K_0=L^{\circ 2}(b_*),\qquad
 P_*=3L^{\circ 5}(b_*),\\
 n_0&=\max\{P_*+1,\lceil b_*+J(2R,b_*)+RP_*/6\rceil\} .
 \end{aligned}
\]
\item If $A$ is $C_2$-cofinite, it is strongly rational, the modules and intertwining spaces in \textup{(1)} are exhaustive and $\operatorname{Rep}(A)\simeq\mathcal C_A$ as ribbon categories.
\end{enumerate}
Neither \textup{(1)} nor \textup{(2)} requires $C_2$-cofiniteness of $A$ or a sign condition on the lowest weights.
\end{theorem}

In particular, taking $U=\C\vac$ allows comparisons with arbitrary strongly rational VOAs. There is no requirement that an isomorphism extend to the ambient algebras.

\begin{proof}
The rank and dimension statements follow from \cref{thm:alllocal} and \cite[Corollary 3.32]{DMNO}. Apply \eqref{eq:resS} to the characters. Their minimum exponent is $-\delta/24$ by \eqref{eq:cosmin} and \eqref{eq:costyped}, where $\delta=c_{\rm eff}(H)-c_{\rm eff}(U)=c(A)-24a$ and $a$ is the least of the lowest weights of the $P_X$. No row can lose this leading term by cancellation, by the lower bound on the size of each constituent from \cref{thm:kw}. This proves the assertion on ratios.

\emph{The intrinsic list and fields.}
Identify the cosets in two realizations of the same $A$. Its complete vacuum trace has the same inverse modular transform in both realizations. Every coefficient in its expansion \eqref{eq:resS} is nonzero. By \compref{lem:traceweight}{37}{Lemma~I.5.2} applied to the union after removing repetitions, the two lists of modules therefore coincide up to isomorphism. Identify them and use the same pairings.

For each triple take a basis of the \emph{sum} of the two proposed spaces of fields inside the space of intertwining operators for $A$. Both lists are finite, even if we have no dimension bound on the full intertwining space. The vacuum iterate \compref{eq:crossvac}{111}{(II.7.1)} is fixed by the module actions and pairings. Its expansion at zero has a unique coefficient tensor in these bases by \compref{lem:pointspan}{224}{Lemma~IV.2.10}\textup{(1)}. For each intermediate label $k$ this tensor has the form
\[
                   \sum_\alpha J_\alpha^k\otimes I_\alpha^k
\]
in paired bases of either system, by the duality argument of \compref{lem:pairedvac}{111}{Lemma~II.7.2}. Contracting the first factor with all linear functionals gives exactly the proposed space of $I$'s. Hence these spaces coincide for every triple. Independence of products and iterates now identifies the changes of channel. Skew symmetry gives the same exchange maps and the weights give the same twists. This proves the remaining assertions of \textup{(1)}.

\emph{Recognition in bounded weights.}
For \textup{(2)} we have only a finite table. Apply \compref{thm:barerecover}{110}{Theorem~II.7.1} with the $P_X$ as the simple objects and the images of \eqref{eq:localio} as the operator spaces. The following checks replace the use of strong rationality.

\begin{enumerate}
\item The sphere expansions and pairings are given by \cref{thm:localcos}. They work for any fixed number of insertions used in \compref{sec:loopdensity}{113}{Section~II.7.2}. Indeed separate the products of the $H$-operators using the ordered $U$-products as in \eqref{eq:cosfour}. At an ordinary point these have full span by differentiation in every moving variable and independence of products, proved successively from the innermost coefficients. At a nested collision the formal solution is convergent by \cref{lem:solvecos} applied in roots of the successive ratios of coordinates. As in \cref{lem:costorus}, the exponent of each ratio is an intermediate weight up to a fixed shift, hence bounded below. Passing to the relative products as in \eqref{eq:locprod} gives the asserted local expansions. Equivalently, the fixed composable contractions in the local category may be lifted one at a time as in \eqref{eq:traceblock}. The constants are independent of the intermediate weights. This supplies the continuation argument with the additional pair in \compref{eq:extraprobe}{114}{(II.7.14)}.
\item The estimates \compref{eq:minweight}{19}{(I.3.15)} and \compref{eq:fpchannels}{20}{(I.3.18)} apply unchanged. The first uses only the four-point changes, the unit pairing and the Wronskian. The second is numerical. In particular $h_{\min}\ge-(R-1)/2$. The full traces have the modular law of \cref{thm:alllocal}, with no zero in the vacuum row. As this is a modular representation of $\mathcal C_A$, its kernel contains a principal congruence subgroup by \cite[Theorem II]{DLN}. Thus \compref{eq:levelval}{22}{(I.3.22)} gives the same upper bound $c(A)/24+J(R,\delta/24)$ on the lowest weights as for the original proof. Here $\delta\ge0$ by \cref{cor:subalgebras}, and $\delta/24=c(A)/24-a\le C/24+(R-1)/2$.
\item By \cref{lem:localtor}, the two-point argument of \compref{prop:modulespan}{26}{Proposition~I.4.3} gives the spanning conclusion with
\[
                  C(l)=c(A)/8-h_{\min}+(R-1)/4.
\]
Indeed the number of ordered channels is at most $R$ by \compref{eq:fpchannels}{20}{(I.3.18)}. The horizontal channel on the vacuum is nonzero by the same leading pairing, and \compref{lem:fixedtranspose}{16}{Lemma~I.3.1} uses just the sphere expansions and pairings already checked. The Wronskian of the three half-period spaces suffices without any gain from spacing or unitarity. For the inverse tensors use the vacuum iterate column. Its changes along the torus are fixed by the sphere data and its modular matrices by \cref{thm:alllocal}. This is the bound needed for \compref{eq:generalthresh}{32}{(I.4.9)}.
\end{enumerate}
The proof of \compref{thm:vacmatrix}{117}{Theorem~II.7.6} uses the block maps \compref{eq:internalletter}{117}{(II.7.21)} in the opposite category and the kernel of translation. On the present simple modules only $A$ has a vector killed by translation, by the vacuum homomorphism property. The argument gives \compref{eq:unittensor}{113}{(II.7.11)} with the same bounds. Then \compref{prop:loopdensity}{114}{Theorem~II.7.4} applies by the first check and the nondegenerate Hopf link matrix of \cref{thm:alllocal}. We have thus supplied both estimates preceding Step 1 of \compref{thm:barerecover}{110}{Theorem~II.7.1}. Its four steps recover the actions, the spaces of fields, their fusing and exchange matrices, and finally all coefficients by \compref{lem:recoverall}{34}{Lemma~I.4.7}. The same uniqueness argument applies. This proves \textup{(2)}.

Finally, if $A$ is $C_2$-cofinite, \cref{thm:costrace} gives strong rationality and exhaustion of the simple modules. The modular matrices are exactly those of \cref{thm:alllocal} by independence of full traces. Verlinde's formula gives equality of the fusion multiplicities, so \eqref{eq:localio} is onto. The associativity, braiding and twist identifications of \cref{thm:localcos} now give \textup{(3)}.
\end{proof}

One case will be useful in the applications. If
\begin{equation}\label{eq:cospos}
       (L_i^a)_{\le0}=0\qquad\text{for }(a,i)\ne(0,0),
\end{equation}
then $K=\mathbf1$ in \eqref{eq:kernelcos}. Thus all the $M^{a,i}$ are nonzero, simple and pairwise inequivalent. The fields are exactly those indexed by \eqref{eq:cosindices} and
\[
                  \mathcal C_A\simeq
                   \operatorname{Rep}(H)\boxtimes\operatorname{Rep}(U)^{\rm rev}.
\]
In fact these conclusions require only $K=\mathbf1$. The stronger condition \eqref{eq:cospos} supplies positivity. If $H$ is holomorphic it amounts to $\ker L_A(0)|_H=U$ by \cref{thm:costrace}. Thus it holds, for instance, for mutual commutants in this case when $\operatorname{Rep}(U)$ is unitarizable as a fusion category, by \cref{prop:coszero}.

\subsection{Finiteness with no bound on the two ambient charges}
\label{sec:cosfinite}

The following finiteness statement requires an argument on the coset itself. Tensoring both members of an inclusion with the same strongly rational VOA leaves the coset unchanged and can increase both charges and both ranks without bound.

\begin{theorem}\label{thm:cosfinite}
Fix a real number $C$ and an integer $r\ge1$. Among the cosets $A=\operatorname{Com}_H(U)$ for strongly rational $H$ and regular graded vertex subalgebras $U$ of CFT type, only finitely many isomorphism classes occur if
\[
                c(A)\le C,\qquad r_A\le r .
\]
Here $r_A$ counts the distinct simple constituents of all branching spaces as in \cref{thm:cosrecover}. In particular no regularity of $A$ is assumed.
\end{theorem}

The trivial subalgebra gives back \compref{thm:rankintro}{3}{Theorem~I.1.1}. For finiteness we use the same rigidity input as there, applied to the ambient VOA. The inclusion used to realize a table may vary from point to point.

\begin{proof}
\emph{Fixing the data.}
By \cref{thm:alllocal} and rank finiteness \cite[Theorem 3.1]{BNRW}, we may fix the labeled ribbon category $\mathcal C_A=\mathcal C$. We may also fix the character vector of the $P_X$. Indeed the argument in \compref{sec:twovalues}{20}{Section~I.3.4} applies to this list alone. The four-point systems and pairings in \cref{thm:localcos} give \compref{eq:singleio}{19}{(I.3.14)} and \compref{eq:minweight}{19}{(I.3.15)}. By \cref{thm:alllocal} the symmetric matrix $S$ exchanges the two character vectors at $i/2$ and $2i$, giving \compref{eq:twovalues}{20}{(I.3.16)}. Thus \compref{eq:twovaluebound}{21}{(I.3.19)} bounds both the coefficients of nonpositive exponent and the absolute values of the exponents at which they are nonzero. As in \compref{sec:twovalues}{20}{Section~I.3.4} there are only finitely many choices of $S,T$. For each choice, apply \compref{eq:charnorm}{14}{(I.2.8)} to differences. The nonpositive terms determine the vector by the maximum principle. The vacuum character fixes $c(A)$.

For the fields \eqref{eq:localio} take the finite tables of \compref{sec:localfamily}{33}{Section~I.4.4}, including the inverse pairings. All changes of channel in the chosen fusion bases are fixed. Let $X'$ be the set of realized tables and $Z'$ its reduced closure. Fix an irreducible component $D$ of $Z'$ and a point $x\in D\cap X'$ with a realizing inclusion $U\subseteq H$.

Over $R_x=\bigo_{D,x}$ reconstruct all fields as in \compref{sec:localfamily}{33}{Section~I.4.4}, using the spanning and weight estimates checked in \cref{thm:cosrecover}. Write $\mathcal P_X$ for the graded spaces so obtained and $\mathcal A$ for the VOA on the vacuum label. They are free in each weight. At each finite cutoff the formulas give the actual tables at all realized points in some neighborhood of $x$.

\emph{Putting the coset family back into the ambient algebra.}
By \eqref{eq:costyped}, setting $D_{iX}=\operatorname{Hom}_{\mathcal D}((0,i),X)$, we have
\begin{equation}\label{eq:fixedambient}
        H=\bigoplus_{i,X} U^i\otimes D_{iX}\otimes P_X,\qquad
        \mathcal H^{(x)}=\bigoplus_{i,X} U^i\otimes D_{iX}\otimes\mathcal P_X .
\end{equation}
In the formula for $Y_H$ keep the $U$-operators and all coefficients on the multiplicity spaces $D_{iX}$ fixed at their values at $x$. Replace only the fields between the $P_X$ by their versions over $R_x$. We claim that this defines a family of VOAs on $\mathcal H^{(x)}$ with fiber $H$ at $x$ and coset $\mathcal A$ throughout.

We check the Jacobi identity first at an arbitrary realized table with the same labeled data. The key is that every numerical channel identity for the chosen inclusion can be read off at one point of the sphere. To see this, fix four external pairs of labels $(i,X)$ and take matrix entries on their multiplicity spaces $D_{iX}$. Each product of the proposed fields is then a sum of products of $U$-channels and $A$-channels. Its coefficients are contractions of the fixed numerical coefficients of $Y_H$ over the intermediate multiplicity spaces. The same is true for iterates and the exchanged products.

At the original inclusion express all three sums in the product basis, using the two changes of channel of \cref{thm:localcos} and of $U$. Their coefficient rows agree. Indeed the functions agree by Jacobi in $H$. With the other three points at $0,1,\infty$, evaluate at $z=2/3$. In each factor the columns obtained by varying the states span the channel space by \compref{lem:pointspan}{224}{Lemma~IV.2.10}. The two sets of inputs vary independently, so their tensor products span as well. This uses only the independence in \eqref{eq:localio}. The argument allows a zero coefficient on any missing intermediate summand.

These row equalities persist at every realized table because the changes of channel are fixed. Thus products, iterates and exchanged products give the same continuation. The weights and their multiplicities are those of $H$ by the fixed characters and $D_{iX}$. In particular the powers are integral, so the matrix coefficients are single-valued with finite pole orders at $0,1,\infty$. The three expansions of the resulting rational functions give Jacobi. The normalized unit fields give the vacuum and the actions of $U$ and the vacuum label as at the original inclusion. The sum of the two conformal vectors gives the grading and translation.

Each coefficient of the VOA identities involves finitely many products. The preceding check applies at every realized point where the formulas for these products are defined, hence the identities hold over $R_x$ by density. The pieces of \eqref{eq:fixedambient} are finite locally free of the same ranks as in $H$. The $U$-action is constant on the indicated factors. Its vacuum multiplicity is exactly $\mathcal A$ since
\[
    D_{0X}=\operatorname{Hom}_{\mathcal D}(\mathbf1,X)
                     \simeq\operatorname{Hom}_{\mathcal L}(K,X).
\]
Equivalently, taking the kernel of $(\omega_U)_0$ in \eqref{eq:fixedambient} selects this summand. This description commutes with base change.

\emph{Comparing cosets.}
We apply the local version of \compref{lem:commonfiber}{24}{Lemma~I.4.1}. For each finite cutoff the two reconstructed tables at any two base points are isomorphic on the realized part of a common dense open subset of $D$. Indeed intersect the two open sets of validity for the reconstruction at that cutoff. Since $D$ is an irreducible component of the closure of the realized tables, its realized part is dense in $D$. This gives condition \textup{(2)}. For \textup{(1)} we need to identify $\mathcal A$ with its special fiber over a collection of $R_x$-algebras detecting every nonzero element of $R_x$.

Use graded conjugacy in \compref{thm:reglift}{379}{Theorem~I.B.8}. The quotients by powers of the maximal ideal detect every nonzero element by the Krull intersection theorem. Over each quotient trivialize $\mathcal H^{(x)}$ by \compref{thm:split}{77}{Theorem~I.8.1} as in \compref{lem:commonfiber}{24}{Lemma~I.4.1}, starting with the identity at $x$. In the constant target the resulting embedding of $U$ and the original one agree modulo the maximal ideal. By \compref{thm:reglift}{379}{Theorem~I.B.8} they are conjugate by a graded exponential of a zero mode. The exponential fixes the ambient conformal vector since the zeroth mode of every weight-one vector kills it. It therefore identifies the two cosets with their conformal vectors. This proves \textup{(1)} and completes the proof.

\emph{Using only the rigidity of $H$.}
There is also a proof of condition \textup{(1)} that does not use the conjugacy theorem. Take the local maps $R_x\to\C[[t]]$ through $x$. To check \compref{lem:commonfiber}{24}{Lemma~I.4.1}\textup{(1)}, we first show that each $0\ne f\in R_x$ survives on some such curve. For a unit take the constant map.

For a nonunit work on an affine neighborhood where $f$ is regular. By Noether normalization take a finite map to $\mathbb A^d$, where $d=\dim D$. The image of the zero set of $f$ is a proper closed subset. Choose a line through the image of $x$ going outside this subset. Its inverse image contains a curve through $x$. Indeed it is cut out by $d-1$ equations and the map is finite, so every component through $x$ has dimension one and maps onto the line. Hence $f$ does not vanish identically on this curve. Normalize the curve and complete at a point over $x$ to obtain the desired map.

\emph{\hypertarget{proof-projectcoset}{Projecting differentiation to the coset.}}
Fix a local map $R_x\to\C[[t]]$. On the ambient family apply \compref{thm:split}{77}{Theorem~I.8.1} successively modulo the powers of $t$, lifting each preceding choice of bases as in \compref{lem:commonfiber}{24}{Lemma~I.4.1}. In each weight take the compatible limit. In the resulting constant ambient VOA denote differentiation by $\partial$. It preserves the grading, kills the vacuum and the ambient conformal vector, and differentiates every mode product. The subalgebra $U$ may move in this trivialization.

Use the decomposition \eqref{eq:fixedambient}, transported by this trivialization. Let $P$ project to the vacuum line of $U$ in the $i=0$ summand, with image $\mathcal A$. As in the proof of \cref{thm:costrace}, the projection commutes with left and right products by coset states and with translation. Consequently $\nabla=P\partial$ on $\mathcal A$ satisfies
\[
                 \nabla(a_j b)=(\nabla a)_j b+a_j\nabla b .
\]

To see that $\nabla$ kills the coset conformal vector it remains to show $P\partial e=0$ for $e=\omega_U$. Only $U_0$ and $U_1$ in the vacuum summand can contribute to $Pe_1$ and $Pe_2$, respectively. But $L_U(0)U_0=L_U(1)U_1=0$ by CFT type and self-contragredience of $U$ (\cref{thm:costrace}). Thus $Pe_1=Pe_2=0$. Put $b=\partial e$. Differentiate $e_1e=2e$ and apply skew symmetry to get
\[
           2P b=P(e_1 b+b_1 e)=P(2e_1 b-T_H e_2 b)=0 .
\]
Here $e_3b$ is a multiple of the vacuum and $P$ commutes with $T_H$.

Now take Taylor coefficients using $\nabla$. In each weight the map to the constant family is
\[
       \Theta:\mathcal A_j\longrightarrow A_j[[t]],\qquad
            a\longmapsto\sum_{m\ge0}\frac{t^m}{m!}
                              \left.(\nabla^m a)\right|_{t=0}.
\]
Since $\nabla(fa)=f'a+f\nabla a$, the Leibniz formula makes $\Theta$ linear over $\C[[t]]$. The same formula for each mode product gives $\Theta(a_n b)=(\Theta a)_n\Theta b$. The vacuum and conformal vector are constant under this map. It reduces to the identity modulo $t$, so it is invertible in every weight by finite freeness.

In either case \compref{lem:commonfiber}{24}{Lemma~I.4.1} gives a single isomorphism class of cosets on the realized part of $D$. Neither argument requires a finite generating set for the coset.
\end{proof}

\section{Mutual commutants and regularity}\label{sec:commutants}

\subsection{Mutual commutants and centralizers}

We give a way to compute both sides of the correspondence for mutual commutants. Compare \cite[Theorems 2.6 and 4.6]{McMirror}. Here the category on the coset side is the one on the constituents with the specified fields. Its construction requires no prior tensor category of modules for the coset.

\begin{theorem}\label{thm:branchmirror}
Let $H$ be strongly rational and let $U$ be a regular graded vertex subalgebra of CFT type, with $A=\operatorname{Com}_H(U)$ and $U=\operatorname{Com}_H(A)$. There are fusion subcategories $\mathcal T_H,\mathcal T_U$ of $\operatorname{Rep}(H),\operatorname{Rep}(U)$ and a ribbon equivalence $\phi\colon\mathcal T_H\to\mathcal T_U$ such that
\begin{equation}\label{eq:vacgraph}
             K=\bigoplus_{a\in\operatorname{Irr}\mathcal T_H}
                         (a,\phi(a)).
\end{equation}
The labels $i$ with $L_i^0\ne0$ and $a$ with $L_0^a\ne0$ are precisely those of $\mathcal F_U=\mathcal T_U'$ and $\mathcal F_H=\mathcal T_H'$, respectively. Primes on subcategories denote centralizers in the indicated module categories. Thus $Y\in\mathcal T_U^\prime$ means that $c_{X,Y}c_{Y,X}=\id$ for all $X\in\mathcal T_U$. These two sets of nonzero multiplicity spaces give full ribbon embeddings
\[
        \mathcal F_U^{\rm op}\ \longrightarrow\ \mathcal C_A
                      \ \longleftarrow\ \mathcal F_H
\]
whose images are mutual centralizers. In particular, if $H$ is holomorphic then $\mathcal C_A$ is ribbon equivalent to $\operatorname{Rep}(U)^{\rm rev}$.
\end{theorem}

\begin{proof}
There is no nonunit summand of $K$ in the second factor by the double commutant condition and \compref{prop:semiconf}{228}{Proposition~III.3.2}. Nor is there one in the first factor, even without that condition. Indeed a vector in the kernel of $T_A$ in $L_0^a$ gives, on the $U$-vacuum, a vector killed by $T_H=T_U+T_A$ in $H^a$. By \compref{eq:vactrans}{55}{(I.7.1)} such a nonzero vector requires $H^a\simeq H$ and then belongs to its vacuum line.

Apply \cite[Theorem 3.6]{DNO} to these trivial intersections. This gives \eqref{eq:vacgraph}. The first factor of $\mathcal D$ is opposite, so the dual on the first label of the diagonal algebra cancels the dualization identifying $\operatorname{Rep}(H)^{\rm op}$ with $\operatorname{Rep}(H)^{\rm rev}$. The twists agree by triviality of the twist on $K$.

Free induction to $\mathcal D_K$ is fully faithful on each factor separately, by adjunction and the two trivial intersections. In particular the free module on $(0,i)$ is simple. It is local precisely when $(0,i)$ centralizes $K$, as one sees by evaluating locality on the free generator. Thus it occurs in \eqref{eq:costyped} precisely for $i$ in $\mathcal T_U'$ by \cref{thm:alllocal}, and then $L_i^0$ is its simple multiplicity space. The argument for $(a,0)$ is identical. On these centralizers induction preserves braidings and twists, by the relative product of free modules. Passing to the opposite gives the displayed embeddings. They centralize each other, and
\[
 \operatorname{FPdim}\mathcal F_U\,\operatorname{FPdim}\mathcal F_H
   =\frac{F(U)F(H)}{(\operatorname{FPdim}\mathcal T_H)^2}
   =\operatorname{FPdim}\mathcal C_A
\]
by \cite[Theorem 3.14]{DGNO} and \eqref{eq:brank}. The same centralizer formula proves the assertion in $\mathcal C_A$.
\end{proof}

\begin{proposition}\label[proposition]{prop:coszero}
Let $H$ be strongly rational and $U\subseteq H$ a regular graded vertex subalgebra of CFT type. Let $A=\operatorname{Com}_H(U)$ and $D=\operatorname{Com}_H(A)$. Suppose the four-point monodromies for $U$ are unitarizable for external labels occurring in $H$. Then $L_A(0)$ has nonnegative spectrum on $H$ and
\begin{equation}\label{eq:coszero}
                     \ker L_A(0)|_H=D .
\end{equation}
In particular this holds if the $U$-summands of $H$ belong to a unitarizable fusion subcategory.
\end{proposition}

\begin{proof}
First assume $U=D$ and apply \cref{thm:branchmirror}. On the image of $\mathcal F_U^{\rm op}$ the four-point monodromies are unitarizable, since the channel changes are dual to those on the $U$-side. Thus \compref{thm:unitary}{129}{Theorem~II.5.8} gives strict positivity off the unit on this image. To check the use of that proof, it needs the four-point functions, the unit pairings and an extension for the weight-zero idempotent argument. The first two are supplied by \cref{thm:localcos}. For the extension, replace the summands of the commutative algebra constructed there by the corresponding $P_X$ and its multiplication by the specified fields. Its twist is trivial and the weights are nonnegative. The sphere identities give a vertex algebra by the rational-function argument of \cref{thm:cosfinite}. Its translation kernel is the vacuum line by connectedness and simplicity of the distinct $P_X$. This proves the same positivity criterion on any fusion subcategory of the specified system.

For general $U$, the extension $D$ of $U$ is strongly rational by \cref{thm:costrace} and its proof. The four-point spaces for $D$ with external labels occurring in $H$ are subquotients of those for $U$ on their restrictions. Indeed the tensor products over $D$ are quotients of the tensor products over $U$ and the braid actions descend, by \cite[Theorem 3.65]{CKM}. Precomposition embeds the morphisms out of the relative products into the corresponding morphisms over $U$, compatibly with pure braids. Every restricted external summand occurs in $H$. For fixed external $D$-labels the restricted pure braid action is a direct sum over these choices of $U$-labels. Its invariant positive Hermitian form restricts to each invariant subspace and descends to a quotient by taking the orthogonal complement. Unitarizability thus passes to these spaces. The first case for $D$ gives the assertion.
\end{proof}

\begin{corollary}\label[corollary]{prop:cosdensity}
In \cref{thm:branchmirror} suppose the monodromy hypothesis of \cref{prop:coszero} holds. Put
\[
 d=\max_{i\in\mathcal F_U}\sum_{j,p\in\mathcal F_U}N_{j j^\vee}^p N_{i^\vee p}^{i^\vee},
               \qquad B(a)=4da+\binom d2 ,
\]
with the indices ranging over simple labels. For $a\ge0$ the map
\[
 A_{\le B(a)}\longrightarrow\bigoplus_i\End((L_i^0)_{\le a}),\qquad
 w\longmapsto\big(\proj_{\le a}Y_{L_i^0}(w,1)|_{(L_i^0)_{\le a}}\big)_i
\]
is onto. The same holds whenever all $L_i^0$, $i\ne0$, have strictly positive weights.
\end{corollary}

\begin{proof}
Use \compref{lem:densitytwo}{112}{Lemma~II.7.3}\textup{(2)} in the image of $\mathcal F_U^{\rm op}$. The channel count is internal to that subcategory and positivity there is exactly what separates the vacuum coefficient in \compref{eq:singlevac}{112}{(II.7.8)}.
\end{proof}

\subsection{A regularity criterion on the summands of the ambient algebra}\label{sec:solvcoset}

A fusion category is \emph{solvable} if it is obtained from vector spaces by extensions and equivariantizations by cyclic groups of prime order \cite[Proposition 4.4]{ENO}. A subcategory is \emph{transparent} if its objects have trivial double braiding with every object of the category. A Tannakian subcategory is one braided equivalent to $\operatorname{Rep}(G)$ with its usual symmetry, for a finite group $G$. For a transparent one, de-equivariantization means forming the category of modules over the algebra of functions on $G$ with its left translation action. All these modules are local.

\begin{theorem}\label{thm:solvcoset}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. Let $\mathcal F$ be the fusion subcategory of $\operatorname{Rep}(U)$ generated by the simple $U$-summands of $H$. Suppose there is a braided tensor functor from $\mathcal F$ to a solvable braided fusion category. Then $\operatorname{Com}_H(U)$ is regular. If $H$ is strongly rational, so is the coset.
\end{theorem}

This includes solvable and symmetric $\mathcal F$, and products of such categories. Indeed every symmetric fusion category has a braided tensor functor to super vector spaces \cite[Theorem 2.43]{DGNO}. In particular the criterion applies if $\operatorname{FPdim}(\mathcal F)=p^a q^b$ for primes $p,q$ and nonnegative integers $a,b$ by \cite[Theorem 1.6]{ENO}.

\begin{lemma}\label[lemma]{lem:passsolv}
The existence of a braided tensor functor to a solvable braided fusion category passes to fusion subcategories and to local modules over a connected \'etale algebra. It is equivalent to the following test. Successively de-equivariantize by any nontrivial transparent Tannakian subcategory until none remains. The remaining category must be solvable. In particular every category satisfying the hypothesis is weakly group-theoretical.
\end{lemma}

\begin{proof}
Given the functor $F\colon\mathcal F\to\mathcal S$, restrict it for the assertion on subcategories. For a connected \'etale algebra $E$ choose any connected component $B$ of $F(E)$. Such a decomposition is given by the primitive idempotents of $\operatorname{Hom}(\mathbf1,F(E))$, a commutative semisimple algebra since it is the endomorphism algebra of the regular module. Each component is \'etale by restricting the splitting of multiplication. Applying $F$ and projecting to this component gives a braided tensor functor
\[
                       \mathcal F_E^0\longrightarrow \mathcal S_B^0 .
\]
Indeed $F$ preserves the coequalizers defining relative products by semisimplicity, and these products are componentwise. The target is solvable by \cite[Proposition 4.5]{ENO}, since $\mathcal S_B$ is a quotient under free induction and local modules form a fusion subcategory.

A transparent Tannakian subcategory gives a braided de-equivariantization by local modules over its function algebra \cite[Theorem 4.18]{DGNO}. Thus the hypothesis passes down each step, and it passes up by composition with free induction. The dimension drops by a factor of at least two. At the last step we show $F$ is fully faithful.

If $X$ is simple and $f\colon F(X)\to\mathbf1$ is nonzero, then $X$ is transparent. Indeed applying $F$ to the double braiding on $X\boxtimes Y$ minus the identity and following by $f\boxtimes\id$ gives zero. Under duality the difference corresponds to a map $X\boxtimes Y\boxtimes Y^\vee\to X$. If nonzero it would be a split epimorphism, impossible after applying $F$ and composing with $f$. The transparent subcategory is now trivial or super vector spaces by \cite[Theorem 2.43]{DGNO}, since the even representations form a Tannakian subcategory. The odd line cannot map to the unit since it has self-braiding $-1$. Thus only the unit can have such an $f$. Applying this to the simple summands of $X\boxtimes Y^\vee$ identifies the spaces of maps $F(X)\to F(Y)$ with the images of the maps $X\to Y$. This proves the test. The final assertion follows by equivariantization back up the sequence \cite[Proposition 4.1]{ENO}.
\end{proof}

\begin{lemma}\label[lemma]{lem:centralcoset}
Under the assumptions of \cref{thm:branchmirror} suppose $\mathcal E\simeq\operatorname{Rep}(G)$ is transparent in $\mathcal F_U$ and has trivial twist. There is a graded inclusion $P\subseteq W$ of strongly rational VOAs with $W^G=H$ and $P^G=U$. The $P$-summands of $W$ belong to $(\mathcal F_U)_G$, and
\[
                     A=\operatorname{Com}_W(P)^G .
\]
\end{lemma}

\begin{proof}
Since $\mathcal F_U'=\mathcal T_U$, the subcategory $\mathcal E$ lies in $\mathcal T_U$. Use the function algebra of $\phi^{-1}\mathcal E$ to extend $H$ to $W$ with $W^G=H$. This gives a strongly rational VOA by the construction in \compref{prop:wgtcover}{249}{Proposition~IV.4.3}. For CFT type one only needs positivity on $\phi^{-1}\mathcal E$, which follows from \compref{thm:unitary}{129}{Theorem~II.5.8}.

Set $P=\operatorname{Com}_W(A)$. Then $P=\ker(T_A|_W)$. Indeed $T_A$ is a mode of $\omega_A$, and if it kills a vector then every nonnegative $A$-mode kills it by descending induction as in \compref{eq:vactrans}{55}{(I.7.1)}. In particular $P$ is a conformal extension of $U$. Thus $P^G=U$. As a $U$-module it is exactly the regular representation of $\mathcal E$, by \eqref{eq:vacgraph} and the decomposition of the function algebra on the $H$-side. It is simple and regular by the double commutant argument of \cref{thm:costrace}, and strongly rational by that theorem. Its connected \'etale algebra in $\mathcal E$ must be the function algebra by the transitive set argument in \compref{prop:wgtcover}{249}{Proposition~IV.4.3}. Hence $\operatorname{Rep}(P)$ contains $(\mathcal F_U)_G$ as the modules over this algebra in $\mathcal F_U$, since they are all local.

To check the support of $W$, denote free induction in \cref{thm:branchmirror} by $I$. For $a\in\phi^{-1}\mathcal E$ we have
\[
       I(a,0)\simeq I(0,\phi(a)^\vee),\qquad
       I(a,i)\simeq I(0,\phi(a)^\vee\boxtimes U^i).
\]
Indeed the first two simple objects have a nonzero morphism by adjunction and \eqref{eq:vacgraph}. Tensoring the first isomorphism with $I(0,i)$ gives the second since induction is tensor. If $L_i^a\ne0$ the last object maps nontrivially to a simple local module. Therefore some summand of $\phi(a)^\vee\boxtimes U^i$ belongs to $\mathcal F_U$ by \cref{thm:branchmirror}. Since $\phi(a)$ also belongs to it, so does $U^i$. This proves the support assertion by restriction. Finally $\operatorname{Com}_W(P)=\ker T_U|_W$ since $P$ and $U$ have the same conformal vector. Taking invariants gives $A$.
\end{proof}

\begin{proof}[Proof of \cref{thm:solvcoset}]
First suppose $H$ strongly rational. We may replace $U$ by $D=\operatorname{Com}_H(A)$ for $A=\operatorname{Com}_H(U)$. Indeed the connected \'etale algebra $D$ belongs to $\mathcal F$, and the $D$-summands of $H$ belong to $\mathcal F_D^0$ by restriction. Apply \cref{lem:passsolv}. Thus assume $U=D$ and write $\mathcal F=\mathcal F_U$ as in \cref{thm:branchmirror}.

Induct on $\operatorname{FPdim}\mathcal F$, a positive integer by \cref{lem:passsolv}. For $\mathcal F=\mathrm{Vec}$ we have $H=U\otimes A$ and regularity passes to $A$ as in \cref{thm:smallcoset}. If $\mathcal F$ has a nontrivial faithful grading, the group is abelian by braiding. Its characters act on $H$ by \eqref{eq:cosio}. The fixed points are strongly rational by \cite[Theorem 1.1]{SY} and restriction of the invariant form. They have the same coset, still with double commutant $U$, and their support is the neutral component. Apply induction.

Otherwise the spherical structure of $\mathcal F$ agrees with the positive one, since a nontrivial tensor automorphism of the identity would give a grading. Here use weak integrality and \cite[Corollary 2.24]{DGNO}. Thus every Tannakian subcategory has trivial twist. There must be a nontrivial transparent one if $\mathcal F$ is nontrivial. Indeed in its absence $\mathcal F$ would be solvable by \cref{lem:passsolv}. The final step in a solvable presentation must be an equivariantization by a cyclic group of prime order, since there is no faithful grading. Its canonical representation subcategory has a lift to the center with its usual symmetry \cite[Section 4.2.2]{DGNO}. On each of its invertibles a half-braiding is unique, since the ratio of two gives a tensor automorphism of the identity after cancellation of the invertible factor. Both the given and the reverse braidings must coincide there with the lift. This gives a nontrivial transparent Tannakian subcategory after all.

Apply \cref{lem:centralcoset} to a nontrivial transparent Tannakian subcategory. The new inclusion is again a mutual commutant inclusion since $\operatorname{Com}_W(P)$ contains $A$ and $P=\operatorname{Com}_W(A)$. Its support satisfies the hypothesis by \cref{lem:passsolv} and the dimension drops by at least the group order. Induction followed by \cite[Theorem 1.1]{SY} gives the desired regularity. Self-contragredience follows from \cref{thm:costrace}.

\emph{Pass to general regular VOAs.}
We use the order-at-most-two reduction \compref{eq:correction}{46}{(I.6.1)} simultaneously on both VOAs. The correcting element of $H$ may be taken in $U_1\oplus A_1$. Indeed the weight-one space of the $U$-vacuum summand $U\otimes A$ is $U_1\oplus A_1$. Project a solution onto this summand. Both $L_H(1)$ in weight one and the current pairing with $U_1\oplus A_1$ vanish on the other summands, since the relevant operators preserve the $U$-isotypic decomposition and take values in $H_0$. By symmetry of the current pairing, the projection still solves the equation. Write the projection as $x=x_U+a$ with $x_U\in U_1$ and $a\in A_1$. The equations for $x_U$ and $a$ on the two summands are their respective weight-one equations by semi-conformality.

Put $\sigma=\exp(2\pi i x_0)$. It preserves $U,A$ and restricts to $\exp(2\pi i (x_U)_0)$ and $\exp(2\pi i a_0)$ there. Write $H_*,U_*$ for the fixed points with conformal vectors $\omega_H+T_H x,\omega_U+T_U x_U$. They are strongly rational. We have a graded inclusion $U_*\subseteq H_*$. Its coset is $A^\sigma$ as a vertex algebra, by the kernel formula \cite[(2.6)]{McMirror}, since the shift preserves $(\omega_U)_0$. The $U_*$-labels in $H_*$ occur in restrictions of $U$-labels in $\mathcal F$. If $U_*=U$ as vertex algebras, use \compref{cor:regcat}{165}{Corollary~III.2.2}. Otherwise $U=U_*\oplus J$ as in \compref{prop:regreduction}{46}{Proposition~I.6.2}. The restrictions centralize $J$, and braided induction from that centralizer to $\operatorname{Rep}(U)$ sends each simple summand of a restriction to the original label by \compref{eq:reginduce}{163}{(III.2.2)}. Thus on the subcategory generated by these summands we have the required functor by composition.

The strongly rational case gives regularity of $A^\sigma$, unchanged on restoring the original conformal vector by \cite[Proposition 2.14(2)]{SY}. Since $A$ is simple by \cref{thm:costrace}, the converse of the fixed-point result \cite[Theorem 1.1]{SY} gives regularity of $A$.
\end{proof}

\subsection{Relative finiteness for regular ambient algebras}
\label{sec:relativeall}

Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. For $A=\operatorname{Com}_H(U)$ define $r_A$ as above, counting once each isomorphism class of simple $A$-modules in all the branching spaces. Put
\[
                \delta_A=\lim_{t\downarrow0}
                        \frac{6t}{\pi^2}\log D_A(t).
\]
This limit exists and equals $c_{\rm eff}(H)-c_{\rm eff}(U)$ by \cref{thm:kw}.

\begin{theorem}\label{thm:relativeall}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type, and put $A=\operatorname{Com}_H(U)$. The isomorphism classes of simple $A$-modules occurring in the $L_i^j$ are intrinsic to $A$. Their number satisfies $r_A\le r(H) F(U)$, where $F(U)=\sum_i(\operatorname{FPdim} U^i)^2$. A family of these cosets contains only finitely many VOA isomorphism classes if and only if $\delta_A$ and $r_A$ are bounded above.

Fix $C\ge0$ and an integer $r\ge1$. Among these cosets with $\delta_A\le C$ and $r_A\le r$, the degree $-1$ modes \compref{eq:onedegree}{73}{(II.4.9)} on the graded space with vacuum distinguish isomorphism classes through $N=O_r(1+C)$. For some $K_*\le N$, every isomorphism of these data restricts through weight $K_*$ to a map extending uniquely to a VOA isomorphism. One can use the computable bounds \compref{eq:origcut}{168}{(III.2.8)} for rational $C$. For self-contragredient cosets one can use $c(A)$ in place of $\delta_A$ in both assertions. For an arbitrary real upper bound $C$ on $c(A)$, use the cutoffs of \cref{thm:cosrecover}, of order $O_r(1+\max(C,0))$.
\end{theorem}

\begin{proof}
\emph{Correction on the coset.}
For every $P$ counted by $r_A$, some $m_i(H^j,P)$ is positive. Thus $r_A\le\sum_{i,j,P}m_i(H^j,P)^2\le r(H)F(U)$ by \eqref{eq:branchmatrix}. Take the simultaneous correction $x=x_U+a$ with $a\in A_1$ from the proof of \cref{thm:solvcoset}, and denote the corrected fixed-point algebras by $U_*\subseteq H_*$. Write $\sigma=e^{2\pi i x_0}$ and
\[
     B=\operatorname{Com}_{H_*}(U_*)=A^\sigma,\qquad
     \Omega_B=\omega_A+Ta .
\]
Indeed $(\omega_U+T_U x_U)_0=T_U$ on $H$. Its kernel on $H_*$ is $A\cap H_*=A^\sigma$ by \compref{prop:semiconf}{228}{Proposition~III.3.2}. Subtracting the corrected conformal vectors gives $\Omega_B$, since $T_H$ restricts to $T_U$ on $U$. By \compref{prop:regreduction}{46}{Proposition~I.6.2} applied to both ambient algebras, $\delta_B=\delta_A$. The spectrum and weight-one assertions of \compref{eq:newone}{46}{(I.6.2)} restrict to $A$ since the corrected grading there is the grading by $\Omega_B$. In particular $a\in B_1$, where subscripts on $B$ use the corrected weights. Also $2a_1v=L_A(1)v$ on $A_1$ by semi-conformality.

This correction on $A$ is intrinsic up to inner automorphisms. Indeed the proof in \compref{thm:conformal}{166}{Theorem~III.2.3} uses for this assertion only the absence of positive $a_0$-eigenvalues on $A_1$ and nondegeneracy of the current pairing on its kernel $B_1$. The pairing on $B_1$ is nondegenerate by simplicity and self-contragredience of $B$ (\cref{thm:costrace}). The radical on $A_1$ is the sum of the strictly negative eigenspaces. Write $\mathfrak n_t$ for the eigenspace of eigenvalue $-t$ with $t>0$. Every solution is $a+\sum_{t>0}v_t$ with $v_t\in\mathfrak n_t$. For $u=\sum u_t$ in this radical, the component of $\exp(u_0)a-a$ in $\mathfrak n_t$ is $tu_t$ plus a polynomial in the $u_s$ for $s<t$. Solving in increasing order gives the conjugacy. Such exponentials preserve the isomorphism class of every ordinary $A$-module by exponentiating on each weight space. If $A$ is self-contragredient, zero is a solution. Its orbit is a single point, so $a=0$.

\emph{Counting the labels on the two sides.}
We claim
\begin{equation}\label{eq:relativefour}
                    r_B=(\ord(\sigma|_A))^2 r_A .
\end{equation}
If $\sigma$ is trivial on $H$, only the conformal vectors have changed. The weak actions and the labels of $H,U$ are unchanged, giving the claim. Otherwise write $H=H_*\oplus J_H$ and apply \cref{thm:localcos,thm:alllocal} to $U_*\subseteq H_*$. In their notation set $h=(J_H,\mathbf1)$ in $\mathcal D$. For a simple object $Y$ of $\mathcal D$ write $\mu_h(Y)$ for the scalar of the double braiding with $h$. It is a sign since $h^2=\mathbf1$. By the hexagon identity the signs multiply on each fusion channel. By \compref{prop:regreduction}{46}{Proposition~I.6.2} and its proof, the $H_*$-labels obtained on restricting all simple $H$-modules are exactly those with sign $+1$.

If $U=U_*\oplus J_U$, the invertible label $(J_H,J_U)$ occurs in $K$. In fact $J_U$ occurs in $J_H$ with multiplicity vector the inclusion, killed by $T_B$. Write $g=(J_H,J_U)$. The pairing from multiplication to the unit is nondegenerate, so the inclusion $g\to K$ has a partner $g^\vee\to K$ with nonzero product in the unit line. Normalize their product to the unit. Associativity then makes the action of $g$ invertible on $K$. Its action is therefore invertible on each local module. By locality its monodromy is trivial on every constituent of the underlying object of a local module. Consequently on such constituents the two signs for $(J_H,\mathbf1)$ and $(\mathbf1,J_U)$ agree.

It follows that the simple $B$-modules obtained by restricting all the branching spaces for $U\subseteq H$ are exactly the $P_X$ for which the underlying $X$ has a constituent of sign $+1$ for $h$. Indeed decompose each simple $H$-module first under $H_*$ and then under $U_*\otimes B$ in the sense of \eqref{eq:costyped}. Alternatively first use \eqref{eq:cosdec} and restrict the simple $U$-factors to $U_*$. Both computations take the same multiplicities of the simple $U_*$-modules. In particular the restrictions to $B$ under consideration are finite semisimple.

If $K$ has a constituent of sign $-1$, the underlying object of every simple local module contains constituents of both signs. Otherwise the negative part of $K$ would act by zero, impossible since the annihilator is an ideal and $K$ is simple as a module over itself. Here simplicity follows from connectedness and separability. In this case the free module on $h$ is simple but not local. Indeed tensoring with an invertible object carries the regular module to a simple module, and the free module is local precisely when $h$ centralizes $K$, by testing the double braiding on the free generator. Thus $h$ occurs in no local module by free-forgetful adjunction. This says precisely that $\operatorname{Hom}_{U_*}(U_*,J_H)=0$, so $\sigma|_A=1$. All the $P_X$ occur and \eqref{eq:relativefour} follows.

Suppose now $h$ centralizes $K$. The free module on $h$ is a simple local object $j$ of order two and twist $-1$. In fact induction is tensor on the centralizer and preserves twists, and $h$ has twist $-1$. By the same adjunction
\[
                         A=B\oplus P_j .
\]
In this expression the grading is the corrected one. The remaining product $P_j,P_j\to B$ is nonzero by simplicity of $A$ and belongs to the one-dimensional space \eqref{eq:localio}, by restricting the $H_*$-intertwining operator on $J_H,J_H$. Every simple local object has a single sign for $h$, equal to its monodromy with $j$, since $K$ has positive sign. Thus the $B$-labels seen on restriction are exactly those with trivial monodromy with $j$.

The permutation $X\mapsto jX$ is free. Indeed choose an $a_0$-eigenvector in a nonzero finite-dimensional weight space of $P_X$. It generates $P_X$ over $B$, whose states have integral charges. The zero-mode commutator therefore gives an eigenbasis with eigenvalues in a single translate of $\Z$. The nonzero field for $j,X$ to $jX$ shifts this translate by $1/2$, by the zero-mode commutator. As in the proof of \compref{prop:regreduction}{46}{Proposition~I.6.2}, the fusion matrix of $j$ has trace zero, and its eigenvalues are $d_j$ times the monodromy signs. Exactly half the labels have positive sign, and they are permuted in pairs.

We can now count by the same free modules as in \compref{prop:regreduction}{46}{Proposition~I.6.2}. There is one point to check since $B$ need not be known to be regular. The product on $A$ and its actions on the branching spaces use the specified $B$-fields \eqref{eq:localio}. For the actions this follows by restricting the action of $J_H$ on the ambient modules. By \compref{lem:pointspan}{224}{Lemma~IV.2.10} the associativity and skew identities give a commutative algebra $E=\mathbf1\oplus j$ in $\mathcal C_B$ and an $E$-action on the object representing each restricted space. Indeed the coefficients on the multiplicity spaces must agree after change of channel, by independence of the products. The algebra is connected and separable by the averaging argument of \compref{cor:regcat}{165}{Corollary~III.2.2}.

A simple $A$-constituent gives a simple $E$-module. In fact its $B$-submodules are given by subspaces on the multiplicities, and by independence of the specified fields stability under $A$ is exactly stability under $E$. The same test identifies the homomorphisms. For any constituent $X$ on restriction, adjunction now gives a nonzero map from the free module
\begin{equation}\label{eq:cosfreepair}
                        E\boxtimes X=X\oplus jX .
\end{equation}
It is simple since $j$ interchanges the two inequivalent summands, and local since the sign is positive. Thus the map is an isomorphism. Every pair with sign $+1$ occurs by the restriction calculation above. There are $r_B/2$ positive labels, giving $r_B/4$ such pairs and hence $r_B/4$ distinct simple $A$-modules. This proves \eqref{eq:relativefour}. For a fixed correction, $B$ and the $B$-summand $P_j$ of $A$ are determined by the two eigenspaces of $\sigma|_A$. Thus the description by free modules is intrinsic by \cref{thm:cosrecover} for $B$ and conjugacy of the corrections. When $\sigma|_A=1$ the same description uses $E=\mathbf1$.

\emph{Recovering the original conformal vector.}
By \cref{thm:cosfinite} there are only finitely many possibilities for $B$, since $c(B)\le\delta_A$ and $r_B\le4r$. The possible $P_j$ and the extension product have just been described. It remains to bound the choices of $a$.

For $m=1,2$ apply Li's shift to the simple $H_*$-modules. For a weight-one current $b$ the shifted fields are $Y(\Delta(b,z)v,z)$ with
\[
 \Delta(b,z)=z^{b_0}\exp\left(\sum_{n\ge1}\frac{(-1)^{n-1}}{n} b_n z^{-n}\right).
\]
Take $b=mx$. On $U_*\otimes B$ it factors as the shifts by $mx_U$ and $ma$. These shifts are untwisted on the fixed-point algebras. Thus shifting any $P_X$ by $ma$ gives another of the $P_Y$. Indeed use an occurrence in a simple $H_*$-module and shift that module and its $U_*$-factor. The shifted $B$-action is simple since the inverse change of the input fields recovers the old action by finite sums on each state. No regularity of $B$ is used. For $m=1$ on $B$ the shifted simple has lowest space the original vacuum line. For $w\in B_1$, the shifted zero mode on this line acts by the scalar $a_1w$ in vacuum coordinates, since $a_0w=0$. These scalars determine $a$ by nondegeneracy on $B_1$. This proves finiteness. Conversely, $\delta_A$ is determined by the graded dimensions of $A$ and $r_A$ by the intrinsic list, so both are bounded on a finite set of classes. If $A$ is self-contragredient, $a=0$ gives $A=B$ as VOAs and $r_A=r_B$. Thus the charge bound in \cref{thm:cosfinite} applies directly.

\emph{The effective comparison.}
We give the cutoffs to specify exactly which part of the proof of \compref{thm:regshort}{168}{Theorem~III.2.5} is needed. Use $R,H_0,b_*,K_0,L,J$ from \cref{thm:cosrecover} for $C,4r$ with the general choice of $u$, since $c(B)\le\delta_A$ and $r_B\le4r$. Keep $b_*$ fixed and ask for agreement through $K'$ as at the end of the proof of \compref{thm:barerecover}{110}{Theorem~II.7.1}. Take
\[
 \begin{aligned}
 t_*&=4K_0+5H_0,\qquad K'=4(t_*+H_0),\qquad P'=3L^{\circ3}(K'),\\
 M&=\max\{P'+1,\lceil b_*+J(2R,b_*)+RP'/6\rceil\},\\
 N&=2M+2,\qquad K_*=2K_0 .
 \end{aligned}
\]
The lowest weights of all $P_X$ have absolute value at most $H_0$.

For a state of corrected weight $s$ and $a_0$-eigenvalue $\lambda$, let $n=s+\lambda$ be the original weight. We have $s-\lambda\ge0$ by the opposite grading on $H$. With $a_1a=\kappa\vac$, the two shifts give $\kappa/2\le H_0$ and $s+2\lambda+2\kappa\ge-H_0$. Hence
\[
                        n\le2s,\qquad s\le2n+5H_0 .
\]

First the map $w\mapsto w_0|_B$ on $B_1$ is injective. If $w_0$ vanishes on $B$, it acts by scalars on the simple $P_X$ by commutation. These scalars add on every fusion channel by the zero-mode identity for \eqref{eq:localio}. A nonzero scalar would give all its positive integer multiples by tensor powers, contradicting finiteness. Thus $w_0$ vanishes on $H_*$ by the decomposition over $U_*\otimes B$, so $w=0$ by \compref{lem:injectzero}{56}{Lemma~I.7.4} there.

Identify two given tables through $N$. Translation through input weight $N-2$ is determined by the first argument of \compref{thm:onedegree}{73}{Theorem~II.4.7}, which needs only CFT type. As in \compref{thm:regshort}{168}{Theorem~III.2.5}, if $x\in A_2$ has $x_1=L_A(0)$ on those weights, skew symmetry gives $x-\omega_A=Tw$ with $w_0=0$ there. In particular $a_0w=-w_0a=0$, so $w\in B_1$. The automorphisms $\exp(tw_0)$ of $B$ fix corrected weights through $K_0$ by $n\le2s$, hence fix $B$ by uniqueness in \cref{thm:cosrecover} at the original cutoff. Injectivity gives $w=0$. This recovers $\omega_A$, so the weight-one equations agree and we may choose the same correction on the two sides.

We now know $a_0=-[T,a_1]$. For a state $x$ of charge $\lambda\ne0$ the identity
$\lambda x_{p+1}=[a_1,x_p]-(a_1 x)_p$
raises the mode index, and $[T,x_p]=-p x_{p-1}$ lowers it for $p>0$. As in \compref{eq:indexshift}{169}{(III.2.10)}, these give the corrected degree $-1$ maps of $B$ on both summands through corrected weight $M$, using original weights at most $2M$. Indeed, if the index must be decreased by $\lambda>0$ on an input of original weight $i$ and corrected weight $t$, a nonzero output requires $i+\lambda-1\le 2(t-1)$. Thus the necessary translations need reach at most $i+\lambda\le2M-1$. By \cref{thm:cosrecover} with the enlarged comparison range we get a $B$-isomorphism agreeing through $K'$. It preserves $a$.

If $P_j$ occurs, its lowest weight is at most $H_0$, so it is detected in these data. One more commutator with $T$ gives the corrected zero modes of states through $K'$ on $P_j$ through weight $t_*$. Their lowest block identifies the label $j$ by the application of \compref{prop:loopdensity}{114}{Theorem~II.7.4} in \cref{thm:cosrecover} at $b_*$, since $L(b_*)\le K'$. For the higher blocks use the proof of \compref{lem:densitytwo}{112}{Lemma~II.7.3}\textup{(1)} on this single label. Its vacuum product and the four-point continuation are available by \cref{thm:localcos,thm:alllocal}, and $j^\vee\boxtimes j=\mathbf1$ leaves a single channel. Hence the same estimate $4(t_*+H_0)=K'$ suffices without assuming regularity of $B$. The zero modes span the full matrix algebra at each such weight, so the given map agrees with a module isomorphism up to a scalar at each weight. The scalars agree by translation, injective on $P_j$ by \compref{eq:vactrans}{55}{(I.7.1)}. The specified product line for $P_j,P_j\to B$ is intrinsic by \cref{thm:cosrecover}.

Finally take paired lowest vectors $x,y$ of $P_j$ with opposite charges $\lambda,-\lambda$. They exist by the perfect pairing and skew-adjointness of $a_0$. The corrected weight $h$ is half-odd-integral, so $\lambda\ne0$. For the original positive integers $i=h+\lambda$, $l=h-\lambda$, \compref{eq:chargevac}{169}{(III.2.11)} gives
\[
           0\ne x_{2h-1}y=\lambda^{1-l}a_1^{\,l-1}(x_i y),
\]
since $a_1$ kills both lowest vectors. This fixes the last product scalar using only the given table. Agreement through corrected weight $t_*$ gives agreement through original weight $2K_0$ by $s\le2n+5H_0$. An automorphism fixing the latter range fixes $a$, fixes $B$ through $K_0$ and fixes the lowest space of $P_j$ if present. Uniqueness on $B$ and simplicity of $P_j$ give uniqueness on $A$.
\end{proof}

\begin{proof}[Proof of \cref{thm:relativeintro}]
\Cref{thm:relbranch}\textup{(1)} gives the finite direct sums, and \cref{thm:kw} applied to $L_0^0=A$ identifies the effective charge difference with the growth rate $\delta_A$ of $A$ itself. The intrinsic list and both finiteness criteria now follow from \cref{thm:relativeall}.
\end{proof}

\subsection{Regularity from the category of the branching spaces}
\label{sec:ressmall}

We give a criterion on the intrinsic category. In particular it can be applied when neither of the two input categories is small. We will use the following consequence of the comparison of periods.

\begin{lemma}\label[lemma]{lem:puncturedS}
In the system of \cref{thm:localcos,thm:alllocal}, one-point traces of the fields \eqref{eq:localio} with any fixed insertion label are stable under modular transformation, using constant matrices for all vectors of that label with the corresponding weight factors. For two-point traces expanded as iterates near a collision, the transformation preserves the label through which the two insertions fuse.
\end{lemma}

\begin{proof}
In \eqref{eq:loopcompare} insert $j(v)$ for any simple label $D$, morphism $j\colon D\to X\boxtimes X^\vee$ and $v\in P_D$. This is allowed by the same spanning as for $i(v)$. The maps $g_X(j\boxtimes\id_X)$ run through all morphisms $D\boxtimes X\to X$ by adjunction. The right side uses only fields with insertion label $D$, and the matrices are independent of $v$. Translation in $\tau$ follows from the powers of $q$. Apply this one-point law term by term in the collision expansion. The weight factors cancel those of the difference coordinate. This proves the second assertion near the collision and hence by continuation, with the paths obtained from this branch.
\end{proof}

Recall that a fusion category is weakly group-theoretical if it is categorically Morita equivalent to one obtained from vector spaces by a sequence of extensions by finite groups \cite[Definition 1.1]{ENO}. We call it pointed if every simple object is invertible. A Fibonacci category has one nonunit simple $X$, with $X^2=\mathbf1+X$.

\begin{theorem}\label{thm:ressmall}
Suppose $H$ is strongly rational and $U\subseteq H$ is a regular graded vertex subalgebra of CFT type. The coset $A=\operatorname{Com}_H(U)$ is strongly rational in each of the following cases.
\begin{enumerate}
\item $\mathcal C_A$ is weakly group-theoretical.
\item $r_A\le3$.
\item There is a ribbon factorization $\mathcal C_A=\mathcal R\boxtimes\mathcal W$, where $\mathcal W$ is weakly group-theoretical with positive categorical dimensions and $\mathcal R$ has rank at most three or is the product of two copies of the same pseudo-unitary Fibonacci category.
\end{enumerate}
In particular for a graded inclusion of two regular VOAs of CFT type with weakly group-theoretical module categories the coset is regular, with no rank bound.
\end{theorem}

\begin{proof}
\emph{Removing a weakly group-theoretical factor.}
We work with the simple self-contragredient VOA, the finite list of simple modules including the vacuum, and the specified fields furnished by \cref{thm:localcos,lem:localtor,thm:alllocal}. We allow tensor products with strongly rational VOAs. The same assertions hold for their product systems by tensoring the fields and traces. In particular the modules are simple and inequivalent by density on finite subspaces in each tensor factor. We need neither exhaustiveness of the list nor equality with all the intertwining spaces.

In this setting \compref{thm:unitary}{129}{Theorem~II.5.8} gives strict positivity off the unit in any weakly group-theoretical fusion subcategory, as verified in the proof of \cref{prop:coszero}. In case \textup{(1)} it applies to the entire list, so all categorical dimensions are positive by the inversion calculation in \compref{lem:positive}{13}{Lemma~I.2.4}. Thus it suffices to handle \textup{(3)}, allowing either factor to be trivial.

\emph{A function algebra extension.}
Let $\operatorname{Rep}(G)$ be Tannakian in the factor $\mathcal W$ and take $E=\operatorname{Fun}(G)$ there. Its twist is trivial as in \compref{prop:wgtcover}{249}{Proposition~IV.4.3}. The extension $V_E$ constructed using the specified fields is of CFT type by the positivity on this factor. Its group of right translations fixes precisely the original VOA $V$. For the next step we verify that it carries the same kind of system for the category of local $E$-modules.

Replace each underlying object of a simple local module by the corresponding sum of the given $V$-modules, with the action of $E$ in the fields. The action has integral powers by locality and the scalar twist, and satisfies Jacobi by the module associativity and exchange equations. A $V_E$-submodule must be a sum of the simple $V$-modules with subspaces of their multiplicities. It is stable under the algebra action on those multiplicities by linear independence of the specified fields. Thus simplicity and distinction of labels follow from the local module category, including simplicity for $V_E$ itself. Its invariant form exists since $L(1)$ kills weight one. This holds on the unit summand, and all other summands have no weight zero. The form is nondegenerate by simplicity.

Use for the fields between these modules the maps from relative products, precomposed with the quotient onto the relative product. They are independent since this quotient is epic and the old fields are independent. Their intertwining identities follow by balancing over $E$ and locality, applying the sphere identities with an $E$-input. Their changes of channel are those on relative products by precomposition with the iterated quotient, exactly as in \eqref{eq:locprod}. The pairings and adjoints follow from the unit output as in \cref{thm:localcos}. All traces of products and iterates converge in their respective domains with the stated continuations. Indeed expansion into the old simple summands gives finite linear combinations of the old traces for arbitrary external labels, with the same coordinate changes.

To check inversion on the new vacuum first take an insertion from $V$. Write $G_{iX}$ for the multiplicity of the old label $i$ in the underlying object of the local module $X$. This is the matrix of the forgetful functor on the Grothendieck groups. By \cite[Theorems 4.1 and 4.5]{KiO} we have $(s B)G=G(s_E B_E)$ for the old and new Hopf link matrices $B,B_E$, with $s_E=s\dim E$ in \eqref{eq:resS}. Taking the column for the unit $E$ and using symmetry shows that on these insertions the inverse transform of the vacuum trace is $s_E$ times the sum of the new traces weighted by the new ribbon dimensions. The identity extends to all insertions in $V_E$ by averaging over right translations. Indeed twisting the local action by a translation permutes the local simples and preserves their dimensions by \eqref{eq:localdim}. Both sides are therefore invariant.

The two expansions of \eqref{eq:loopcompare} now apply to $V_E$. The inner field coefficients span the direct sum of the output simples with their multiplicities by the first paragraph of the proof of \compref{lem:pointspan}{224}{Lemma~IV.2.10}. Hence \eqref{eq:resS} and \cref{lem:puncturedS} hold for the new system. This gives the transformations of the two-point traces by the iterate expansions and continuation as in \compref{lem:toruschannels}{27}{Lemma~I.4.4}. These arguments also apply at the next function algebra extension.

\emph{Reduction to the small factor.}
We can tensor first with a positive strongly rational VOA of weakly group-theoretical category whose Witt class is the inverse of that of $\mathcal W$. Indeed by \cite[Theorem 1.1]{Nat} and \cite[Proposition 5.4 and Section 6.4(3)]{DMNO}, this inverse is a product of a pointed class and a nonnegative power of the class of $L_2(\mathfrak{sl}_2)$. Realize the pointed class by a positive definite even lattice \cite[Example 2.4 and the following discussion]{MR}. This makes the enlarged weakly group-theoretical factor Witt trivial. Take a maximal Tannakian subcategory of that factor and perform the extension. The remaining part of this factor is its core and is pointed by the same argument as for \compref{prop:wgtcover}{249}{Proposition~IV.4.3}, since its Witt class is trivial. Its metric group has a Lagrangian subgroup by \cite[Section 5.3, Proposition 5.17]{DMNO}. The associated Tannakian extension leaves just $\mathcal R$. Regularity descends through both actions by \cite[Theorem 1.1]{SY} and then to a tensor factor as in \cref{thm:smallcoset}.

\emph{The remaining labels.}
When the entire category is weakly group-theoretical take it as $\mathcal W$ in the preceding reduction. This includes the case in which both factors are weakly group-theoretical. For a system with just the unit, inversion is scalar. Evaluating the character at $\tau=i$ gives scalar one. Thus the vacuum traces converge on $\HH$ and satisfy condition \textup{(M)} of \compref{eq:scalarmod}{48}{(II.2.2)},
\[
 Z_V(v,-1/\tau)=\tau^k Z_V(v,\tau)
               \quad\text{for every $v$ of bracket weight $k$}.
\] Apply \compref{thm:converse}{49}{Theorem~II.2.1}. This proves \textup{(1)}. For rank at most three the remaining rules are Fibonacci and \compref{eq:seventhfusion}{144}{(IV.5.26)} by the classification used in \compref{sec:threebounds}{145}{Section~IV.6}.

Suppose first that a negative weight occurs. For the product of two equal pseudo-unitary Fibonacci factors, positivity of the categorical dimensions rules this out by the inversion argument of \compref{lem:positive}{13}{Lemma~I.2.4}. For a single Fibonacci factor \compref{lem:squarebound}{138}{Lemma~IV.5.8} gives $-5h=1$, where $h<0$ is the lowest weight of the nonunit label.

For the remaining ring write $M^2=\mathbf1+X$, $MX=M+X$, $X^2=\mathbf1+M+X$, with lowest weights $h,k$ for $M,X$. The positive column of ratios occurs at the minimum by the nonnegative leading vector after inversion and unitarity of the inversion matrix. By \compref{lem:orderloops}{144}{Lemma~IV.5.12}, $7h\in\Z$, $k\equiv-2h\bmod\Z$, and both twists are nontrivial by nondegeneracy. If $h\le k$, then $0<3k-8h\le1$ is integral by \compref{lem:squarebound}{138}{Lemma~IV.5.8}. Thus $h\ge-1/5$, which forces $h=-1/7$ and $k=-1/21$, impossible. Hence the positive column is $X$. The balancing calculation in \compref{lem:threeorders}{144}{Lemma~IV.5.13} gives $7h\equiv\pm2\bmod7$. The four-point inequalities \compref{eq:threeorders}{144}{(IV.5.27)} give $0<h-3k\le1$ and $3k-8h\le1$, whence $h=1+3k$ and $-3/7\le k<0$. The three candidates for $7h$ are $-2,1,4$. Only $-2$ survives, so $(h,k)=(-2/7,-3/7)$. These calculations use only the fusion and modular data and the four-point changes.

\emph{Splitting off the minimal model.}
In both negative cases use Steps 1--7 of \compref{thm:virnegative}{139}{Theorem~IV.5.9} through the tensor decomposition. These steps use the listed modules, their sphere products, the fusion graph and regularity of the Virasoro minimal model. In Step~5 the endpoint is the unit, the only invertible label in either ring. Nonnegativity there is automatic. In Step~7 we stop at the tensor decomposition, before any assertion of regularity of its second factor. We get
\[
     V=W\otimes V',\qquad
      W=L(-22/5,0)\quad\text{or}\quad L(-68/7,0),
\]
respectively. The module with the two-channel square is $W_{2,1}\otimes V'$ where $W_{i,s}=L(c(W),b_{i,s})$ with $(p,q)=(2,5)$ or $(2,7)$ as appropriate. Indeed $T'x=0$ gives the vacuum multiplicity module by \compref{eq:vactrans}{55}{(I.7.1)} without any regularity assumption on $V'$.

For three labels the remaining module is $W_{3,1}\otimes V'$. To see this, take the nonzero field to that module from the two copies of $W_{2,1}\otimes V'$. Decompose under the regular $W$ as in \eqref{eq:cosio}. On the second factor both inputs are the vacuum module of $V'$, so creation gives a module map out of $V'$. Its nonzero image and simplicity give the assertion.

\emph{Cancelling the character column.}
Write $C$ for the column of all $m$ characters of $W$, $S_W$ for its inversion matrix and $S$ for that of the list. We show that $S C=S_W C$ directly. On the positive imaginary axis the inversion law for the vector of characters of the list gives
\[
        S_W^{-1}S\, C(\tau)
           =\frac{\chi_{V'}(-1/\tau)}{\chi_{V'}(\tau)}\, C(\tau).
\]
The quotient is well defined since the character has positive values there. It is continuous and takes values in the finite spectrum of a fixed matrix. Its value at $\mathrm i$ is one. Hence $S C=S_W C$ on this axis and then on $\HH$.

For $v'\in V'_{[k]}$ the trace column of $\vac\otimes v'$ is $C(\tau)Z_{V'}(v',\tau)$. To justify division throughout $\HH$, the entries of $C$ have distinct leading exponents with sum
\[
              \sum_i(h_i^W-c(W)/24)=m(m-1)/12
                          \qquad(m=2,3).
\]
Thus the Wronskian in the proof of \compref{lem:orders}{17}{Lemma~I.3.2} attains the valence bound at the cusp and has no zero on $\HH$. In particular the entries of $C$ have no common zero. Dividing locally gives a holomorphic function on $\HH$. The quotients agree by continuation of the cross-products from the cusp. After removal of the central-charge power, the function is periodic by the same continuation, so its Fourier expansion converges on the full punctured disc. Cancelling $C(-1/\tau)=S C(\tau)$ in the inversion law gives \textup{(M)} for $V'$. As $V'$ is simple of CFT type, \compref{thm:converse}{49}{Theorem~II.2.1} proves regularity.

\emph{Positive lists.}
The remaining lists are positive since the nonunit twists are nontrivial. For two labels the proof of \compref{thm:ranktwo}{134}{Theorem~IV.5.6} uses only the action traces, the two-channel changes on the sphere and the ordinary VOA identities. For three labels use \compref{sec:threebounds}{145}{Section~IV.6}, and for the two Fibonacci factors use \compref{sec:doublefib}{156}{Section~IV.8}. The three-label case uses \compref{lem:MMspan}{146}{Lemma~IV.6.2} to span a module from a prescribed pair. In that calculation inversion preserves the iterate label by \cref{lem:puncturedS}. Thus only the unit insertion contributes to its horizontal vacuum coefficient, with nonzero coefficient by the same categorical trace of a projection. For two equal Fibonacci factors use \compref{lem:fibspans}{133}{Lemma~IV.5.5} for each single factor and the proof of \compref{lem:fibZ}{160}{Lemma~IV.8.4} for the product label. In the four-point calculation, projection onto the symmetric square uses only the changes of channel of the specified fields. The nonzero vacuum coefficient comes from their contragredient pairings. In the trace calculation, \eqref{eq:resS} gives the symmetric square on the three coordinates and a scalar on the difference of the two single-factor characters. The horizontal order estimate uses only rationality of matrix coefficients of two module actions. Finally \compref{eq:longchain}{150}{(IV.6.9)} is obtained from the invariant form on $V$ and the complete one-point laws on the listed modules. Hence the bounds both for the quotient by $[\omega]$ and for powers of $[\omega]$ apply before we know that the list exhausts the simple modules. In particular the bounds on $R_V$ in these three arguments give $C_2$-cofiniteness.

The modular-form calculations use the congruence property for a modular representation of the stated ribbon category \cite[Theorem II]{DLN}. Finally the simple self-contragredient VOA is regular by \cite[Main Theorems 1.2 and 6.22]{WY} as in \cref{thm:costrace}, since its full vacuum transform is a sum of ordinary traces.

For the last assertion of the theorem apply \compref{prop:weakreg}{170}{Proposition~III.2.7} and the simultaneous correction of \cref{thm:relativeall}. The corrected algebras have unchanged braided categories and no nontrivial fixed-point step. The product of the two categories is weakly group-theoretical. The free module functor for the connected \'etale algebra $K$ is a surjective tensor functor onto the category of $K$-modules. The local modules form a fusion subcategory, so they too are weakly group-theoretical by \cite[Proposition 4.1]{ENO}. Apply \textup{(1)} and restore the grading by \cite[Proposition 2.14(2)]{SY}.
\end{proof}

\subsection{Fusion rules on the constituents in the original grading}
\label{sec:branchorbit}

For a graded inclusion of regular VOAs of CFT type let $A=\operatorname{Com}_H(U)$. We now use only the $r_A$ distinct simple constituents of the branching spaces. Write $M^0=A,M^1,\ldots,M^{r_A-1}$ for them.

\begin{theorem}\label{thm:branchorbit}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type and $A=\operatorname{Com}_H(U)$. The simple constituents $M^i$ of the branching spaces label an intrinsic nondegenerate braided fusion category $\mathcal N_A$ with balancing $e^{2\pi i L_A(0)}$. Their one-point functions satisfy the conclusions of \compref{thm:regverlinde}{162}{Theorem~III.2.1}, with $N_{ij}^k$ interpreted as the fusion coefficients of $\mathcal N_A$. On labels, contragredience takes $X$ to $A'\boxtimes X^\vee$, where $A'$ is invertible. If $A$ is $C_2$-cofinite, this list exhausts the simple $A$-modules and $\mathcal N_A$ is the braided module category of $A$.
\end{theorem}

In particular \compref{lem:integralties}{126}{Lemma~II.5.5} applies within this list. Indeed, let $p_i$ be the multiplicity of the minimum weight in $M^i$. Then $S^2p=p$ by contragredience. By \cref{thm:kw}, each character has the same exponential growth rate at zero, so no entry of $Sp$ can vanish. All entries are positive by the inversion law.

Before $C_2$-cofiniteness is known we make no assertion here about other weak modules or the full dimensions of the intertwining spaces for $A$.

\begin{proof}
Take $B,a,E$ as in \cref{thm:relativeall}. Write $d=\ord(\sigma|_A)$ and $\mathcal J=\{\mathbf1\}$ or $\{\mathbf1,j\}$ according as $d=1$ or $2$, so $E=\bigoplus_{I\in\mathcal J}I$. Put
\[
           \mathcal N_A=(\mathcal C_B)^0_E,\qquad
           \operatorname{FPdim}\mathcal C_B=d^2\operatorname{FPdim}\mathcal N_A
\]
by \cite[Corollaries 3.30 and 3.32]{DMNO}. We have already identified the simple constituents with the free modules on representatives $X_i$ of the neutral orbits, with $X_0=\mathbf1$. These exhaust the local simples. For $d=2$ each simple receives a nonzero map from a free module as in \eqref{eq:cosfreepair}, which can be local only for positive sign. The product rule is \compref{eq:reginduce}{163}{(III.2.2)} with $\mathcal C_B$ in place of $\operatorname{Rep}(U)$.

Multiplying the twist of $\mathcal C_B$ by $e^{2\pi i a_0}$ gives another balancing. The latter factor is scalar on each $P_X$ and multiplicative on every channel by the zero-mode commutator. The new balancing is trivial on $E$ by integrality on $A$ and hence descends to local modules by the balancing identity. This gives the asserted operator. By the conjugacy in \cref{thm:relativeall} and the reconstruction in \cref{thm:cosrecover}, the category with this balancing depends only on $A$ up to equivalence. If $A$ is $C_2$-cofinite, it is regular by \cref{thm:costrace}. Taking the presentation $\C\vac\subseteq A$ now identifies this category with the one in \compref{cor:regcat}{165}{Corollary~III.2.2}.

\emph{Shifting a constituent.}
We verify the input to \compref{eq:regtrace}{163}{(III.2.3)}. In the notation of \cref{thm:relativeall} take the invertible pair
\[
           y=(H_*^{(x)},U_*^{(x_U)})
       \quad\text{in }\operatorname{Rep}(H_*)^{\rm op}
                           \boxtimes\operatorname{Rep}(U_*) .
\]
Invertibility follows from \cite[Corollary 2.10, Theorem 2.12 and Proposition 2.14]{LiSC}. The shifted copy $B^{(a)}$ occurs at this pair, by restricting the shifted vacuum. Thus the free $K$-module on $y$ is simple and local by the adjunction argument of \cref{thm:relativeall}. It gives an invertible label $L$ of $\mathcal C_B$ with $P_L=B^{(a)}$.

For every $X$ we have $P_X^{(a)}\simeq P_{XL}$. To see this, take an occurrence of $U_*^i\otimes P_X$ in a simple $H_*$-module $W$ and use the creation operator of type $\binom W{W\,H_*}$. Replace its first input $w$ by $\Delta(x,z)w$. This shifts the second module and the target, by the proof of \cite[Proposition 2.9]{LiSC}. On the chosen summand the input operator factors as $\Delta(x_U,z)\otimes\Delta(a,z)$. The powers in these operators are defined on eigenvectors. Indeed a weight-one zero mode with integral semisimple action on the algebra acts semisimply on each simple module by generating from one eigenvector, and the charges are rational by the weights before and after shifting. For $a_0$ use the difference of the commuting actions for $x,x_U$.

On second input $U_*\otimes B$ the resulting operator is therefore the product of the two shifted creation operators. It is nonzero by evaluating at the two vacua and using invertibility of the input change. Its $B$-component belongs to \eqref{eq:localio} since it is a component of an ambient operator as in \eqref{eq:cosio}. This gives the required channel from $X,L$ to the label of $P_X^{(a)}$. Invertibility of $L$ proves the assertion.

\emph{Inversion without a regularity assumption.}
Use the matrix $P$ with rows the indicators of the sets $\{L I X_i\mid I\in\mathcal J\}$. With $Z^B$ denoting the column of bracket traces on the $P_X$, the calculation of \compref{eq:regtrace}{163}{(III.2.3)} gives
\[
                    Z^A(v,\tau)=P Z^B(\Delta(-a,1)v,\tau)
                    \qquad(a_0v=0).
\] An $a_0$-neutral insertion belongs to $B$, and the bracket gradings match as before. For nonzero charge, the $A$-traces vanish on such insertions in $A$ and the $B$-traces on such insertions in $B$, by the commutator with $a_0$. For the $B$-traces use \cref{thm:alllocal}, passing between the geometrically modified traces and the bracket convention by the change of input in \compref{eq:geomslash}{53}{(II.2.15)}.

Here we must prove invariance of the row space directly. For $d=2$ the two labels in each row have equal twists, since the shifted weights on both summands are their original weights plus $\kappa/2$. If the labels are $Y,jY$, the balancing identity gives $\mu_Y=\theta_{jY}/(\theta_j\theta_Y)=-1$ since $\theta_j=-1$. They exhaust this sector since tensoring by $L$ exchanges the two signs. The categorical dimension of $j$ is $-1$ since its self-braiding is the identity and its ribbon twist is $-1$, by the partial trace of the braiding. Thus for monodromy sign $\mu_Z$ the Hopf link formula gives
\[
             S^B_{jY,Z}=-\mu_Z S^B_{Y,Z}.
\]
Adding the rows for $Y,jY$ with $\mu_Y=-1$ gives zero on the positive sector and equal entries on the pairs of the negative sector. This proves invariance under inversion, and equality of twists gives invariance under translation. For $d=1$ invariance is automatic.

Consequently the action $\rho_A$ on these traces satisfies $\rho_A(g)P=P\rho_B(g)$ as in \compref{eq:regP}{164}{(III.2.4)}. In particular $PP^{\mathsf t}=d\id$ gives $S=d^{-1}PS^BP^{\mathsf t}$. The remainder of the proof of \compref{thm:regverlinde}{162}{Theorem~III.2.1} uses only this restriction, the product rule and the modular representation of the corrected ribbon category. In particular $S_{il}=d S^B_{LX_i,LX_l}$.

It remains to check that contragredience preserves the list. Squaring inversion dualizes the labels $L I X_i$ in the $i$th row. Removing the factor $L$ from the dual row gives the orbit of $L^{-2}X_i^\vee$. On the other hand, the bracket-weight calculation in the proof of \compref{thm:regverlinde}{162}{Theorem~III.2.1} identifies this transformed row with the complete trace of $(M^i)'$. By \compref{lem:traceweight}{37}{Lemma~I.5.2} these traces cannot agree for inequivalent simple ordinary modules, even if we have to adjoin $(M^i)'$ to the list for the comparison. Thus $(M^i)'$ is the indicated constituent. Taking $i=0$ identifies $A'$ with the orbit of $L^{-2}$.
\end{proof}

\begin{corollary}\label[corollary]{cor:lowbranch}
In the setting of \cref{thm:branchorbit}, $A$ is regular if $\mathcal N_A$ is weakly group-theoretical, if $r_A\le3$, or if $r_A=4$ and $A$ is not self-contragredient. In the non-self-contragredient cases with $r_A\le4$ the fusion group is cyclic of order three or four.
\end{corollary}

\begin{proof}
If $\mathcal N_A$ is weakly group-theoretical, so is $\mathcal C_B$. Indeed for $d=2$ the algebra $E$ is the function algebra of a Tannakian subcategory by its self-braiding. The de-equivariantization is a group extension of its neutral component $\mathcal N_A$, and equivariantizing recovers $\mathcal C_B$ \cite[Proposition 4.56]{DGNO}, \cite[Proposition 4.1]{ENO}. Now \cref{thm:ressmall} gives regularity of $B$. Restore the grading and the possible extension by \cite[Proposition 2.14(2) and Lemma 2.15(2)]{SY}.

If $A$ is self-contragredient then $A=B$ and \cref{thm:ressmall} applies at rank at most three. Otherwise $A'$ is a nonunit invertible of twist one. The double-braiding argument in the converse part of \compref{prop:weakreg}{170}{Proposition~III.2.7} uses only this fact, balancing and nondegeneracy. Hence at rank at most four all labels are invertible. Thus $\mathcal N_A$ is pointed, so the first case gives regularity. Apply \compref{prop:weakreg}{170}{Proposition~III.2.7}, since now $r_A=r(A)$ by \cref{thm:costrace}.
\end{proof}

\begin{theorem}\label{thm:twocoset}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. Suppose $\operatorname{Rep}(H)$ is weakly group-theoretical. Suppose further that, as braided categories,
\[
             \operatorname{Rep}(U)\simeq\mathcal R\boxtimes\mathcal W
\]
where $\mathcal W$ is weakly group-theoretical, and $\mathcal R$ has rank at most three or is the product of two copies of the same pseudo-unitary Fibonacci category. Either factor can be trivial. Then $A=\operatorname{Com}_H(U)$ is regular, and is strongly rational if $H$ is.

Suppose moreover that $U$ itself has two simple modules, has the three simple modules of \compref{eq:seventhfusion}{144}{(IV.5.26)}, or has the product of the two Fibonacci categories just specified. Then $U$ is positive strongly rational. If $H\ne U\otimes A$, there is a braided equivalence
\begin{equation}\label{eq:twocomplement}
         \operatorname{Rep}(A)\simeq
          \operatorname{Rep}(U)^{\rm rev}\boxtimes\operatorname{Rep}(H).
\end{equation}
For strongly rational $H$ this is a ribbon equivalence and $A$ is positive. In particular when $H$ is strongly rational holomorphic the coset realizes the reverse ribbon category in these cases.
\end{theorem}

\begin{proof}
First suppose $H$ strongly rational. It is positive by \compref{thm:unitary}{129}{Theorem~II.5.8}. Thus $U$ is strongly rational with positive categorical dimensions by \cref{cor:unitarycoset}. If $\mathcal R$ is weakly group-theoretical, regularity follows from \cref{thm:ressmall}. Otherwise $\mathcal R$ has the Fibonacci rules, \compref{eq:seventhfusion}{144}{(IV.5.26)} or the two equal Fibonacci factors. In each case every nonunit label has nontrivial twist and generates a subcategory which is not weakly integral. For the product case its square contains a Fibonacci label. For the ring \compref{eq:seventhfusion}{144}{(IV.5.26)} the congruences in \compref{lem:orderloops}{144}{Lemma~IV.5.12} would make both twists trivial if either were trivial, contradicting nondegeneracy. For a Fibonacci factor the twist has order five. On two equal factors the third twist is its square, since the fusion rules force uniqueness of the ribbon structure.

In \eqref{eq:kernelcos} put $\mathcal T=\operatorname{Rep}(H)^{\rm op}\boxtimes\mathcal W$, so that $K$ belongs to $\mathcal T\boxtimes\mathcal R$. Its intersection with $\mathcal R$ is the unit by trivial twist. By \cite[Theorem 3.6]{DNO}, any nontrivial pairing across the two factors would identify a nontrivial fusion subcategory of $\mathcal R$ with the reverse of a subcategory of the local modules over $K\cap\mathcal T$ in $\mathcal T$. The latter category is weakly group-theoretical by \cite[Proposition 4.1]{ENO}, since it is a fusion subcategory of the category of modules over a connected \'etale algebra, a quotient under the free module functor. This is impossible. Thus $K$ lies entirely in $\mathcal T$. Taking local modules leaves $\mathcal R$ unchanged, since the action and locality equations separate on its isotypic components. The other factor still has positive dimensions by \eqref{eq:localdim}. Apply \cref{thm:ressmall}.

In the second assertion the nonunit twists of $U$ are nontrivial, so $U$ is positive by \eqref{eq:cosmin}. The intersection of $K$ with $\operatorname{Rep}(H)^{\rm op}$ is trivial by the first paragraph of the proof of \cref{thm:branchmirror}. Assume now $H\ne U\otimes A$. The preceding argument gives $K=\mathbf1$ unless $U$ has rank two with invertible nonunit label $i$. In this remaining case $M^{0,i}\ne0$, since otherwise only the vacuum summand $U\otimes A$ would occur. The free module on $(0,i)$ is simple and admits a nonzero map to a local module by \eqref{eq:costyped} and adjunction, hence is local. Thus $(0,i)$ centralizes $K$, excluding $i$ from its support by nondegeneracy. Again $K=\mathbf1$.

For $H\ne U\otimes A$, \cref{thm:cosrecover} now gives \eqref{eq:twocomplement}. To see positivity, both factors have positive categorical dimensions. Every Galois translate of the unit in the weakly integral factor is invertible, since its squared dimensions are integers and the absolute value of the vacuum entry of $S$ is fixed. The product of a Galois translate of the unit with its dual therefore belongs to the first factor. All its nonunit labels have nontrivial twists. Thus \compref{prop:weakint}{128}{Proposition~II.5.7} gives positivity. When $H=U\otimes A$, positivity follows by tensoring any simple $A$-module with $U$. This case is impossible for holomorphic $H$ and nontrivial $\operatorname{Rep}(U)$.

For regular $H$, the simultaneous correction of \cref{thm:relativeall} has $\sigma=1$ on $H$ by \compref{prop:weakreg}{170}{Proposition~III.2.7}, so $H_*,U_*$ have the same braided categories as $H,U$. The preceding argument gives regularity of the coset with corrected grading, hence with the given one by \cite[Proposition 2.14(2)]{SY}. In the second assertion $U$ is already strongly rational by \compref{prop:weakreg}{170}{Proposition~III.2.7}. Thus the correcting state on $U$ is zero by \compref{thm:conformal}{166}{Theorem~III.2.3}. The corrected coset has the same braided category as $A$ by the change of grading in \compref{cor:regcat}{165}{Corollary~III.2.2}, giving the equivalence.
\end{proof}

\subsection{Dimensions in individual weights}\label{sec:branchcoeff}

We give the coefficient form of \cref{thm:kw}, including a uniformity statement when the two ambient algebras vary. The Bessel function here is the usual first term of the Rademacher expansion, cf.\ \cite[(2.12)--(2.14)]{DMMV}. We give the estimate directly since we need the dependence on the coset alone.

\begin{corollary}\label[corollary]{cor:branchcoeff}
For a graded inclusion $U\subseteq H$ of regular VOAs of CFT type suppose $A=\operatorname{Com}_H(U)\ne\C\vac$. Write $b=\delta_A/24>0$. Let $P$ be a nonzero branching space $L_i^j$ or any one of its simple constituents. Set
\[
             u_P=\lim_{y\downarrow0} e^{-2\pi b/y}\chi_P(iy).
\]
This limit is strictly positive. It is $Q_{ji}$ for $L_i^j$, and $(Sm)_P$ for a simple constituent, with $S$ from \cref{thm:branchorbit} and $m_i=\dim M^i_{c(A)/24-b}$.
For $x$ in the translate of $\Z$ of the exponents of $\chi_P$,
\begin{equation}\label{eq:branchcoeff}
    \dim P_{x+c(A)/24}
        = 2\pi u_P\sqrt{b/x}\ I_1(4\pi\sqrt{bx})
                      \left(1+O_r(e^{-\epsilon_r\sqrt{x/b}})\right)
                      \qquad \bigl(x\ge C_r(1+b)^2\bigr).
\end{equation}
Here $I_1$ is the modified Bessel function. The positive constants depend only on an upper bound $r$ for $r_A$, even for a branching space of unbounded length. In particular the leading equivalent is
\[
                   \frac{u_P b^{1/4}}{\sqrt2\,x^{3/4}}e^{4\pi\sqrt{bx}} .
\]

One can also retain the whole polar part. Write $u_P(\beta)$ for the coefficient of $q^{-\beta}$ in $\chi_P(-1/\tau)$, so that $u_P(b)=u_P$. For every $x\ge4b$ in the exponent class of $\chi_P$ we have
\begin{equation}\label{eq:branchpolar}
 \left|\dim P_{x+c(A)/24}-
     2\pi\sum_{0<\beta\le b} u_P(\beta)\sqrt{\beta/x}\,
                                I_1(4\pi\sqrt{\beta x})\right|
            \le u_P\exp\!\big(2\pi\sqrt{bx}+O_r(1+b)\big).
\end{equation}
\end{corollary}

\begin{proof}
If $\delta_A=0$, \cref{thm:kw} gives bounded graded dimension for $A$, hence finite dimension. Translation is injective on positive weights by \compref{eq:lastlowering}{52}{(II.2.14)}, forcing $A=\C\vac$. For $b>0$ take the column $F$ of simple constituent characters. Its least exponent is $-b$ by \eqref{eq:cosmin}. Inversion and \cref{thm:kw} give $u=Sm>0$, since a vanishing entry would reduce the exponential rate. Each branching space is a finite sum of these constituents on the same translate of $\Z$. Its leading coefficient is their sum with multiplicities by \eqref{eq:kwlimit}. Thus it will suffice to give a relative error bound for each entry of $F$.

We record the two uniform estimates needed below. The exponents belong to $\lambda\Z$ for some $\lambda>0$ depending only on $r$, by \cref{thm:branchorbit} and \compref{lem:twistlevel}{21}{Lemma~I.3.5}. In detail one may take $\lambda=1/L(r)$ with
\[
  L(r)=\operatorname{lcm}\{p^a\le8r\mid p\text{ prime},\ a\ge1,\
                        |((\Z/p^a\Z)^\times)^2|\le r\}.
\]
The proof uses only the congruence and Galois properties of the trace matrices, supplied here by \cref{thm:branchorbit}. In particular $b\ge\lambda$. For $v\ge1/2$ we have
\begin{equation}\label{eq:branchuniform}
 \|F(iv)\|\le \exp\!\big(2\pi bv+O_r(v+b/v)\big),
          \qquad \min_P u_P\ge\exp\!\big(-O_r(\sqrt{1+b})\big).
\end{equation}
For the first bound apply the change of insertion in the proof of \cref{thm:branchorbit} to the vacuum. Since $\Delta(-a,1)\vac=\vac$, each entry of $F$ is a sum of at most two characters in the intrinsic list for the corrected coset $B$. By \eqref{eq:relativefour} and the proof of \cref{thm:relativeall} we have $r_B\le4r$ and $\delta_B=\delta_A=24b$. We justify the use of the thermal estimate \compref{eq:localtemp}{109}{(II.6.4)} without assuming regularity of $B$.

Write $f_i$ for the Frobenius--Perron dimensions in $\mathcal C_B$ and
\[
       R(t)=\max_i f_i^{-1}\tr_{P_i}e^{-tL_B(0)} .
\]
The proof of \compref{prop:tensorio}{108}{Proposition~II.6.2} requires the four-point expansions, their monodromy and the pairings to the unit, all available by \cref{thm:localcos}. Tensoring those systems and using \compref{lem:tensororder}{107}{Lemma~II.6.1} gives the same injection for the specified fields. Thus \compref{eq:fusionthermal}{109}{(II.6.3)} for equal inputs gives
\[
        R(t)^2\le e^{D_rt/2} R(t/2)
\]
for a constant depending only on $r$, by \compref{eq:minweight}{19}{(I.3.15)}, \compref{eq:fpchannels}{20}{(I.3.18)} and the dimension bound $D(4r)$. Since $\lim_{t\downarrow0}t\log R(t)=4\pi^2 b$ by \cref{thm:kw}, iteration gives $\log R(t)\le 4\pi^2 b/t+D_rt/3$. Take $t=2\pi v$. Restoring the character normalization contributes the factor $\exp(2\pi v c(B)/24)$, at most $\exp(2\pi bv)$. This proves the first inequality. Taking $v=\sqrt{1+b}$ bounds the coefficient column at $q^{-\beta}$, for $0<\beta\le b$, by
\begin{equation}\label{eq:branchpolarsize}
             \exp\!\big(O_r((1+b-\beta)\sqrt{1+b})\big).
\end{equation}
This also bounds $|u_P(\beta)|$ by unitarity. In particular $m_P\le\exp(O_r(\sqrt{1+b}))$. There are only finitely many possibilities for $S$ at bounded $r$, by the ribbon category of $B$, rank finiteness and the formula for $S$ in \cref{thm:branchorbit}. Its entries are algebraic. After clearing a common denominator, each entry of $Sm$ is a nonzero algebraic integer. All its conjugates are bounded by $\exp(O_r(\sqrt{1+b}))$ and their product has absolute value at least one. This gives the second inequality in \eqref{eq:branchuniform}.

To prove \eqref{eq:branchpolar}, set $y=\tfrac12\sqrt{b/x}\le1/4$ and integrate $F_P(\tau)e^{-2\pi i x\tau}$ on $\tau=t+iy$ for $-1/2\le t\le1/2$. On $|t|\ge\sqrt3\,y$ the height $v$ in the standard fundamental domain is at most $1/(4y)$. Indeed $|c\tau+d|^2\ge4y^2$ for every primitive bottom row. For $|c|\ge2$ use the imaginary part alone. For $|c|=1$ the smallest possible real part in absolute value is $|t|$, and for $c=0$ we have $|d|=1$. By unitarity and nonnegativity of the coefficients,
\[
      \|F(\tau)\|\le\|F(iv)\|\le e^{2\pi b(v-1/2)}\|F(i/2)\|.
\]
Since $b/(4y)+xy=\sqrt{bx}$, the integral over this part has the required bound by \eqref{eq:branchuniform}.

On $|t|\le\sqrt3\,y$ write $F(\tau)=S F(-1/\tau)$, using the inversion law at $-1/\tau$. The same law at $\tau$ identifies the coefficient of $e^{2\pi i\beta/\tau}$ in this expression for $F_P(\tau)$ with $u_P(\beta)$. These two uses of inversion do not require $S^2$ to fix each label. The height $\Im(-1/\tau)$ is at least $1/(4y)\ge1$. The nonpolar part of $F(-1/\tau)$ has norm at most $\|F(i/2)\|$. For each polar term integrate $e^{2\pi i(\beta/\tau-x\tau)}$ by closing the segment clockwise along the lower arc of $|\tau|=2y$. The arc runs from angle $\pi/6$ to $-7\pi/6$, so $\Im\tau\le y$ throughout. Since the real part of the exponent there is $2\pi(\beta/(4y^2)+x)\Im\tau$, the modulus is at most
\[
              e^{2\pi y(\beta/(4y^2)+x)}\le e^{2\pi\sqrt{bx}}.
\]
Write $F_i(\beta)$ for the coefficient of $q^{-\beta}$ before inversion. By nonnegativity and the unit norm of the $P$th row of $S$,
\[
  \sum_{\beta>0}|u_P(\beta)|
   \le\sum_i |S_{Pi}|\sum_{\beta>0} F_i(\beta)
   \le\|F(i/2)\|.
\] Multiplying the residues at zero by $-2\pi i$ for the clockwise orientation gives exactly the Bessel terms in \eqref{eq:branchpolar}, since
\[
  -2\pi i\Res_{\tau=0}e^{2\pi i(\beta/\tau-x\tau)}
   =4\pi^2\beta\sum_{k\ge0}\frac{(4\pi^2\beta x)^k}{k!(k+1)!}
   =2\pi\sqrt{\beta/x}\,I_1(4\pi\sqrt{\beta x}) .
\]
The two parts of the segment have total length one and the lower arc has length $8\pi y/3$. Hence the absolute error for each simple constituent is at most
\[
       (1+8\pi y/3)\|F(i/2)\|\,e^{2\pi\sqrt{bx}}
       \le \exp\!\big(2\pi\sqrt{bx}+O_r(1+b)\big).
\] The lower bound for $u_P$ in \eqref{eq:branchuniform} allows us to insert the factor $u_P$ at the cost of increasing the implicit constant. This proves \eqref{eq:branchpolar} for a simple constituent.

Finally $I_1(z)\sim e^z/\sqrt{2\pi z}$ on the positive real axis. Put $w=\sqrt{x/b}$. For $\beta<b$ the loss in the exponent compared with the term at $b$ is
\[
            4\pi(\sqrt{bx}-\sqrt{\beta x})\ge2\pi(b-\beta)w .
\]
Since $b-\beta\ge\lambda$ and $w\ge\sqrt{C_r}\sqrt{1+b}$, increasing $C_r$ absorbs \eqref{eq:branchpolarsize} and $1/u_P$ into half this loss. The remaining exponential bounds sum geometrically to $O_r(e^{-\epsilon_r w})$. The error in \eqref{eq:branchpolar} divided by the leading Bessel term satisfies the same estimate since $b\ge\lambda$. This proves \eqref{eq:branchcoeff}. For a branching space $\bigoplus_P n_P P$, the absolute errors add with weights $n_P$ and the leading constant is $\sum_P n_Pu_P$. Dividing by this positive sum preserves the same relative bound regardless of the length. The same summation proves \eqref{eq:branchpolar}.
\end{proof}

\section{Computing the coset and its branching spaces}\label{sec:cosalg}

\subsection{Detecting the summands and computing the coset}

Write $b(V)$ for the number of distinct lowest weights modulo $\Z$ of a regular VOA $V$ of CFT type.

\begin{proposition}\label[proposition]{prop:branch}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type and use \eqref{eq:cosdec}. Put
\[
       \delta=c_{\rm eff}(H)-c_{\rm eff}(U),\qquad
       d=\min\{r(U)r(H),\, (b(U)b(H))^3\}.
\]
Then $\delta\ge0$. Each nonzero $L_i^j$ contains a vector of weight at most
\begin{equation}\label{eq:branch}
          h_{\min}(H)-h_{\min}(U)+d\delta/24+d(d-1)/12 .
\end{equation}
If $A$ is regular, then
\[
 c_{\rm eff}(A)=\delta,\qquad b(A)\le b(U)b(H),\qquad
 F(A)\le F(U)F(H).
\]
Equality in the last bound is equivalent to a braided equivalence $\operatorname{Rep}(A)\simeq\operatorname{Rep}(U)^{\rm rev}\boxtimes\operatorname{Rep}(H)$. If the categories of both $U$ and $H$ are weakly group-theoretical, or both solvable, the category of $A$ has the same property.
\end{proposition}

\begin{proof}
By \cref{thm:costrace} the minimum exponent of the column of all branching functions $Z(\vac)$ is $-\delta/24$. Also $\delta\ge0$ since $D_A(t)\ge1$ and $\delta=\delta_A$. Its translation matrix has at most $b(U)b(H)$ eigenvalues. As in \compref{eq:fourunip}{22}{(I.3.21)}, each entry has a space of translates of dimension at most $d$. Thus \compref{eq:levelval}{22}{(I.3.22)} gives \eqref{eq:branch}. When $A$ is regular, all its simples occur in the $L_i^j$ and every weight there is congruent to $h_{H^j}-h_{U^i}$ modulo $\Z$. This proves the first two assertions on $A$.

Use the reversal theorem of Davydov, Nikshych and Ostrik \cite[Theorem 3.14]{DNO}. Indeed $H$ is a connected \'etale algebra in $\operatorname{Rep}(A)\boxtimes\operatorname{Rep}(U)$ with local modules $\operatorname{Rep}(H)$, by \compref{lem:separable}{238}{Lemma~III.3.3} and \compref{prop:interregular}{238}{Proposition~III.3.4}. Its intersection with the first factor is the unit, because $L_0^0=A$. Thus there is a connected \'etale algebra $B$ in $\mathcal D=\operatorname{Rep}(U)\boxtimes\operatorname{Rep}(H)^{\rm rev}$ with
\[
      \mathcal D^0_B\simeq\operatorname{Rep}(A)^{\rm rev},\qquad
       F(A)=F(U)F(H)/\operatorname{FPdim}(B)^2 ,
\]
using \cite[Corollary 3.32]{DMNO}. Equality in the bound holds precisely for $B=\mathbf1$, giving the stated equivalence. Its converse follows by taking dimensions. The free module functor $\mathcal D\to\mathcal D_B$ is a surjective tensor functor and the local modules form a fusion subcategory. The permanence assertions follow by \cite[Propositions 4.1 and 4.5]{ENO}.
\end{proof}

\begin{corollary}\label[corollary]{cor:coslist}
Given an integer $D\ge1$, one can list up to isomorphism all graded inclusions $U\subseteq H$ of regular VOAs of CFT type with $\dim R_U,\dim R_H\le D$. For each inclusion one can determine which $L_i^j$ occur and test the hypotheses of \cref{thm:smallcoset,thm:solvcoset,thm:twocoset}. Whenever one of these theorems applies one can compute the coset, with all the data of \compref{thm:arithmetic}{214}{Theorem~IV.2.1} and \compref{thm:algcat}{224}{Theorem~IV.2.9}, and the decompositions of all the $H^j$ into simple $U\otimes A$-modules.

For $U,H$ both having weakly group-theoretical module categories we can instead use upper bounds on $c_{\rm eff}(H), b(U),b(H)$.
\end{corollary}

\begin{proof}
Use \compref{thm:arithmetic}{214}{Theorem~IV.2.1}, or \compref{thm:wgt}{248}{Theorem~IV.4.1} with $c_{\rm eff}(U)\le c_{\rm eff}(H)$ in the second case. Apply \compref{thm:embedding}{232}{Theorem~IV.3.5} and the orbit computation of \compref{thm:extlist}{245}{Theorem~IV.3.6}, omitting the constraint on the conformal vector. To find $(L_i^j)_s$, use the simple top of $U^i$ in weight $s+h_{U^i}$ of $H^j$. As in \compref{thm:extlist}{245}{Theorem~IV.3.6} impose the negative degree and zero-mode conditions for the strong generators of $U$. The $U$-mode degrees are the ambient degrees, so only finitely many negative degrees can contribute. The argument in each $U$-summand gives the same characterization of the tops even when the multiplicity spaces are infinite. This calculates each space by linear algebra. Test $s$ in $h_{H^j}-h_{U^i}+\Z$, from the minimum in \eqref{eq:cosmin} to the bound \eqref{eq:branch}.

For \cref{thm:solvcoset} use \cref{lem:passsolv} on the fusion subcategory generated by the labels with $L_i^0\ne0$. Test for transparent Tannakian subcategories by enumerating fusion subcategories, checking double braidings and testing braided equivalence with $\operatorname{Rep}(G)$ over the algebraic numbers. The group order is the Frobenius--Perron dimension of the candidate, so a noninteger excludes it. For a given order enumerate finite multiplication tables. The equivalence equations are the tensor and braid equations in \compref{thm:algcat}{224}{Theorem~IV.2.9}.

To test solvability pass to the neutral component of the universal grading when this reduces the dimension. It is generated by the products of simple objects with their duals \cite[Proposition 2.3]{DGNO}. Solvability is equivalent for these two categories since the grading group is abelian. Otherwise, unless the category is trivial, the half-braiding argument in \cref{thm:solvcoset} shows that solvability requires a transparent cyclic Tannakian subcategory of prime order. This argument needs no ribbon structure. If one exists, solvability is equivalent to that of the de-equivariantization by \cite[Theorem 4.18]{DGNO} and \cite[Proposition 4.5]{ENO}.

For either test transport the function algebra by the chosen equivalence. Split the free modules on simples by primitive idempotents of their endomorphism algebras, computed by the module equations. They contain all simples since every module is a quotient of a free one. Compute the relative tensor products by coequalizing the two actions, and the associator and braiding by passing the original ones to the quotients. These are finite linear algebra or polynomial equations, as are identifying equivalent summands and choosing decomposition maps. Each recursion decreases the dimension by a factor of at least two.

To test \cref{thm:twocoset}, enumerate the fusion subcategories of the indicated ranks and rules in $\operatorname{Rep}(U)$. Check nondegeneracy and compute their centralizers by double braiding. The product with the centralizer exhausts the category by \cite[Theorem 3.13]{DGNO}. For two equal Fibonacci factors one checks that the two simple Fibonacci labels centralize one another, generate the indicated subcategory and have equivalent braided categories of the specified type by \cite[Theorem 16]{DB}.
For the nondegenerate centralizer $\mathcal W$ use the categorical part of \compref{prop:wgtcover}{249}{Proposition~IV.4.3}. Choose a maximal Tannakian subcategory of $\mathcal W\boxtimes\mathcal W$ by the finite tests above, here without requiring transparency. Compute the local modules over its function algebra and test whether they are pointed. If $\mathcal W$ is weakly group-theoretical, pointedness follows from the core and Witt class argument in that proof. Conversely a pointed neutral component gives a weakly group-theoretical de-equivariantization by the faithful grading, and then the same holds for its equivariantization and the subcategory $\mathcal W$ by \cite[Proposition 4.56]{DGNO} and \cite[Proposition 4.1]{ENO}. This test needs no VOA realizing the centralizer.

All other tests use the charges, the fusion rules and \compref{thm:wgt}{248}{Theorem~IV.4.1}. Compute the coset in each weight by the kernel formula \cite[(2.6)]{McMirror} and compute its $C_2$-dimension by the iteration of \compref{cor:actionlist}{246}{Corollary~IV.3.7}. Starting with $d=1$, replace $d$ by $\dim(R_A)_{\le B_{d+1}}$ until stable, where $B_D=\min\{2^{D-1},\lfloor4(1.565)^D\rfloor\}$ as in \compref{eq:BD}{43}{(I.5.13)}. The stopping rule is \compref{eq:dimensiontest}{44}{(I.5.17)}, and termination follows from regularity in the cases under consideration. Identify the coset on the resulting list of \compref{thm:arithmetic}{214}{Theorem~IV.2.1} by \compref{cor:fulltrunc}{216}{Corollary~IV.2.3}. The top calculation with $U\otimes A$ in place of $U$ now gives the last assertion, since the inclusion is conformal.
\end{proof}

\begin{corollary}\label[corollary]{cor:coscandidates}
\begin{enumerate}
\item In \cref{cor:coslist} one can list up to VOA isomorphism all cosets for strongly rational $H$. One can compute over a common number field their graded spaces and all products in any specified weights, together with the modules and the fields in \cref{thm:cosrecover}\textup{(1)}.
\item Fix a strongly rational $U$ given on a list of \compref{thm:arithmetic}{214}{Theorem~IV.2.1}. Given a nonnegative rational $C$ and an integer $r\ge1$, one can compute a finite list of pairwise nonisomorphic simple self-contragredient VOAs of CFT type with the same output as in \textup{(1)}. Its $C_2$-cofinite members are precisely the positive strongly rational VOAs $V$ of charge at most $C$ with
\begin{equation}\label{eq:reversecandidates}
       \operatorname{Rep}(V)\simeq
          \operatorname{Rep}(U)^{\rm rev}\boxtimes\mathcal W,
       \qquad \mathcal W\text{ weakly group-theoretical of rank at most }r
\end{equation}
as ribbon categories. One may prescribe the charge and a given $\mathcal W$ over the algebraic numbers. For $r=1$ this gives a computable upper bound on the number of positive members of each reverse bulk genus and a common number field for their models. If $\operatorname{Rep}(U)$ is unitarizable as a fusion category, the bound covers the entire reverse bulk genus.
\end{enumerate}
These algorithms terminate without a regularity test for the cosets. They do not decide in general which entries are $C_2$-cofinite.
\end{corollary}

\begin{proof}
For \textup{(1)}, compute the inclusions and the actions by restriction. For each coefficient in \eqref{eq:cosio} one can select finitely many coordinates of the $U$-fields of full rank by searching in increasing weights, since they form a basis. This calculates the coefficient by linear algebra from the $H$-fields. Work over the field of these coefficients and of the inclusion. Use $c(A)=c(H)-c(U)$ to bound the charges on this finite list. By \eqref{eq:brank} an integer $R\ge2$ bounding the products $F(H)F(U)$ suffices for both rank and Frobenius--Perron dimension, without computing $K$. Compare the data in \cref{thm:cosrecover} by polynomial equations with inverse matrices adjoined.

We can separate the $P_X$ without changing from analytic to algebraic fusion bases. Only the weight spaces through $H_0$ of \cref{thm:cosrecover} are needed for the initial matrix algebra. Indeed every $P_X$ starts there. Put $B(a)=L(a)-4a$. At $a=b_*$ the first estimate preceding Step~1 of \compref{thm:barerecover}{110}{Theorem~II.7.1} applies by the proof of \cref{thm:cosrecover}. Restrict its source and target weight indices to weights at most $H_0$. Thus the simultaneous action blocks of states through $B(b_*)$ on the $M^x$ span
\[
             \bigoplus_X \End((P_X)_{\le H_0})
\]
with the repetitions in \eqref{eq:costyped}. Compute matrix units over a finite number field extension, respecting the weight projections. At a lowest diagonal matrix unit in each block, choose a basis of its image in each $M^x$. Each basis vector generates a copy of the corresponding $P_X$. For any later weight take $a$ at least $b_*$ and at least that weight. Images under the blocks of single modes of states through $B(a)$ span that weight in the copy, by the same estimate. The relations among the images are the same for all copies, since the lowest vectors correspond under module isomorphisms. Thus choosing independent images in one copy gives compatible bases over the same field in all copies.

The components of \eqref{eq:cosio} between these copies span the images of \eqref{eq:localio}. Indeed a nonzero morphism from $X\boxtimes_K Y$ to $Z$ remains nonzero on precomposing with the quotient and taking some simple source and target components in $\mathcal D$. Dualizing gives the spanning assertion. Use \compref{eq:onepairio}{121}{(II.7.26)} to select a basis in a bounded range and use the same combinations in all weights. This proves the field assertion.

For \textup{(2)}, list the strongly rational $H$ with weakly group-theoretical category, charge at most $C+c(U)$ and rank at most $r$ by \compref{thm:wgt}{248}{Theorem~IV.4.1}, using the empty list if the charge bound is negative. Impose any prescribed category or charge on this list, adding $c(U)$ to the prescribed charge. Use \textup{(1)} for the inclusions of the given $U$ in these $H$, retaining only those satisfying \eqref{eq:cospos} before removing repetitions. This is a finite test by \eqref{eq:cosmin} and the calculation of each multiplicity space. For a $C_2$-cofinite entry, \cref{thm:cosrecover}\textup{(3)} and \eqref{eq:cospos} give positivity and \eqref{eq:reversecandidates} with $\mathcal W=\operatorname{Rep}(H)$.

Conversely let $V$ satisfy the stated conditions. The simple objects of $\operatorname{Rep}(U)$ have positive categorical dimensions by the equivalence, so their lowest weights are nonnegative by \compref{lem:positive}{13}{Lemma~I.2.4}. Use the diagonal algebra on the two reverse factors of $U\otimes V$, pairing each simple with the corresponding dual as in \cref{thm:reverse}. Every nonunit pair has strictly positive total lowest weight. This construction also works in the presence of further factors on either side. The connected \'etale algebra on the paired factors has trivial twist and gives a simple extension $H$ of CFT type by \cite[Proposition 3.8 and proof]{MR} and \cite[Theorem 3.2]{HKL}. It is strongly rational by \cite[Theorem 4.10]{CMSY}. By \cite[Corollary 3.32]{DMNO} the local category on the paired factors has dimension one. The locality equations separate over the remaining factors as in the proof of \cref{thm:twocoset}, leaving these factors unchanged.

Here $\operatorname{Rep}(H)\simeq\mathcal W$, and its simples are induced from the unit on the paired factors and a label $a$ on $\mathcal W$. Restricting the free module gives
\[
                    H^a=\bigoplus_i U^i\otimes V^{i^\vee,a}
\]
in the labeling of \eqref{eq:reversecandidates}. Thus $A=V$ and \eqref{eq:cospos} holds. This proves exhaustion. For $r=1$ and unitarizable $\operatorname{Rep}(U)$ use \compref{thm:unitary}{129}{Theorem~II.5.8}. In any case a search for \compref{eq:finitegap}{44}{(I.5.15)} recognizes each $C_2$-cofinite entry eventually.
\end{proof}

\begin{corollary}\label[corollary]{cor:cosnumberfield}
For each coset $A$ in \cref{thm:cosfinite} there is a number field over which $A$, the simple constituents $P_X$ of the branching spaces and bases of the spaces \eqref{eq:localio} are defined.
\end{corollary}

\begin{proof}
Fix one realizing inclusion. The argument of \cref{cor:coslist} up to the computation of the multiplicity spaces gives a model of this inclusion over a number field by \compref{thm:arithmetic}{214}{Theorem~IV.2.1} and \compref{thm:embedding}{232}{Theorem~IV.3.5}. The linear algebra in the proof of \cref{cor:coscandidates}\textup{(1)} then separates the constituents and their fields over a finite extension. It uses the bounds in \cref{thm:cosrecover} for this one inclusion. Neither the finiteness just proved nor a regularity test for the coset enters this construction.
\end{proof}

\section{Factors with two or three simple objects}\label{sec:products}

For a strongly rational VOA with a product of non-pseudo-unitary Fibonacci categories and a pseudo-unitary complement, we treat the two possible twists of a Fibonacci generator separately. Factors of twist $e^{-2\pi i/5}$ split off as Yang--Lee VOAs. For twist $e^{2\pi i/5}$ we instead find a simple current extension encoded by an even binary code (\cref{thm:fibpower}). We determine the charges and the algebras of least charge for pure products in \cref{cor:fibpure}, and then turn to the classification algorithm in \cref{thm:fiblist}.

We first allow a pseudo-unitary complement for the non-pseudo-unitary Fibonacci factors. For positivity of the remaining VOA and for the three-object factors we will use the more specific hypothesis
\begin{equation}\label{eq:complementhyp}
       \mathcal D\simeq\mathcal U\boxtimes\mathcal W ,
\end{equation}
where $\mathcal U$ is braided equivalent to a unitary braided fusion category and has no nontrivial invertible simple objects, and $\mathcal W$ is weakly integral. All equivalences of products here are braided. In particular one may take $\mathcal U$ trivial. The point of the restriction on invertibles is that a simple current of $\mathcal D$ then belongs to $\mathcal W$.

\begin{lemma}\label[lemma]{lem:unitaryfactor}
Let $H$ be strongly rational with $\operatorname{Rep}(H)\simeq\mathcal U\boxtimes\mathcal W$, where $\mathcal U$ is unitary up to braided equivalence and $\mathcal W$ is weakly integral. Then $H$ is positive. Here $\mathcal U$ may have nontrivial invertible objects.
\end{lemma}

\begin{proof}
The two factors are nondegenerate and pseudo-unitary, hence so is their product. Equip them with the induced ribbon structures. By \compref{prop:weakint}{128}{Proposition~II.5.7} the dimensions are positive, and we need only consider summands of $aa^\vee$ for Galois translates $a$ of the unit. In the product the Galois action on columns of fusion eigenvalues is componentwise, by restriction to either factor. In $\mathcal W$ the translate of the unit is invertible since the square of the vacuum entry is rational, as in the last paragraph of the proof of \compref{prop:weakint}{128}{Proposition~II.5.7}. Thus $aa^\vee$ belongs to $\mathcal U$. Every nonvacuum simple there has positive lowest weight by \compref{thm:unitary}{129}{Theorem~II.5.8}.
\end{proof}

We will use unitarity for the subcategories on the even labels of $L_k(\mathfrak{sl}_2)$, $k$ odd. The affine module category is unitary by \cite[Theorem 8.4]{GuiII}. These subcategories are nondegenerate, since the order-two current of label $k$ has twist $\pm i$ and precisely the even labels in its centralizer. They have no nontrivial invertibles by the fusion rules \cite[Section 5.1]{DB}. The reverse braiding is again unitary. The cases $k=3,5$ give the two sets of fusion rules below.

\subsection{Recognizing the \texorpdfstring{$(3,5)$}{(3,5)} model at weight \texorpdfstring{$1/5$}{1/5}}\label{sec:fiborder}

A Fibonacci category has simple labels $\mathbf1,X$ with $X^2=\mathbf1+X$. The twist distinguishes the four braided possibilities \cite[Theorem 16 and Sections 5.1--5.2]{DB}. The two with $h_X\equiv\pm2/5\bmod\Z$ are unitary up to braided equivalence by the level-three example above. Write $\mathcal F_-,\mathcal F_+$ for the other two, with $h_X\equiv-1/5,1/5$ respectively. The ribbon structure on each is unique by the fusion rule.

Write $L(c,b)$ for the simple Virasoro highest weight module of charge $c$ and weight $b$. Put
\[
            Y=L(-22/5,0),\qquad U=L(-3/5,0).
\]
The category of $Y$ is $\mathcal F_-$. The category of $U$ is $\mathcal F_+\boxtimes\mathcal J$, with $\mathcal J$ generated by the order-two current $J$ of weight $3/4$. Write $Z$ for the simple $U$-module of weight $1/5$. Then $K=JZ$ has weight $-1/20$ \cite[Section 5.2]{DB}. The categorical dimension of $J$ is $-1$. Indeed the positive column is indexed by $K$ by \compref{lem:minprimary}{22}{Lemma~I.3.6}, and $J$ has monodromy $-1$ with $K$.

\begin{theorem}\label{thm:fibrecognize}
Let $V$ be strongly rational. Let $X$ be a simple module with $X^2=\mathbf1+X$ and $h_X=1/5$. Then $X_{1/5}$ is a line determining a graded copy of $U=L(-3/5,0)$ in $V$. Its commutant $A$ is strongly rational and either
\begin{equation}\label{eq:plusstep}
     V=U\otimes A\qquad\text{or}\qquad
     V=(U\otimes A)\oplus(J\otimes N),
\end{equation}
where $N$ is an order-two simple current of $A$ of twist $i$. The module $X$ is induced from $Z\otimes A$.

If $\mathcal D$ is the centralizer of $X$ in $\operatorname{Rep}(V)$, in the two cases respectively
\[
      \mathcal D\simeq\mathcal J\boxtimes\operatorname{Rep}(A),
           \qquad
      \operatorname{Rep}(A)\simeq\langle N\rangle\boxtimes\mathcal D .
\]
\end{theorem}

In \compref{thm:yanglee}{143}{Theorem~IV.5.10}\textup{(2)} a negative module supplied a relation at level two. Here the input has positive weight. We will obtain a relation at level three by examining the odd coefficients after the leading powers have been removed from the two products of $X$ with itself.

\begin{proof}
\emph{Step 1. The lowest space.}
Put $h=1/5$ and $P=X_h$. We use \compref{lem:pairchannels}{131}{Lemma~IV.5.1} with four labels $X$. The square is multiplicity free with distinct twists, so for a nonzero four-point column the sum of the intermediate weights in the two channels at each of $0,1,\infty$ is at most $2s+1$, with $s$ the sum of the four external weights. For four inputs from $P$ the six lower bounds $0,h$ at the three points can therefore increase in total by at most
\[
                          1+8h-3h=2
\]
over their sum $3h$. The lowest product $P\otimes P\to P$ is nonzero. Otherwise each of the three channels through $X$ would gain at least one, while the vacuum pairing makes some column nonzero.

Both this product and the nondegenerate vacuum pairing are symmetric. Indeed the exchange scalars on the two one-dimensional spaces of operators are those in the $(3,5)$ model by the braided classification. The leading powers in skew symmetry are the same since the weights agree. In that model the two leading maps are also nonzero by the preceding argument, and the lowest space is a line.

The weight-one term in the vacuum product gives an injection
\[
                            \bigwedge^2 P\longrightarrow V_1 .
\]
In fact for a tensor in the kernel used at $z,0$, the leading terms in both channels vanish by symmetry. The weight-one vacuum term also vanishes by the kernel condition. This raises the sum of the orders at zero by at least three, exceeding the allowance of two. Thus the whole column is zero for any two outside vectors from $P$. The vacuum contraction at one then pairs the tensor to zero against every pair, proving injectivity.

The transpose of this injection identifies the image of the zero modes of $V_1$ with $\mathfrak{so}(P)$. Indeed applying $v_1$ for $v\in V_1$ to the weight-one term gives the vacuum pairing with $v_0$ applied to the first input, by the commutator. The form on $V_1$ is nondegenerate and the zero modes preserve the vacuum pairing. They also preserve the symmetric product to $P$. If $\dim P\ge2$, complete a nonisotropic $x$ to an orthogonal basis. Simultaneously changing the signs of $x$ and one other basis vector is a rotation, hence fixes the square of $x$. The common fixed space of these rotations is zero. Thus $x^2=0$ on a dense set and polarization contradicts the nonzero product.

\emph{Step 2. The level-three relation.}
Take $0\ne x\in P$, put $T=L(-1)$ and normalize the vacuum product as in \compref{eq:ylb}{138}{(IV.5.16)},
\[
   \mathcal B(x,z)x=z^{-2h}\big(\vac+z^2B+\tfrac12 z^3TB+O(z^4)\big).
\]
Skew symmetry gives the coefficients at degrees one and three. The Virasoro commutator gives $L(1)B=0$ and $L(2)B=h\vac$. The vector $B$ is independent of $x$ by the normalization and $\dim P=1$. Normalize the other product by
\[
          \mathcal I(x,z)x=z^{-h}\sum_{n\ge0} w_n z^n,\qquad w_0=x.
\]
After removing the leading power, skew symmetry identifies the last series with its value at $-z$ multiplied by $e^{zT}$. Thus $w_1,w_3\in TX$.

For $r=1,3$ put $x$ at $1,z,0$ and take a functional of weight $h+r$ at infinity annihilating $T X_{h+r-1}$. As in \compref{eq:translatetest}{138}{(IV.5.17)}, each expansion first fuses two copies of $x$. In the vacuum channel the constant term gives only translates and the linear term vanishes. The $X$-channel gains at least one as well, since the output $w_0=x$ gives $w_r$ at the test weight. These gains total at least $3(2+1)=9$, exceeding the allowance $2+2r$ from Step~1. Thus every such column vanishes. Applying the outer operator to $B$ gives, up to a scalar, $e^T Y_X(B,-1)x$. The functional removes the exponential, so
\[
                 B_0x\in T X_h,\qquad B_{-2}x\in T X_{h+2}.
\]

Write $B_1x=\alpha x$. Applying $L(1)$ to the two translates gives
\[
    B_0x=(\alpha/h)Tx,\qquad
    B_{-2}x=a T B_{-1}x+b T^3x,\qquad
    a=\frac2{h+2},\quad b=-\frac{a\alpha}{2h(h+1)} .
\]
Indeed $L(1)$ is injective on translates by \compref{eq:lastlowering}{52}{(II.2.14)} since $2h\notin\Z$, and these expressions have images $2\alpha x$ and $4 B_{-1}x$. Applying $L(2)$ to the second identity gives
\[
             5\alpha/h=a(4\alpha+h+9\alpha/h)+b(18h+6),
                         \qquad \alpha=-2/15 .
\]
As in \compref{eq:ylward}{140}{(IV.5.21)}, $e=(h/\alpha) B$ is a Virasoro vector of charge $2h^2/\alpha=-3/5$. Indeed only $e_0x=Tx$ and $e_1x=h x$ enter that commutator. On the coefficient of $z^{2-2h}$ one obtains $e_0e=Te$, $e_1e=2e$, $e_2e=0$ and $e_3e=(h^2/\alpha)\vac$. The modes $E(n)=e_{n+1}$ commute with all $L(m)-E(m)$. The second identity becomes
\begin{equation}\label{eq:levelthree}
               E(-3)x=\tfrac{10}{11}T E(-2)x-\tfrac{25}{66}T^3x .
\end{equation}

\emph{Step 3. Simplicity.}
Take a nonzero $E$-primary $y$ of $E(0)$-weight $\beta$, homogeneous in a simple $V$-module. Thus $E(n)y=0$ for $n>0$ and $E(0)y=\beta y$. For any nonzero intertwining operator with first input label $X$, second the label of $y$ and simple output, write
\[
                \mathcal Y(x,z)y=z^u(y'+O(z)),\qquad y'\ne0 .
\]
Vanishing would persist under all modes on $y$ by locality, and then on $x$ by the iterate formula, contradicting simplicity of the inputs. The commutator from Step~2 shows that $y'$ is $E$-primary of weight $h+\beta+u$. For inputs $E(-2)x,E(-3)x$ the coefficients at $u-2,u-3$ are $(\beta-u)y'$ and $(u-2\beta)y'$. Indeed in \compref{eq:degiterate}{140}{(IV.5.22)} use the iterate on the right. For $E(-3)$ the two terms with negative powers are $-z^{-2}(E(-1)-\partial_z)$ and $-2z^{-3}\beta$ on the series. Thus \eqref{eq:levelthree} gives
\[
 u-2\beta=\tfrac{10}{11}(u-2)(\beta-u)-\tfrac{25}{66}u(u-1)(u-2),
 \qquad (5u+1)(5u^2-4u-12\beta)=0 .
\]

If the generated subalgebra were the universal vacuum module, take its singular vector of weight eight \cite[Theorem 4.2.1(iii)]{GKvac}. For $\beta=8$ the roots are $-4,-1/5,24/5$. The product into $X$ has integral powers, forcing $u=-4$. This gives an $E$-primary $y'$ of ordinary and $E(0)$-weight $21/5$. Now the roots are $-14/5,-1/5,18/5$. By the ordinary weights, the product of $x,y'$ into $V$ starts at exponent $18/5$ and that into $X$ at $-1/5$. Thus the intermediate weights are at least $8,21/5$ in this pairing. Take $x,x,y'$ at the finite points with a functional of weight $21/5$ nonzero on $y'$ at infinity. The vacuum term at one is nonzero. At zero and infinity we have the pair $x,y'$ and at one the pair $x,x$. Thus the sum of lower bounds minus twice the sum of the external weights in \compref{eq:NStotal}{131}{(IV.5.1)} is at least
\[
                1/5+2(8+21/5)-4(1/5+21/5)=7>1 .
\]
This contradiction proves simplicity as in Step~6 of \compref{thm:virnegative}{139}{Theorem~IV.5.9}.

\emph{Step 4. The commutant.}
For an $E$-primary in $V$ the exponent into $X$ is integral. For $\beta=0,3/4$ the quadratics above have integral roots $0,-1$, respectively. For $\beta=1/5,-1/20$ neither the quadratic nor the linear factor has an integral root. Thus only $U,J$ occur. Their pointed fusion subcategory is solvable. Thus the commutant $A$ is strongly rational by \cref{thm:solvcoset}. If $J$ occurs, the sign on its summands defines an involution with fixed algebra $U\otimes A$. By the fixed-point calculation of \compref{thm:index}{239}{Theorem~III.3.5} the odd part is a single order-two current $J\otimes N$. The integral grading gives $\theta_N=i$.

Since $(T-E(-1))x=0$, the multiplicity space of $Z$ in $X$ contains the vacuum module of $A$ by \compref{eq:vactrans}{55}{(I.7.1)}. The free module on $Z\otimes A$ is local since $Z$ centralizes $J$, and simple by free-module adjunction since $JZ\ne Z$. Hence it is $X$.

The centralizer assertion is immediate for the tensor product. Otherwise $N$ generates a nondegenerate pointed subcategory by its twist. Split it off by \cite[Theorem 3.13]{DGNO}. The local modules on $\mathcal J\boxtimes\langle N\rangle$ for the order-two extension have dimension one as a category by \cite[Corollary 3.32]{DMNO}. Thus the centralizer of $N$ in $\operatorname{Rep}(A)$ is identified with $\mathcal D$ by $D\mapsto\operatorname{Ind}(U\otimes D)$.
\end{proof}

\subsection{Products of Fibonacci categories}\label{sec:fibpower}

We now determine the effect of arbitrarily many factors of the two non-pseudo-unitary types. For $S\subseteq\{1,\ldots,p\}$ write $J_S$ for the simple current of $U^{\otimes p}$ equal to $J$ in the indicated positions and the vacuum elsewhere. Use symmetric difference as addition of subsets, so a subgroup is a binary linear code. The weight $|S|$ of a word is its cardinality. The code is even if all these weights are even.

\begin{theorem}\label{thm:fibpower}
Let $V$ be strongly rational with
\begin{equation}\label{eq:manyfib}
   \operatorname{Rep}(V)\simeq
    \mathcal F_-^{\boxtimes m}\boxtimes\mathcal F_+^{\boxtimes p}
                  \boxtimes\mathcal D
\end{equation}
where $m,p$ are nonnegative integers and $\mathcal D$ is pseudo-unitary. Then
\begin{equation}\label{eq:fibcode}
    V=Y^{\otimes m}\otimes W,\qquad
    W=\bigoplus_{S\in C} J_S\otimes N_S
        \ \supseteq\ U^{\otimes p}\otimes A .
\end{equation}
Here $A$ is strongly rational with pseudo-unitary module category, $C$ is an even code of length $p$, and $S\mapsto N_S$ is a homomorphism into the simple currents of $A$ with
\begin{equation}\label{eq:wordtwist}
                         \theta_{N_S}=i^{|S|}.
\end{equation}
Conversely each such choice of $m,p,A,C$ and the $N_S$ gives a strongly rational VOA with \eqref{eq:manyfib} for a pseudo-unitary complement $\mathcal D$, namely the centralizer of the displayed Fibonacci factors. Two choices give isomorphic VOAs exactly when $m,p$ agree and the remaining data agree up to a permutation of the $p$ positions and an isomorphism of $A$ carrying the indicated modules to one another.

Write $X_i$ for the label nontrivial only in Fibonacci position $i$. Its lowest space is a line, of weight $-1/5$ or $1/5$ according to the sign. Furthermore
\begin{equation}\label{eq:fibcount}
       h_{\min}(V)=-m/5-p/20,\qquad
       c_{\rm eff}(V)=2m/5+3p/5+c(A).
\end{equation}
With $d=\dim_{\mathbb F_2}C$ and the induced ribbon structures,
\begin{equation}\label{eq:fibstable}
    \mathcal D\boxtimes(\mathcal J^{\rm rev})^{\boxtimes d}
         \simeq\mathcal J^{\boxtimes(p-d)}\boxtimes\operatorname{Rep}(A).
\end{equation}
If $\mathcal D$ satisfies \eqref{eq:complementhyp}, so does $\operatorname{Rep}(A)$, with the same $\mathcal U$, and conversely. The weakly group-theoretical property of $\mathcal W$ is preserved in both directions. Under \eqref{eq:complementhyp}, the minimum in \eqref{eq:fibcount} occurs in a unique simple module and its lowest space is a line.
\end{theorem}

The proof has three parts. We first construct and analyze the extensions. We then use the description of their weight-two spaces to rule out larger lowest weights. Finally we recover the defining data from the VOA.

\begin{proof}[Proof of \cref{thm:fibpower}, construction and invariants]
\emph{The extension.}
First consider any simple extension $W$ of CFT type with the indicated conformal subalgebra, supported on the $J_S$ on the first side and with multiplicity space $A$ at $S=\varnothing$. Its support is a subgroup by \compref{eq:Winject}{239}{(III.3.3)}. Its characters act by automorphisms, with fixed algebra $U^{\otimes p}\otimes A$. By \compref{thm:index}{239}{Theorem~III.3.5} and its fixed-point proof each component is a single simple current and their products give the group law. This gives the homomorphism and the integral grading gives \eqref{eq:wordtwist}. Each extending current has trivial self-braiding by commutativity and nonvanishing of the product. Thus its categorical dimension is one by \cite[Corollary 2.8]{CKL}. Since $J$ has dimension $-1$ and $A$ has positive dimensions by \compref{prop:weakint}{128}{Proposition~II.5.7}, $C$ is even.

Conversely the conditions make the extending currents a pointed subcategory with trivial self-braidings by the same formula. It is Tannakian by the classification of braided pointed categories \cite[Proposition 2.41]{DGNO}. Its regular algebra gives the extension by \cite[Theorem 3.2]{HKL}. The algebra is simple as a module over itself. All nonempty words give positive integral weights since $|S|\ge2$ and $h_{\min}(A)=0$. Hence $W$ is of CFT type and strongly rational by \compref{prop:interregular}{238}{Proposition~III.3.4} and \cite[Theorem 4.10]{CMSY}. It is unique over the subalgebra. Indeed two multiplications differ by a symmetric scalar $2$-cocycle on $C$, hence by a coboundary. In the corresponding abelian extension by $\C^\times$ one can normalize lifts of a basis to have order two.

\emph{The category.}
The algebra is supported on $\mathcal J^{\boxtimes p}\boxtimes\operatorname{Rep}(A)$, so the $\mathcal F_+$ factors are unchanged by taking local modules, by the separation of isotypic components in the proof of \cref{thm:twocoset}. The simple label in position $j$ is induced from $Z$ there and the vacuum elsewhere. It has lowest space the original line at $1/5$. Indeed any other summand has at least one $J$ outside $j$, and replacing $Z$ by $K$ at $j$ can lower the weight by only $1/4$.

To compute the remaining category, remove the first position and restrict to the subcode with that entry zero. The resulting extension $W'$ with $p-1$ positions is strongly rational by the construction. If all words have first entry zero then $W=U\otimes W'$. Otherwise $W$ is an order-two extension of $U\otimes W'$ by $J\otimes N$, by the sign on the first position and \compref{thm:index}{239}{Theorem~III.3.5}. In this case $N$ has twist $i$ and dimension $-1$, hence generates $\mathcal J^{\rm rev}$ by the pointed classification. It belongs to the complement of all the Fibonacci factors of $W'$ since they have no nontrivial invertibles. By the local module calculation of \cref{thm:fibrecognize} we have removed this pointed factor. There are $d$ such removals and $p-d$ tensor products. This proves \eqref{eq:fibstable}, including pseudo-unitarity of $\mathcal D$ since the operation at each step adds or removes a pointed factor.

In either direction a pointed factor to be removed in \eqref{eq:complementhyp} lies in $\mathcal W$. Its centralizer there is weakly integral by the product decomposition. The assertion on weakly group-theoretical categories follows by \cite[Proposition 4.1]{ENO}. In this case $A$ is positive by \cref{lem:unitaryfactor}.

\emph{Lowest weights.}
The effective charge is unchanged by the extension by \compref{prop:interregular}{238}{Proposition~III.3.4}. This proves \eqref{eq:fibcount} from the two minimal models and \compref{prop:weakint}{128}{Proposition~II.5.7}. If $A$ is positive, the unique minimum before extending $U^{\otimes p}\otimes A$ occurs in $K^{\otimes p}\otimes A$, on a line. This module has trivial monodromy with every extending current since $C$ is even. Its orbit is free since $JK=Z$. It therefore induces a simple local module by adjunction. Any module attaining the minimum must have this summand upon restriction and the summand occurs just once in the induced module. Tensoring with $Y^{\otimes m}$ gives the last assertion.
\end{proof}

In the exhaustion argument we will use the diagonal extension from the proof of \cref{cor:coscandidates}\textup{(2)}. It removes a pair of mutually reverse ribbon factors, provided all nonunit pairs have strictly positive total lowest weight. Each remaining label restricts as the sum over the dual pairs, with that label unchanged.

\begin{proof}[Proof of \cref{thm:fibpower}, exhaustion]
Induct on $m+p$. The case of no factors is immediate. A negative $h_{X_i}$ gives a tensor factor $Y$ by \compref{thm:yanglee}{143}{Theorem~IV.5.10}\textup{(1)}, and we can apply induction to the remaining VOA. Hence assume that every minus position has $h_{X_i}\ge4/5$ and every plus position has $h_{X_i}\ge1/5$, using the twists.

\emph{A plus position of weight $1/5$.}
Apply \cref{thm:fibrecognize} at this position. The commutant has the other Fibonacci factors and a pseudo-unitary complement, by \eqref{eq:plusstep} and the centralizer assertion there. Indeed the other Fibonacci labels project trivially to any pointed direct factor by their fusion rule. For each such label its lowest weight in $V$ is at most its lowest weight in the commutant, by restriction in the tensor case or induction in the extension case. By the induction hypothesis applied to the commutant this excludes all minus positions and gives weight $1/5$ at every plus position.

Write the commutant as in \eqref{eq:fibcode} with $p-1$ positions. In the extension case of \eqref{eq:plusstep}, $N$ is invertible. Thus all its constituents on restriction to the $p-1$ copies of $U$ are products of $J$ and the vacuum. Indeed the local module description in the construction leaves the $\mathcal F_+$ factors unchanged, and the projection of $N$ there must be trivial. Consequently $V$ itself is supported on the $J_S$, with multiplicity space $A$ at the empty word since the extra part has first entry one. The first paragraph of the construction gives \eqref{eq:fibcode}.

\emph{Only minus positions.}
If $p=0$ and $m>0$, pair one minus position with the $\mathcal F_+$ in $U$ by the diagonal extension. Its nonunit pair has weight at least $4/5+1/5=1$. The resulting VOA has $m-1$ minus positions with complementary category $\mathcal J\boxtimes\mathcal D$. By induction all these minus factors split off as copies of $Y$. Their commutant has pseudo-unitary category and hence positive categorical dimensions by \compref{prop:weakint}{128}{Proposition~II.5.7}. But the surviving $J$ still has categorical dimension $-1$, a contradiction.

\emph{All plus positions have weight at least $6/5$, with $p>0$.}
Pair one of them, say $i$, with $Y$. Write $Y_-$ for the nonvacuum simple of $Y$. The diagonal extension is
\[
               H=(Y\otimes V)\oplus(Y_-\otimes X_i).
\]
It is of CFT type by the assumed bound. Let $e$ be the Virasoro vector of this $Y$. It satisfies
\begin{equation}\label{eq:ynull}
                    e_1e=2e,\qquad e_{-1}e=\tfrac3{10}T^2e .
\end{equation}
The second identity is the vacuum singular relation at level four, obtained by applying the positive Virasoro modes. By induction $H$ has \eqref{eq:fibcode} with $m,p-1$ positions and the same $\mathcal D$. For each remaining position $j$ its simple module restricts to
\[
                  (Y\otimes X_j)\oplus(Y_-\otimes X_i X_j).
\]
Its lowest space has weight $-1/5$ at a minus position and $1/5$ at a plus position. At that same position the first summand starts at least at $4/5$ or $6/5$, respectively. Hence the lowest space lies in the second summand. The $Y$-weight there is $-1/5$. Indeed the lowest space for the sum of the two energies uses lowest spaces on both sides.

If there is a minus position $j$, split off the corresponding $Y$ of $H$, with Virasoro vector $e_j$. Since $Y_1=0$, we have $e=\lambda e_j+a$ with $a$ in the other tensor factor. The action of $e_1$ on the lowest line just considered gives $\lambda=1$. Projecting the second identity of \eqref{eq:ynull} to bidegree $(2,2)$ gives $2e_j\otimes a=0$. Thus $e=e_j$, which is impossible. The operator $(e_j)_1$ has integral spectrum on the tensor product with the vacuum copy of $Y$, whereas $e_1$ has eigenvalue $-1/5$ on $Y_-\otimes X_i$. This leaves $m=0$. If also $p=1$ then $H$ has pseudo-unitary category, whereas $h_{\min}(H)=h_{\min}(V)-1/5<0$ by \compref{prop:interregular}{238}{Proposition~III.3.4}.

\emph{Two pairings in weight two.}
There remain $n=p-1\ge1$ plus positions in $H$. Let $e_j$ be their $U$-vectors and write $C$ for the code of $H$. Set
\[
 E_j(k)=(e_j)_{k+1},\qquad E=\sum_j e_j,\qquad
                  H_U=\sum_j E_j(0).
\]
We will use only the sum $t$ of the contributions from words of weight two. By \eqref{eq:fibcode},
\begin{equation}\label{eq:ygriess}
          e=-E+a+t,\qquad a\in A_2,\qquad
          t\in\bigoplus_{\substack{S\in C\\ |S|=2}}(J_S\otimes N_S)_2 .
\end{equation}
Indeed $U_1=0$, and words of weight at least four cannot contribute since $h_{\min}(A)=0$. In a pair of positions the two $J$-weights must both be $3/4$, leaving $A$-weight $1/2$. Thus all $E_j(k)$ with $k>0$ kill $t$. To find the coefficient of $e_j$, act on the lowest line at $j$. Only $(e_j)_1$ contributes there, with eigenvalue $1/5$, since pair terms change summands. As $e_1$ acts by $-1/5$, the coefficient is $-1$.

Normalize the invariant form at the vacuum and put $\nu=(e_j,e_j)=-3/10$. The three summands in \eqref{eq:ygriess} are orthogonal by their distinct $H_U$-weights $2,0,3/2$. Pairing the first relation of \eqref{eq:ynull} with $E$ gives
\[
      -2n\nu=2(e,E)=(e,H_U e)=2n\nu+\tfrac32(t,t),
             \qquad (t,t)=4n/5 .
\]
Here and below we use invariance and skew symmetry, since $L(1)e=0$ kills the translation terms in the pairing.

For the second relation use $b=\sum_{j<l}(e_j)_{-1}e_l$. The commuting actions give
\[
 b_3=\sum_{j<l}\sum_{k\in\Z}E_j(k)E_l(-k),\qquad
 b_3 E=(n-1)\nu E,\quad b_3 a=0,\quad b_3 t=\tfrac9{16}t .
\]
Indeed $k=\pm2$ exchanges the two vacuum descendants in a pair with coefficient $\nu$. On a word of weight two only $k=0$ and its own pair contribute, with coefficient $(3/4)^2$. Since $L(1)b=0$, we have $(T^2e,b)=0$. Pairing the second identity of \eqref{eq:ynull} with $b$ and using invariance gives
\[
             0=(e_{-1}e,b)=(e,b_3 e)=n(n-1)\nu^2+\tfrac9{16}(t,t)=\frac{9n(n+4)}{100} .
\]
For $n=1$ the contradiction is already in the first pairing, since $t=0$ then. We needed no positivity assumption on the form. This completes the induction.
\end{proof}

\begin{proof}[Proof of \cref{thm:fibpower}, isomorphisms]
In \eqref{eq:manyfib} the nonunit labels satisfying the Fibonacci rule with twists $e^{\pm2\pi i/5}$ are precisely the indicated single positions. In fact the rule forces all but one component to be trivial, and a pseudo-unitary category cannot contain either of these non-pseudo-unitary categories. Their lines determine the Virasoro vectors by \compref{thm:yanglee}{143}{Theorem~IV.5.10} and \cref{thm:fibrecognize}. In the construction these are the displayed copies. For a plus position, the vacuum product on the generating line has values in the vacuum summand of $U^{\otimes p}\otimes A$ by restriction and the fusion rules. On the other positions and $A$ the inputs are vacua, so the weight-two coefficient used in \cref{thm:fibrecognize} lies in that single copy of $U$.

Thus the simultaneous commutant recovers $A$ and restriction recovers $C$ and the modules $N_S$, up to the stated permutations and isomorphism. Conversely such an identification extends by uniqueness over the subalgebra. In particular the kernel of the resulting action of $\Aut(V)$ on the positions and $A$ is the character group of $C$, by Schur's lemma and nonvanishing of every product.
\end{proof}

\subsubsection{Which products occur without a complementary factor?}

A binary code is \emph{doubly even} if every word has weight divisible by four. Write $B^\perp$ for orthogonality with respect to the binary dot product. Put $\epsilon_p=0$ if $8\mid p$ and $\epsilon_p=4$ if $p\equiv4\bmod8$.

\begin{corollary}\label[corollary]{cor:fibpure}
The category $\mathcal F_-^{\boxtimes m}\boxtimes\mathcal F_+^{\boxtimes p}$ occurs as the braided module category of a strongly rational VOA if and only if $4\mid p$. Its possible central charges are exactly
\begin{equation}\label{eq:fibcharges}
                   -\frac{22m+3p}{5}+\epsilon_p+8k ,
                         \qquad k\in\Z_{\ge0}.
\end{equation}
At the least charge, the isomorphism classes correspond bijectively to permutation classes of doubly even codes $B$ of length $p$ containing the all-ones word, of dimension $p/2$ if $\epsilon_p=0$ and $p/2-1$ if $\epsilon_p=4$.
\end{corollary}

\begin{proof}
Take $\mathcal D$ trivial in \cref{thm:fibpower}. By \eqref{eq:fibstable} the simple modules of $A$ form an elementary abelian group $G$ of order $2^{2d-p}$. In particular $A$ is positive. The kernel $B$ of $C\to G$ is contained in $C^\perp$. Indeed the double braiding of $J_S$ with $J_R$ is $(-1)^{|S\cap R|}$, and the extending currents have trivial double braiding. The kernel has dimension at least $d-(2d-p)=p-d$ by the order of $G$. Since $\dim C^\perp=p-d$, this gives equality and the map onto $G$ is surjective. Thus
\begin{equation}\label{eq:fibquotient}
               B=C^\perp,\qquad G\simeq B^\perp/B,\qquad
                   \theta_{S+B}=i^{|S|}.
\end{equation}
Thus $B$ is doubly even by \eqref{eq:wordtwist} and contains the all-ones word because $C$ is even. In particular $4\mid p$.

Conversely any such doubly even $B$ is self-orthogonal by polarization. Set $C=B^\perp$, which is even. For any positive strongly rational $A$ with the pointed category \eqref{eq:fibquotient}, use the quotient map to form \eqref{eq:fibcode}. The remaining category is trivial by \eqref{eq:fibstable} and the orders. One such $A$ is the lattice VOA for the overlattice $L_B$ of $A_1^p$ obtained by adjoining the cosets in $B$. Indeed the nonzero $A_1$ coset has minimum squared norm $1/2$. A word $S$ has norm $|S|/2$ modulo $2\Z$, and the bilinear pairing modulo $\Z$ is $|S\cap R|/2$ on words $S,R$. Thus $L_B$ is even, its dual corresponds to $B^\perp$ and its discriminant form gives exactly \eqref{eq:fibquotient} by the lattice module and fusion rules \cite[Theorems 3.1 and 4.1]{DMShift}, \cite[Example 2.4]{MR}.

All the twists in \eqref{eq:fibquotient} are signs. Thus the category of $V_{L_B}$ also realizes the ribbon reverse of the category of $A$, by the pointed classification and positivity of dimensions. Their diagonal extension is strongly rational holomorphic, so $c(A)+p\in8\Z$. Indeed inversion acts by $1$ on its single character and the cube of translation must act trivially. As $c(A)\ge0$ and $4\mid p$, this gives the necessity in \eqref{eq:fibcharges}.

If $c(A)=0$ then $A=\C\vac$ by \compref{cor:thermal}{13}{Corollary~I.2.5} and $B=B^\perp$. If $c(A)=4$ then $A\simeq V_{D_4}$. To see this, multiply the characters by $\eta^4$, where $\eta(\tau)=q^{1/24}\prod_{n\ge1}(1-q^n)$. These are holomorphic forms of weight two for $\Gamma(2)$. Indeed the translation on the resulting column is given by the twists, so its square acts trivially, and the conjugates of the squared translation together with $-I$ generate $\Gamma(2)$. Holomorphy at every cusp follows by modularity and nonnegativity of the weights. Subtract the corresponding vacuum form for $V_{D_4}$ from the vacuum form for $A$. The difference is $O(q)$, of order at least two in the cusp parameter $q^{1/2}$. The valence bound is $2\cdot6/12=1$, so the difference vanishes.

Consequently $\dim A_1=28$. By \cite[Theorems 1--3]{DMRank} the reductive Lie algebra $A_1$ has rank at most four, hence exactly four since a reductive algebra of rank at most three has dimension at most $21$. Thus $A$ is a lattice VOA of rank four. There are $24$ roots, forcing $D_4$ by the simply laced list. It has no proper even overlattice since all three nonzero discriminant classes have minimum squared norm one.

In this case $B^\perp/B$ has dimension two. Conversely, for any $B$ in the statement with $\epsilon_p=4$ this plane has twist $-1$ on every nonzero class. Indeed
\[
  |B|\sum_{S+B\in B^\perp/B} i^{|S|}
     =\sum_{S\in B^\perp}i^{|S|}
     =\frac1{|B|}\sum_{R\in B}(1+i)^{p-|R|}(1-i)^{|R|}
     =(1+i)^p .
\]
The sum on the plane is therefore $-2$. This is exactly the form of $D_4$, and its six isometries all lift by the diagram automorphisms of $D_4$. Thus in both cases \cref{thm:fibpower} gives precisely the asserted classification.

For existence at the least charge use direct sums of the length-eight code of affine linear functions on $\mathbb F_2^3$ and, when $\epsilon_p=4$, one copy of the length-four repetition code. The first code is doubly even of dimension four, the second of dimension one. Tensor with $V_{E_8}^{\otimes k}$ for every other charge.
\end{proof}

\subsubsection{A bound inside a larger category}

The same operations give a sharp bound on individual labels even when the indicated product is only a subcategory. In the following result one may in particular use a unitary or a weakly group-theoretical $\mathcal E$.

\begin{theorem}\label{thm:fibminimum}
Let $V$ be strongly rational and suppose $\operatorname{Rep}(V)$ contains a fusion subcategory braided equivalent to
\[
      \mathcal F_-^{\boxtimes r}\boxtimes
      \mathcal F_+^{\boxtimes s}\boxtimes\mathcal E
\]
with unitarizable four-point monodromy on all quadruples from $\mathcal E$. Here the two continuation matrices around $0$ and $1$ must preserve a common positive definite Hermitian form on each channel space. Assume $h_{X_j}\ge0$ at each minus position. Let $M$ be a simple object of this subcategory with the nonunit label at every displayed Fibonacci position and any simple label in $\mathcal E$. Then
\begin{equation}\label{eq:fibpoint}
                            h_M\ge (r-s)/20 .
\end{equation}
Equality is impossible if $r>0$. For $r=0$ there is equality precisely when $V$ has a conformal extension presentation
\[
     V=\bigoplus_{S\in C} J_S\otimes N_S\ \supseteq\ U^{\otimes s}\otimes A
\]
with the following properties. The VOA $A$ is strongly rational, $C$ is an even code of length $s$ and $S\mapsto N_S$ is a homomorphism into the simple currents of $A$. Integral grading then gives \eqref{eq:wordtwist}. The displayed plus labels are induced from the individual copies of $Z$, and $M$ is induced from $K^{\otimes s}\otimes A$. We require no pseudo-unitarity of $\operatorname{Rep}(A)$.

At equality $M$ is self-dual with a one-dimensional lowest space, its $\mathcal E$-label is invertible, and $h_{X_j}=1/5$ at every displayed plus position.
\end{theorem}

By \compref{thm:yanglee}{143}{Theorem~IV.5.10} the sign assumption can always be arranged by splitting off the negative positions first and subtracting $1/5$ for each such position in the formula for $h_M$. Unused positions can be left out of the subcategory.

\begin{proof}
Induct on $r+s$, starting with \compref{thm:unitary}{129}{Theorem~II.5.8}. The Fibonacci factors are nondegenerate and split off by \cite[Theorem 3.13]{DGNO}. We use two observations about the induction.

First, in a product with a pointed factor, adjoining that factor to $\mathcal E$ or projecting $\mathcal E$ away from it preserves the monodromy hypothesis. For projection take the full fusion subcategory on the projected labels. A quadruple there with a vacuum channel lifts to one with total pointed label trivial. Indeed lift its entries arbitrarily. Their product contains the resulting pointed label alone, which therefore belongs to $\mathcal E$ and can be cancelled on one entry. The pointed contribution is a one-dimensional system of phases. Removing it from the monodromy does not change invariance of the Hermitian form.

Second, when we pair a position $i$ of weight at least $4/5$ for a minus or $6/5$ for a plus with the reverse factor in $U$ or $Y$, respectively, no other minus position acquires negative weight. Otherwise the new VOA splits off $Y$ there by \compref{thm:yanglee}{143}{Theorem~IV.5.10}. As in the exhaustion argument for \cref{thm:fibpower}, the lowest line at this position comes from the nonunit pair in the diagonal extension. Write the embedded Virasoro vector of $U$ or $Y$ as $\lambda e_j+a$ in the splitting. For $U$ its eigenvalue $1/5$ forces $\lambda=-1$, incompatible with $\lambda^2=\lambda$ from the Virasoro relation. For $Y$ the eigenvalue $-1/5$ forces $\lambda=1$, and \eqref{eq:ynull} again gives the contradiction.

If $s=0$ and $r>0$, pair one minus position with $U$. Denote by $M'$ the label with that position removed. Induce $J\otimes M'$ to the diagonal extension. Its restriction contains $K\otimes M$, so
\[
            h_M\ \ge\ 1/20+h_{\operatorname{Ind}(J\otimes M')}
                  \ \ge\ 1/20+(r-1)/20 .
\]
Use $\mathcal J\boxtimes\mathcal E$ in the induction. The bound is strict by induction if $r>1$, and by \compref{thm:unitary}{129}{Theorem~II.5.8} if $r=1$, since the $J$ component is nontrivial.

If $s>0$, choose a plus position. For weight at least $6/5$ pair it with $Y$. The label obtained by removing this position induces to a module containing $Y_-\otimes M$. Thus $h_M\ge1/5+(r-s+1)/20$, again strict.

In the remaining case use \cref{thm:fibrecognize}. The other minus positions still have nonnegative weight in the commutant by the restriction inequality in the proof of \cref{thm:fibpower}. In the tensor product of \eqref{eq:plusstep}, $M$ has first component $Z$ or $K$. In the extension case it restricts to
\[
                       Z\otimes M'\ \oplus\ K\otimes NM' ,
\]
by the description of the centralizer there. In either case apply induction to the other component, projecting away $\mathcal J$ in the tensor case and adjoining $\langle N\rangle$ in the extension case. The two possible contributions to the weight are bounded below by
\[
                        1/5+(r-s+1)/20,\qquad
                       -1/20+(r-s+1)/20 .
\]
This proves the bound.

Equality requires the $K$ term and equality at the next step. Thus $r=0$, since otherwise the induction reaches the strict bound for $s=0$. Iterating gives a strongly rational commutant $A$ and a summand $K^{\otimes s}\otimes A$ of $M$. As in the exhaustion argument for \cref{thm:fibpower}, the successive extensions are supported on products of $J$ and the vacuum, with neutral term $U^{\otimes s}\otimes A$. The fixed-point argument gives the code and simple currents without any assumption on the dimensions of $A$-modules. Locality with $K^{\otimes s}\otimes A$ forces the code to be even since the monodromy is $(-1)^{|S|}$. The orbit is free, so adjunction gives the claimed induction. Its square is the induction of $Z^{\otimes s}Z^{\otimes s}\otimes A$ since $K^2=Z^2$ in the fusion ring. Induction is tensor on these local objects, so this is also the square of the product of the displayed plus labels. Comparing the component with all Fibonacci positions trivial shows that the $\mathcal E$-label squares to the unit.

Conversely the induced module has a unique lowest line of weight $-s/20$. Every nonempty word replaces some $K$ by $Z$ and tensors with a simple current of nonnegative weight by \compref{thm:unitary}{129}{Theorem~II.5.8} for the pointed subcategory. The same observation for the single plus labels gives $h_{X_j}=1/5$ as in the construction. Self-duality follows from induction or the vacuum summand of the square.
\end{proof}

\subsection{One Fibonacci factor}\label{sec:fibclass}

For the classification algorithm we also need the two pseudo-unitary possibilities. Here the nontrivial label has twist of order five with exponent $2/5$ or $3/5$.

\begin{corollary}\label[corollary]{thm:fibsplit}
Let $V$ be strongly rational with $\operatorname{Rep}(V)\simeq\mathcal F\boxtimes\mathcal D$, where $\mathcal F$ is Fibonacci and $\mathcal D$ satisfies \eqref{eq:complementhyp}. Then exactly one of the following holds.
\begin{enumerate}
\item $V$ is positive. It is the coset of $L_1(\mathfrak g_2)$ or $L_1(\mathfrak f_4)$ in a positive strongly rational VOA $H$ with $\operatorname{Rep}(H)\simeq\mathcal D$.
\item $V=L(-22/5,0)\otimes A$ for a positive strongly rational VOA $A$ with $\operatorname{Rep}(A)\simeq\mathcal D$.
\item $V=L(-3/5,0)\otimes A$ for a positive strongly rational VOA $A$ with $\mathcal D\simeq\mathcal J\boxtimes\operatorname{Rep}(A)$.
\end{enumerate}
The category of $H$ or $A$ has the form \eqref{eq:complementhyp} with the same $\mathcal U$ and with the weakly group-theoretical property of $\mathcal W$ preserved in both directions.
\end{corollary}

\begin{proof}
For $\mathcal F_-,\mathcal F_+$ use \cref{thm:fibpower}, since the only even code of length at most one is zero. Otherwise $\mathcal F$ is unitary up to braided equivalence. Thus $V$ is positive by \cref{lem:unitaryfactor}. Its Fibonacci factor has ribbon reverse realized by one of the two indicated affine VOAs, of respective nontrivial lowest weights $2/5,3/5$ and charges $14/5,26/5$ \cite[Section 5.2]{DB}. Form the diagonal extension as in the proof of \cref{cor:coscandidates}\textup{(2)}. It has category $\mathcal D$, so is positive by \cref{lem:unitaryfactor}. The multiplicity space of the affine vacuum is precisely $V$. This proves \textup{(1)}. The three cases have different minimum weights.
\end{proof}

\subsection{A factor with the fusion rules of the even labels at level five}\label{sec:seventhproduct}

We next replace the Fibonacci category by a braided category with the fusion rules \compref{eq:seventhfusion}{144}{(IV.5.26)}, namely
\[
               M^2=1+X,\qquad MX=M+X,\qquad X^2=1+M+X .
\]
We will again obtain effective classification with no restriction on the rank of the weakly group-theoretical factor. There is a new possibility for the minimum weight. The algebra that occurs in this case is the even subalgebra of the simple Neveu--Schwarz vacuum superalgebra of charge $-11/14$. We first recognize it inside a VOA from a small number of modules.

\begin{proposition}\label[proposition]{prop:NSrecognition}
Let $V$ be strongly rational. Suppose $M,X$ are distinct nonvacuum simple $V$-modules satisfying \compref{eq:seventhfusion}{144}{(IV.5.26)} and $J$ is a simple current of order two centralizing them, with categorical dimension one and twist $-1$. Write $Y=JX$ and suppose
\begin{equation}\label{eq:NSweights}
        r=h_Y=h_{\min}(V)=-1/14,\qquad h=h_M=2/7,\qquad k=h_X=3/7 .
\end{equation}
Then $\dim Y_r=1$. The superalgebra $V\oplus J$ contains a graded copy of the simple Neveu--Schwarz vacuum superalgebra of charge $-11/14$. Write $B\subset V$ for its even part. The only simple $B$-modules occurring in $V$ are the vacuum and possibly a simple current of order two and lowest weight $3/2$.
\end{proposition}

\begin{proof}
We construct a vector $g\in J_{3/2}$ and determine its action in the first two levels of $Y$ and $X$. This will give both the Neveu--Schwarz relations and a relation on the lowest line of $Y$. We then use the latter relation to prove simplicity.

\emph{Step 1. The lowest coefficients in three four-point functions.}
We use the four-point column \compref{eq:modulefour}{16}{(I.3.8)} with two pairs of self-dual labels $R,R,S,S$, placing the inputs at $1,z,0$ and the output functional at infinity. The channel counts are as follows. The second column gives the channels for the pairing $RR,SS$ and the last column gives them for either other pairing.
\[
\begin{array}{c|c|c}
 (R,S)& RR,SS & RS,RS\\ \hline
 (Y,Y) & V,M,X & V,M,X\\
 (Y,M) & V,X & JM,Y\\
 (Y,X) & V,M,X & J,JM,Y
\end{array}
\]
All multiplicities are one and the twists within each entry are distinct. The proof of \compref{lem:pairchannels}{131}{Lemma~IV.5.1} applies with $0$ and $1$ interchanged. Here it is the loop at $1$ that isolates the vacuum, and the loop at $0$ has simple spectrum. The vacuum contraction and its dual have nonzero entries on every eigenline there. This proves irreducibility in the given order of the labels, without moving the functional at infinity. In \compref{eq:NStotal}{131}{(IV.5.1)} write $d$ for the number of channels, $s$ for the sum of input weights and $b$ for the sum of lower bounds on the $3d$ intermediate weights. We use the inequality $b-ds\le\binom d2$ also when some of these bounds can be increased at the chosen inputs.

When reading a leading coefficient we can use either pair of inputs. For vectors killed by $L(1)$ the three-point contractions under permutation agree up to fixed nonzero factors by skew symmetry and contragredience. More explicitly one pairs the coefficient for one pair with that for the other, using the contragredient identification on the intermediate module. The change of local coordinate can add descendants of lower coefficients, which do not contribute when those lower coefficients vanish.

In the first row at the four lowest weights we have $3(h+k)-12r=3$. This exhausts the allowance $\binom32$. Thus $\delta_Y=12r+\binom32-3(h+k)=0$ and $\dim Y_r=1$ by \compref{cor:vacuumcutoff}{132}{Corollary~IV.5.3}. Fix $0\ne x\in Y_r$. In the $X$-channel the coefficient of weight $k$ of the product of $x,x$ is a vector $w$ with $(w,w)_X\ne0$, since the corresponding four-point coefficient is nonzero. As in \compref{eq:ylb}{138}{(IV.5.16)}, normalize the vacuum product to $z^{-2r}\sum b_j z^j$ with $b_0=\vac$. Then $b_1=0$ and $b_3=\tfrac12 T b_2$ for $T=L(-1)$. We reserve $B$ for the even subalgebra.

In the second row take lowest inputs with nonzero vacuum contraction. Then
\[
             k+2(h_{JM}+r)-4(h+r)\le1 .
\]
Since $h_{JM}\equiv h+1/2\bmod\Z$ and $h_{JM}\ge r$, we get $h_{JM}=11/14$.

In the third row, $h_J$ could a priori be $1/2$. But the product of $x,w$ has zero component in $J_{1/2}$. Indeed take three copies of $x$ and a dual vector of weight $1/2$ in $J'$. There is just one channel, through $X$ in all three expansions. A nonzero function would give $3k\le3r+1/2$ by \compref{lem:wr4}{19}{Lemma~I.3.3}, which is false. The leading term in the $x,x$ expansion gives the required vanishing.

Use $x,x,w,w$ in the third row. We may use $3/2$ as lower bound on both $J$-channels, and
\[
          h+k+2(3/2+h_{JM}+r)-6(k+r)=3 .
\]
The vacuum contraction is nonzero. Thus the product of $x,w$ gives a vector $g\in J_{3/2}$ with nonzero self-pairing. It is primary by the vanishing at $1/2$ and the Virasoro commutator. We may replace one $w$ by any vector in $X'_k$ annihilating $w$. Both improved bounds still hold since in each mixed pairing one pair is $x,w$. Now the vacuum coefficient is zero, raising the bound in the equality above by at least one. Thus the entire vector of functions is zero. Read the leading $J$-coefficient with $x,w$ fused first. The weight-$k$ coefficient of the product of $g,x$ is killed by every functional annihilating $w$, but not by the original functional. It is therefore a nonzero multiple of $w$. The product of $g,w$ likewise has a nonzero multiple of $x$ in weight $r$.

\emph{Step 2. The coefficients one level higher.}
For $Y$ at level one use the test in Step~2 of \cref{thm:fibrecognize}. The three vacuum channels alone gain at least six, while the allowance is only $\delta_Y+3=3$ in \compref{eq:translatetest}{138}{(IV.5.17)}. Thus the weight-$(r+1)$ coefficients from $x,x,x$ lie in $\C Tx$. In the vacuum channel this gives $(b_2)_0x\in\C Tx$. In the $X$-channel it puts the weight-$(r+1)$ coefficient of the product of $x,w$ into $Y$ on the same line.

If $(b_2)_0x=\lambda Tx$, then $(b_2)_0w=\lambda Tw$. Indeed $(b_2)_0-\lambda T$ commutes with the intertwining field on $x$ and kills its second input $x$. Now put a vector of $X'_{k+1}$ killed by $L(1)$ at infinity with $x,x,w$ at the finite points. In the $x,x$ channel the vacuum order improves by four. Indeed $b_0,b_1$ give zero, the contribution from $b_2$ vanishes by $(b_2)_0w\in\C Tw$, and $b_3=\tfrac12Tb_2$ gives the same vanishing since $(Tb_2)_1=-(b_2)_0$. Here one may put the $x,x$ pair at $z,0$ and use the opposite action at $1$. The exponential of $T$ transfers to the functional at infinity. The bounds in the other two pairings still use weight $3/2$ for $J$. Raising one input weight by one increases $ds$ by only three, while $b$ increases by at least four. Thus the whole vector vanishes. The $J$ coefficient in the product of $x,w$ now puts the weight-$(k+1)$ coefficient of the product of $g,x$ in $T X_k$. It belongs to $\C Tw$. Indeed $L(1)$ takes it to a multiple of the preceding coefficient, which is proportional to $w$, and $L(1)T=2k$ on $X_k$ with $k\ne0$.

Finally take any functional in $Y'_{r+1}\cap\ker L(1)$ at infinity and use $g,x,x$. There is just one channel, through $X$. The bound $k$ improves by one in both pairings with $g,x$ because their leading vector is proportional to $w$, and $w,x$ give only translates at weight $r+1$. Since
\[
                    3k+2>3/2+3r+1 ,
\]
the function is zero by \compref{lem:wr4}{19}{Lemma~I.3.3}. Taking the $x,x$ coefficient at weight $k$ shows that the weight-$(r+1)$ coefficient of the product of $g,w$ belongs to $\C Tx$.

\emph{Step 3. The supercurrent and the lowest vector.}
By \cite[Theorems 1.2 and 3.9]{CKL} we have a vertex operator superalgebra $V\oplus J$. The modules $V,M,X$ and their products with $J$ centralize $J$. Their inductions are untwisted modules. We also use the following consequence of \cite[Theorems 3.65 and 3.68 and the discussion following (4.13)]{CKM}. Every intertwining operator for these labels lifts to an intertwining operator on the induced modules. Indeed put the chosen labels in even parity and apply the tensor induction functor to the corresponding morphism. The restriction to the chosen inputs is the original morphism, by the unit of induction. Choosing the parity on the output accordingly gives an even operator. This applies separately to each triple. In particular we may regard $x$ as even in $Y\oplus X$ in every use of the iterate formula below.

Use the action on the induced module $Y\oplus X$. It is nonzero from either summand to the other on the $J$ factor by associativity with the product $J\boxtimes J\to V$. Thus $g_0x$ is a nonzero multiple of $w$ and $g_1w$ is a nonzero multiple of $x$. By Step~2, $g_0w$ is a multiple of $Tx$, necessarily nonzero by $[L(1),g_0]=g_1$. Rescale $g$ so that $g_0^2x=Tx$, and then put $w=g_0x$. Write
\[
           e=\tfrac12g_0g,\qquad E(n)=e_{n+1},\qquad
           G_s=g_{s+1/2}\quad(s\in\tfrac12+\Z).
\]
Odd skew symmetry gives $g_1g=0$ since $g_2g$ is a multiple of the vacuum. Thus $L(1)e=0$. The supercommutator gives $e_0x=g_0^2x=Tx$ and hence $e_1x=rx$ by applying $L(1)$. All higher modes of $e$ kill $x$.

It follows that $L(n)-E(n)$ kills $x,w,g,e$ for $n\ge-1$. Indeed these operators commute with the intertwining fields with input $x$ by the commutator formula, so they kill the coefficients giving $w$ and then $g$. The same applies to the field of $g$ and gives the assertion for $e$. In particular $E(-1)e=Te$, $E(0)e=2e$ and $E(1)e=0$. Consequently $e$ is a Virasoro vector, $g$ is primary of weight $3/2$ for $e$ and
\[
          E(2)e=L(2)e=\tfrac34g_2g=\tfrac{c_*}2\vac .
\]
The mode relations are those of the Neveu--Schwarz algebra, in particular
\[
           \{G_s,G_t\}=2E(s+t)+\tfrac{c_*}3(s^2-1/4)\delta_{s+t,0}.
\]
The vector $x$ is a Neveu--Schwarz highest weight vector since $G_sx=0$ for $s>0$ by the weights in $X$. By Step~2, $G_{-3/2}x$ is proportional to $Tw$. Applying $E(1)$ gives $2w$ on $G_{-3/2}x$ and $2kw$ on $Tw$, so the proportionality factor is $1/k$. Since $G_{3/2}Tw=2G_{1/2}w=4rx$, applying $G_{3/2}$ gives
\begin{equation}\label{eq:NSrelation}
            G_{-3/2}x=\tfrac73 T G_{-1/2}x,\qquad
            2r+2c_*/3=\tfrac{28}3 r,\qquad c_*=-11/14 .
\end{equation}

\emph{Step 4. Simplicity.}
Suppose $y$ is homogeneous for $L(0)$ and is a nonzero Neveu--Schwarz highest weight vector of $E(0)$-weight $\beta$ in a chosen summand of an induced module. Use an even lifted operator $\mathcal Y$ as in Step~3, nonzero on the chosen labels. Put
\[
          f(z)=\mathcal Y(x,z)y,\qquad p(z)=\mathcal Y(w,z)y,\qquad
          f(z)=z^\alpha(f_\alpha+O(z)),\quad f_\alpha\ne0 .
\]
The nonvanishing argument of Step~3 of \compref{thm:virnegative}{139}{Theorem~IV.5.9} applies to the restriction to the original labels. Write $Q$ for the output label of $f$. Replacing $x$ by $w$ raises the input weight by $1/2$ and changes the output label to $JQ$. Since $Q$ centralizes $J$, we have $h_{JQ}-h_Q\equiv 1/2\bmod\Z$. Hence the powers of $p$ lie in $\alpha+\Z$. We have
\begin{align}
  G_{1/2} f&=z p,\qquad G_{1/2}p=(z\partial_z+2r)f,\label{eq:NScomm}\\
  \big(\tfrac73 z\partial_z+1\big)p
     &=\sum_{i\ge0}z^iG_{-1/2-i}f .\label{eq:NSiter}
\end{align}
The first line follows from the supercommutator with $g_1$, since $g_0x=w$, $g_0w=Tx$ and $g_1w=2rx$. For the second take the iterate with $g_{-1}x$ in \eqref{eq:NSrelation}. The part acting to the left is $\sum_{i\ge0} z^iG_{-3/2-i}f$. The other part is $z^{-1}\mathcal Y(x,z)G_{-1/2}y=z^{-1}(G_{-1/2} f-p)$, since positive modes kill $y$. Multiplication by $z$ gives \eqref{eq:NSiter}.

By \eqref{eq:NScomm} the order of $p$ is at least $\alpha-1$, with order $+\infty$ allowed for the zero series. If it is $\alpha-1$, then \eqref{eq:NSiter} gives $\alpha=4/7$. Otherwise the order is at least $\alpha$. In this case $f_\alpha$ is a Neveu--Schwarz highest weight vector with $E(0)$-eigenvalue $\beta+r+\alpha$. Indeed for $s>0$ the commutator gives $G_s f=z^{s+1/2}p$, and the Virasoro commutator is as in \compref{eq:ylward}{140}{(IV.5.21)}. Apply $G_{1/2}$ to the coefficient at $\alpha$ of \eqref{eq:NSiter} and use \eqref{eq:NScomm}. This gives
\begin{equation}\label{eq:NSindicial}
       (7\alpha/3+1)(\alpha+2r)=2(\beta+r+\alpha),
       \qquad 7\alpha^2-4\alpha-6\beta=0 .
\end{equation}
This also covers a zero coefficient of $p$ at $\alpha$.

If the subalgebra generated by $g$ were the universal vacuum module, it would contain a highest weight vector of weight six in $V$ by \cite[Theorem 5.2.1(ii)]{GKvac} with Neveu--Schwarz parameters $(7,3)$. Starting there, apply the leading coefficient of $x$ twice, first with output $Y$, then with output $M$. The ordinary weight and the $E(0)$-weight agree at each step. The following table gives the choices. The last column gives the allowed exponents in the order of the output labels. It includes the exceptional exponent $4/7$ only where the ordinary weights permit it.
\[
\begin{array}{c|c|c|c|c}
 \text{second input}&\beta&\text{roots of \eqref{eq:NSindicial}}
         &\text{output}&\alpha\\ \hline
 V&6&-2,\ 18/7&Y&-2\\
 Y&55/14&-11/7,\ 15/7&M&-11/7\\
 M&16/7&-8/7,\ 12/7&Y,\ JM&12/7,\ 4/7
\end{array}
\]
For instance the first exponent must be integral in the first row, and must be $h-2r$ modulo $\Z$ in the second. Thus the first two steps give a nonzero vector $y\in M$ of weight $16/7$. In both rows the exceptional value $4/7$ is excluded, so the leading vector is again highest weight. For the last row the sum of the two input weights is $r+16/7=31/14$. The output labels $Y,JM$ thus require $\alpha\equiv5/7,4/7\bmod\Z$, respectively. The former selects $12/7$ from the two roots. The latter excludes both roots and selects the exceptional value $4/7$. The two products of $x,y$ therefore start at weights $55/14,39/14$, respectively.

Use $x,x,y$ at $1,z,0$ and at infinity a functional of weight $16/7$ nonzero on $y$. The vacuum term at one makes this vector nonzero. At zero the pair at $z,0$ fuses, and at infinity the pair at $1,0$ fuses by the reversed product in \compref{eq:modulefour}{16}{(I.3.8)}. Both fuse $x,y$, so the improved bounds apply twice. The second row of Step~1 now gives
\[
              k+2(55/14+39/14)-4(r+16/7)\le1 ,
\]
where the left-hand side is five. This excludes the universal vacuum module. Its unique nonzero proper submodule is irreducible by \cite[Theorem 5.2.1(ii)]{GKvac}, proving simplicity.

\emph{Step 5. The Virasoro algebra in the even part.}
We give the calculation also for the abstract simple vacuum superalgebra $\mathcal S$ at this charge. Its even part $B$ is simple. Indeed \compref{eq:singlemode}{36}{(I.5.2)} holds unchanged for a vertex superalgebra, since the sign in Jacobi multiplies the reverse product, which vanishes by the choice of truncation index. For any nonzero even $v$ the single modes on $v$ therefore span $\mathcal S$ by simplicity. Taking the even part gives $B$ using only modes from $B$.

Write $q=e^{-t}$. By \cite[Theorem 5.2.1(ii)]{GKvac} the graded dimension of $\mathcal S$ is
\[
       \prod_{j\ge1}\frac{1+q^{j-1/2}}{1-q^j}
          \sum_{n\in\Z}\left(q^{(21n^2+4n)/2}
                        -q^{(21n^2+10n+1)/2}\right).
\]
Indeed the universal vacuum module contributes the product times $1-q^{1/2}$, and one subtracts the character of the weight-six singular submodule for $(7,3)$. The $n=0$ terms give $1-q^{1/2}$. On completing the squares the offsets in the two exponents are both $-2/21$. Thus in Poisson summation the two constant Fourier terms cancel, and the sum is $O(t^{-1/2}\exp(-2\pi^2/(21t)))$ at $0^+$. The product has logarithm $\pi^2/(4t)+O(|\log t|)$ by the eta transformation. Hence the growth in \cref{thm:smallcoset} for $B$ with trivial subalgebra is at most $3/2-12/21=13/14$. In particular $B$ is strongly rational and contains the simple Virasoro minimal model $U$ with parameters $12,7$ and conformal vector $e$. We write the larger parameter first here to keep the label convention below.

Recall the indexing of \compref{thm:virnegative}{139}{Theorem~IV.5.9}. For coprime $p,q\ge2$ set
\[
 c_{p,q}=1-\frac{6(p-q)^2}{pq},\qquad b_{i,s}=\frac{(ip-sq)^2-(p-q)^2}{4pq},
 \qquad U_{i,s}=L(c_{p,q},b_{i,s}).
\]
The range is $1\le i<q$, $1\le s<p$, with $(i,s)\sim(q-i,p-s)$. For $(p,q)=(12,7)$ write $D_s=U_{1,s}$. The only integral lowest weights in the Kac table are $0,4$, on $D_1,D_7$. The product above gives $\dim B_4=3$, while the Virasoro vacuum module contributes two states in weight four. Thus
\begin{equation}\label{eq:NSbranches}
                       B=D_1\oplus D_7 .
\end{equation}
In particular $B$ is generated by its conformal vector and one primary of weight four.

\emph{Step 6. The summands in $V$.}
We use \eqref{eq:NSindicial} a second time. For the opposite action on the induced module $Y\oplus X$, the exponent $\alpha$ is an integer. This will force every $E(0)$-weight in $V\oplus J$ to be a half-integer.

Indeed, $U$ is regular, so $E(0)$ acts semisimply on the weak $U$-module $V\oplus J$ and commutes with $L(0)$. If the assertion fails, take a simultaneous eigenvector $y$ of least ordinary weight among those with $E(0)$-weight $\beta\notin\tfrac12\Z$. All positive Neveu--Schwarz modes kill $y$. They lower both weights by the same element of $\tfrac12\Z$. Thus $y$ is a highest weight vector for the Neveu--Schwarz algebra and hence also for the Virasoro algebra of $U$. It follows that $\beta=b_{i,s}$ for some entry in the $(12,7)$ Kac table.

Take $x$ even in $Y\oplus X$. Then
\[
                  \mathcal Y(x,z)y=e^{zT}Y_{Y\oplus X}(y,-z)x
\]
is nonzero by the nonvanishing argument of Step~4 on the two original labels. Here $y$ lies in one of $V,J$ by the ordinary grading, and the $J$ action is nonzero by Step~3. All powers are integral since the induced module is untwisted. This excludes the extra exponent $4/7$, so \eqref{eq:NSindicial} gives
\[
  (12i-7s)^2=25+56\alpha(7\alpha-4)
              \equiv 1-\alpha(\alpha-1) \pmod 3 .
\]
The residue $\alpha\equiv2$ would make this square $-1$ modulo three. Thus $3\mid\alpha(7\alpha-4)=6\beta$, contradicting $\beta\notin\tfrac12\Z$.

It remains to read the half-integers in the Kac table. Choose $1\le i\le3$ by the Kac identification. We need $(12i-7s)^2\equiv25\pmod{168}$. Modulo seven this forces $i=1$, and modulo eight and three it says that $s$ is odd and prime to three. Hence the only possible $U$-summands are
\[
                             D_1,\quad D_5,\quad D_7,\quad D_{11}.
\]

\emph{Which of these labels can occur together?}
Write $F_s$ for the free $B$-module on $D_s$ in $\operatorname{Rep}(U)$. We use all right $B$-modules here, a semisimple category by \compref{lem:separable}{238}{Lemma~III.3.3}. We have $F_1=B$. The simple current $D_{11}$ centralizes $B$ since $D_{11}D_7=D_5$ and $b_{1,5}-b_{1,11}-b_{1,7}=-15$, so $F_{11}=P=D_5\oplus D_{11}$ is a local simple current of order two with $h_P=3/2$ by \cite[Theorems 3.65 and 3.68]{CKM}. The other two inductions are
\begin{equation}\label{eq:NSfree}
                 F_5=P\oplus F_3,\qquad F_7=B\oplus F_3 .
\end{equation}
To see this, adjunction gives
\[
       \dim\operatorname{Hom}_B(F_i,F_j)=\delta_{ij}+N_{7j}^{\,i},
\]
where $N$ denotes the fusion coefficients of the $D_s$. Since $D_7\boxtimes_U D_3=D_5\oplus D_7\oplus D_9$, $F_3$ is simple and occurs in both $F_5$ and $F_7$. The other displayed summands occur by restriction of $P$ and $B$. These exhaust the two inductions since $N_{75}^{\,5}=N_{77}^{\,7}=1$, so both endomorphism spaces have dimension two.

Every simple $B$-summand of $V$ must occur in one of $F_1,F_5,F_7,F_{11}$ by adjunction. The common extra summand $F_3$ contains $D_3$, already excluded by the congruence. This leaves exactly the stated possibilities.
\end{proof}

\subsubsection{A sharp dimension threshold for the minimum}\label{sec:primarygap}

We can recognize the two situations above without specifying any fusion rules or bounding the number of simple modules. Put
\[
            u=2\cos(\pi/7),\qquad D=1+2\cos(2\pi/7)=u^2-1 .
\]
These are the Frobenius--Perron dimensions of $M,X$ in \compref{eq:seventhfusion}{144}{(IV.5.26)}. Indeed $u^3-u^2-2u+1=0$, and $(1,u,u^2-1)$ is a positive dimension function on that ring. We have $D^2=u(u+1)$, $D(u^2-u-1)=1$ and $2.24<D<2.25$.

\begin{theorem}\label{thm:minprimarysmall}
Let $V$ be strongly rational. Let $O$ be the simple module indexed by the positive column of Verlinde ratios and $d=\operatorname{FPdim}O$. If $1<d\le D$, then $h_O=h_{\min}(V)<0$ and the lowest space of $O$ is a line.
\begin{enumerate}
\item If $d<D$, then $O^2=1+X$ with $X$ simple and nonvacuum. The graded Virasoro subalgebra of \cref{cor:minprimaryvir} has parameters
\[
             q=2p\pm1,\qquad d=2\cos(\pi/q)<2 .
\]
\item If $d=D$, then $O=JX$ with $J$ invertible, $J^2=1$ (possibly $J=1$), and $M,X$ as in \compref{eq:seventhfusion}{144}{(IV.5.26)}. Either $V$ has the tensor factor $L(-68/7,0)$ and $h_O=-3/7$, or $h_O=-1/14$ and $V$ contains the graded even subalgebra of \cref{prop:NSrecognition}.
\end{enumerate}
In particular the interval $[2,D)$ is excluded. The right endpoint occurs for $L(-68/7,0)$.
\end{theorem}

\begin{proof}
Write $f_Y=\operatorname{FPdim}Y$. Every noninvertible simple has $f_Y\ge\sqrt2$, by looking at $Y^\vee Y$. The module $O$ is self-dual by reality of its column. The eigenvalues $S_{Oi}/S_{0i}$ of multiplication by $O$ are all nonzero by symmetry of $S$ and positivity of the column. Thus its fusion matrix is invertible over $\C$ and we may cancel $O$ in identities in the fusion ring. In particular $gO=O$ for an invertible $g$ implies $g=1$.

\emph{Step 1. At most two nonunit summands.}
For each nonunit simple $Y$ occurring $m$ times in $O^2$, the product $OY$ contains $m$ copies of $O$ by reciprocity. It has at least one other summand, since $OY=mO$ would give $Y=m\mathbf1$ by cancellation. Thus $f_Y\ge m+1/d$. Since
\[
    d^2-1\le D^2-1<\min\{2(2+1/D),\,3(1+1/D)\},
\]
all multiplicities are one and there are at most two nonunit summands.

If $O^2=1+X$, then $h_O\le0$ and $h_X\ge h_O$ by \compref{lem:minprimary}{22}{Lemma~I.3.6}. As $h_X\notin\Z$ by \compref{lem:squarebound}{138}{Lemma~IV.5.8}, we have $3h_X>8h_O$. By \compref{thm:virnegative}{139}{Theorem~IV.5.9}, $d<2$ and $h_O\ne0$ since $p/q\ne2/3$. This gives \textup{(1)} by \cref{cor:minprimaryvir}.

\emph{Step 2. Determine the smaller summand.}
Suppose $O^2=1+M+X$, where $y=f_M\le x=f_X$. Then $y\le(d^2-1)/2<d$. If an invertible $g$ occurred in $OM$, reciprocity would give $M=gO$, contrary to $y<d$. After removing the unique copy of $O$ there remains dimension
\[
                    d(y-1)\le D(D^2-3)/2<2\sqrt2 .
\]
Thus $OM=O+A$ with $A$ simple and noninvertible. In the orthonormal basis of simple classes,
\[
      2=\langle OM,OM\rangle
        =\langle 1+M+X,M^\vee M\rangle
        =1+[M^\vee M:M]+[M^\vee M:X].
\]
Here $[Z:Y]$ is the multiplicity of $Y$ in $Z$. The last two multiplicities sum to one. Since $M^\vee M$ is self-dual, $M,X$ cannot be dual to each other. They must therefore both be self-dual. We have found $1$ and exactly one $T\in\{M,X\}$ in $M^2$. The remaining dimension is at most $y^2-1-y<\sqrt2$, allowing only invertible summands.

If a nontrivial invertible $g$ occurred in $M^2$, it would fix $M$. Hence $g$ permutes the two summands of $OM$. Since it cannot fix $O$, we have $gO=A$. But then
\[
                     OM=O+A=O(1+g).
\]
Cancelling $O$ gives $M=1+g$, impossible for a simple $M$.

\emph{Step 3. The last possible dimension.}
We have proved $M^2=1+T$. If $T=M$, then $y=(1+\sqrt5)/2$ and $f_A=d(y-1)\le D/y<\sqrt2$, contradicting noninvertibility of $A$. Thus $T=X$. Now $x\ge y$ implies $y\ge(1+\sqrt5)/2$, and equality gives the same contradiction for $f_A$. Hence
\[
                 x=y^2-1,\qquad d^2=y(y+1),\qquad
                    (1+\sqrt5)/2<y\le u .
\]
The product $MA$ contains $O$. After removing it the remaining dimension is
\[
                 0<d(y^2-y-1)\le D(u^2-u-1)=1 .
\]
A nonzero object has dimension at least one, so equality holds. Thus $d=D$ and $MA=O+J$ with $J$ invertible. Reciprocity gives $A=JM$, so $O+J=MA=J(1+X)$ and $O=JX$. Dualizing gives $O=J^{-1}X$, whence $J^2O=O$ and $J^2=1$ by cancellation. Substituting in $OM=O+A$ and in $O^2=1+M+X$ gives \compref{eq:seventhfusion}{144}{(IV.5.26)}.

Apply \compref{lem:threeorders}{144}{Lemma~IV.5.13}. In its first case $X$ is from the minimal model factor and has a lowest line. In its second case use \cref{prop:NSrecognition}. Finally \compref{thm:threevir}{145}{Theorem~IV.5.14} and its proof identify $O=X$ for $L(-68/7,0)$.
\end{proof}

\subsubsection{The possible factors at negative minimum weight}

The following four VOAs will occur. In the last row use the even part of the simple Neveu--Schwarz vacuum superalgebra, as in \cref{prop:NSrecognition}. Write $P$ for the specified order-two current when one is needed.
\begin{equation}\label{eq:negativefour}
\begin{array}{c|r|r|c}
 B & c(B)& h_{\min}(B)& P\\ \hline
 L(c_{2,7},0)&-68/7&-3/7&\\
 L(c_{3,7},0)&-25/7&-5/28&\\
 L(c_{4,7},0)&-13/14&-1/14&U_{1,3}\\
 \mathcal S^{\rm even}&-11/14&-1/14&D_5\oplus D_{11}
\end{array}
\end{equation}

\begin{lemma}\label[lemma]{lem:negativefour}
Each $B$ in \eqref{eq:negativefour} has a unique minimizing simple module with one-dimensional lowest space, and
\[
                 \operatorname{Rep}(B)=\mathcal B\boxtimes\mathcal E ,
\]
where $\mathcal B$ has \compref{eq:seventhfusion}{144}{(IV.5.26)} and $\mathcal E$ is nilpotent of Frobenius--Perron dimension $1,2,4,4$, respectively. In the last two rows $P$ belongs to $\mathcal E$ and has lowest weight $5/2,3/2$, respectively.
\end{lemma}

\begin{proof}
First take $U=L(c_{p,7},0)$ with $p=2,3,4,12$. Choose the indices $i=1,3,5$ in the Kac table. The labels $U_{i,1}$ have \compref{eq:seventhfusion}{144}{(IV.5.26)} with $M=U_{5,1}$, $X=U_{3,1}$ by \cite[Section 5.1]{DB}. They centralize the $U_{1,s}$ since
\[
           b_{i,s}-b_{i,1}-b_{1,s}=-(i-1)(s-1)/2 .
\]
Their products $U_{i,s}$ are all the simples without repetition. Thus the tensor product functor gives a braided factorization. In particular both factors are nondegenerate. The second factor has the level-$(p-2)$ fusion rules of $\mathfrak{sl}_2$. For $p=2,3,4$ this proves the category assertion, and the minima follow directly from $|ip-7s|=1$.

For $p=12$ take local modules for \eqref{eq:NSbranches}, which changes only the second factor since $D_1,D_7$ both belong to it. Its new Frobenius--Perron dimension, by \cite[Corollary 3.32]{DMNO}, is
\[
        \frac{\sum_{s=1}^{11}(\sin(s\pi/12)/\sin(\pi/12))^2}
                    {(3+\sqrt3)^2}=4 .
\]
A weakly integral category of dimension four is pointed or has Ising fusion rules. Indeed the squared dimensions are integers, and the rank-two possibility $1,\sqrt3$ contradicts the square of the second label. In the Ising case the adjoint subcategory is pointed, so both possibilities are nilpotent. The calculation of $P$ in Step~6 of \cref{prop:NSrecognition} uses only the restriction $D_1\oplus D_7$ and therefore applies to any simple conformal extension with this restriction.

The unique minimizing $U$-label is $U_{3,5}$. By \eqref{eq:NSfree}, only $P$ and $F_3$ in the second factor contain $D_5$, each once. The latter is not local since $D_3$ and $D_5$ have different twists. Consequently precisely one simple $B$-module contains $U_{3,5}$, with multiplicity one. This proves the last minimum assertion.
\end{proof}

\begin{theorem}\label{thm:seventhsplit}
Let $V$ be strongly rational and suppose that as braided categories
\begin{equation}\label{eq:seventhfactor}
                  \operatorname{Rep}(V)\simeq\mathcal B\boxtimes\mathcal D
\end{equation}
where $\mathcal B$ has \compref{eq:seventhfusion}{144}{(IV.5.26)} and $\mathcal D\simeq\mathcal U\boxtimes\mathcal W$ with $\mathcal U$ unitary up to braided equivalence and without nontrivial invertible objects, and $\mathcal W$ weakly integral.
\begin{enumerate}
\item If $V$ is positive, there is a graded inclusion $U\subseteq H$ of positive strongly rational VOAs with $V\simeq\operatorname{Com}_H(U)$ and $\operatorname{Rep}(H)\simeq\mathcal D$. The VOA $U$ has three simple modules with fusion rules \compref{eq:seventhfusion}{144}{(IV.5.26)}.
\item Otherwise there are a $B$ from \eqref{eq:negativefour} and a positive strongly rational $A$ with $\operatorname{Rep}(A)\simeq\mathcal U\boxtimes\mathcal W'$, $\mathcal W'$ weakly integral, such that
\begin{equation}\label{eq:seventhext}
       V=B\otimes A\qquad\text{or}\qquad
       V=(B\otimes A)\oplus(P\otimes N) .
\end{equation}
The second alternative denotes a simple conformal extension and occurs only with one of the last two rows. Here $N$ is an order-two simple current of $A$ with twist $-1$.
\end{enumerate}
In both cases the minimizing simple module is unique and its lowest space is a line. In \textup{(2)} its lowest weight is $h_{\min}(B)$. Conversely every simple extension of the indicated form in \textup{(2)}, including the tensor products, satisfies \eqref{eq:seventhfactor} with the same $\mathcal U$ in \eqref{eq:complementhyp}. In \textup{(2)}, $\mathcal W$ is weakly group-theoretical if and only if $\mathcal W'$ is.
\end{theorem}

\begin{proof}
Write $h=h_M$, $k=h_X$. By the determinant calculation in \compref{lem:orderloops}{144}{Lemma~IV.5.12}, $a=7h\bmod7$ is an integer residue and $k\equiv-2h\bmod\Z$. The residue $a$ is nonzero by nondegeneracy. We use the spherical structures induced by $V$. Let $J$ be the label of the column of positive ratios in $\mathcal D$. It is invertible by the column norm comparison in the proof of \compref{prop:weakint}{128}{Proposition~II.5.7}. Indeed pseudo-unitarity gives $|d_i|=\operatorname{FPdim}i$ on this factor. Its vacuum column and $J$-column therefore have equal norms after division by their first entries. Unitarity of the normalized modular matrix gives $|S_{0J}|=|S_{00}|$ and hence $\operatorname{FPdim}J=1$. Since the positive character is real, $J$ is self-dual. Its categorical dimension when $\theta_J=-1$ is one, since the ratio at the positive column is $d_J\theta_J^{-2}=1$. The calculation of \compref{eq:sevenmat}{149}{(IV.6.7)} in $\mathcal B$ uses just its fusion rules and twists, so gives the following label for the positive column in the product.
\[
         \begin{array}{c|ccc}
                a&\pm1&\pm2&\pm3\\ \hline
                o&J&JX&JM
         \end{array}
\]
To read the table, set $v=2\cos(2\pi a/7)$ and $d=v/(1+v-v^2)$. For the three columns $\mathbf1,M,X$ in \compref{eq:sevenmat}{149}{(IV.6.7)} the ratios for $M$ are $d,-v,1/(vd)$, respectively. The ratios for $X$ are their squares minus one. Thus the desired column is the one whose ratio for $M$ exceeds one. In the last two columns the twist of $o$ is nontrivial since $\theta_J^4=1$, so $h_o=h_{\min}(V)<0$ by \compref{lem:minprimary}{22}{Lemma~I.3.6}.

\emph{Step 1. Positive realizations.}
If $o=J$, it is the unit by \compref{thm:unitary}{129}{Theorem~II.5.8} applied to the pointed subcategory, since $h_o\le0$. Thus all categorical dimensions are positive.

Let $\mathcal C$ be the integer-spin subcategory in the module category of $L_5(\mathfrak{sl}_2)$. We show that $\mathcal B$ with positive dimensions is $\mathcal C$ or $\mathcal C^{\rm rev}$ as a ribbon category. By \cite[Section 4.3]{Ostr3} the three underlying fusion categories with these rules are Galois conjugate. A pivotal structure is unique when it exists, since the fusion rules force every tensor automorphism of the identity to be trivial. The dimension of $M$ is a root of the irreducible cubic $x^3-x^2-2x+1$. Its three roots occur on the three conjugates, and only $\mathcal C$ has positive dimensions on both $M$ and $X$.

The current of label five in $L_5(\mathfrak{sl}_2)$ has twist $i$ and precisely the even labels in its centralizer by the conformal weights $j(j+2)/28$. Thus $\mathcal C$ is nondegenerate. A braiding on its underlying fusion category gives a fully faithful braided functor by half-braidings to
\[
              Z(\mathcal C)\simeq\mathcal C\boxtimes\mathcal C^{\rm rev}
\]
by \cite[Proposition 3.7]{DGNO}. The least nontrivial simple dimension is $\dim M=2\cos(\pi/7)>1$. A simple of this dimension in the product has just one nonunit component. Since $M$ generates, the image is one of the factors, and the pivotal structure fixes the twist.

In particular $\mathcal B$ is unitary up to braided equivalence. Thus $V$ is positive by \cref{lem:unitaryfactor} with $\mathcal B\boxtimes\mathcal U$. Both possibilities have positive strongly rational realizations. For $\mathcal C$ glue the two pointed factors of $L_5(\mathfrak{sl}_2)$ and $L_1(\mathfrak e_7)$ of opposite twists $i,-i$, as in \cite[Remark 3.12]{MR}. For $\mathcal C^{\rm rev}$ use the full reverse of $L_5(\mathfrak{sl}_2)$, realized by \cite[Theorem 5.7]{DLRW} and \cref{rem:reverse}, and $L_1(\mathfrak{sl}_2)$. In both cases the pointed factors are ribbon reverses by the classification of pointed categories, and the diagonal extension argument of \cref{thm:fibsplit} gives a strongly rational realization. It is positive by \compref{thm:threevir}{145}{Theorem~IV.5.14} and its twists. Glue $V$ to the realization of $\mathcal B^{\rm rev}$ by the same argument. This gives $H$ and the required coset, with $H$ positive by \cref{lem:unitaryfactor}.

\emph{Step 2. The two negative columns.}
For $o=JM$ we have $(JM)^2=V+X$ and $\operatorname{FPdim}JM=2\cos(\pi/7)$. By \cref{cor:minprimaryvir} and \compref{thm:virnegative}{139}{Theorem~IV.5.9} we have $q=7$ and $p=3$ or $4$. For $p=3$ this gives a tensor product, and for $p=4$ the allowed summands over the Virasoro algebra are the vacuum and $U_{1,3}$.

For $o=JX$ apply \compref{lem:threeorders}{144}{Lemma~IV.5.13}. Its first case gives the tensor factor at $(2,7)$ and its second gives precisely the hypotheses of \cref{prop:NSrecognition}. This completes the list of the possible $B$ and the restrictions on their summands in $V$.

\emph{Step 3. The complementary category.}
Put $A=\operatorname{Com}_V(B)$. Only the vacuum and possibly the simple current $P$ occur on the $B$ side, so \cref{thm:solvcoset} gives strong rationality of $A$. When $P$ occurs, the algebra $B\otimes A$ is the fixed algebra of the involution negating the $P$-summands. By the fixed-point calculation in \compref{thm:index}{239}{Theorem~III.3.5}, the odd summand is a single order-two simple current $P\otimes N$. The integral grading forces $\theta_N=-1$. This gives \eqref{eq:seventhext}.

In either direction start with \eqref{eq:seventhext} and use \cref{lem:negativefour}. The factor of $\operatorname{Rep}(B)$ with \compref{eq:seventhfusion}{144}{(IV.5.26)} is unchanged by taking local modules. This factor is not pseudo-unitary. Indeed the weights of its generator $U_{5,1}$ give $7h_M\equiv6p\bmod7$ with $p=2,3,4,12$, hence $7h_M\not\equiv\pm1$. Its pivotal structure is unique, and the only pseudo-unitary choices in the table above have $a=\pm1$. Thus in the forward direction the factor cannot lie in the pseudo-unitary complement $\mathcal D$, since the positive spherical structure of \cite[Proposition 8.23]{ENO1} would restrict to it. Its generator has Frobenius--Perron dimension $2\cos(\pi/7)$. This is the least dimension of a nontrivial simple object in $\mathcal B$, attained only by $M$. Thus the generator is $M$ tensored with an invertible object of the complement. Writing the generator as $M\boxtimes g$, its square contains the unit, so $g^2=\mathbf1$ and the other summand is $X\boxtimes\mathbf1$. The product with this summand contains $X\boxtimes\mathbf1$ by \compref{eq:seventhfusion}{144}{(IV.5.26)}, forcing $g=\mathbf1$.

It follows that $\mathcal D$ is $\mathcal E\boxtimes\operatorname{Rep}(A)$ in the tensor product case and the local modules in this category for $\mathbf1\oplus(P\otimes N)$ otherwise. We show that the factor $\mathcal U$ passes in both directions. For tensor products, the first two rows of \eqref{eq:negativefour} have $\mathcal E$ pointed. In the last two, $\mathcal E$ is pointed or Ising. Any such factor in $\mathcal U\boxtimes\mathcal W$ lies in $\mathcal W$. Indeed all invertibles do, and a simple of dimension $\sqrt2$ in an Ising factor has a square consisting of two distinct invertibles. Its $\mathcal U$-component therefore has square supported on the unit, so is invertible. This proves the assertion for tensor products by taking centralizers.

In the extension case let $J_*$ be the free module on $P\boxtimes\mathbf1$, equivalently on $\mathbf1\boxtimes N$. It is a nontrivial invertible of $\mathcal D$ by adjunction. Induction gives a braided equivalence of centralizers
\begin{equation}\label{eq:fermcentralizers}
       \{N\}'_{\operatorname{Rep}(A)}
            \simeq \{J_*\}'_{\mathcal D},\qquad
       Z\longmapsto\operatorname{Ind}(\mathbf1\boxtimes Z).
\end{equation}
Indeed these objects centralize the extending current and induce local modules. The functor is fully faithful since in free-module adjunction the second summand has first label $P\ne\mathbf1$. It lands in the indicated centralizer by the first description of $J_*$. Both centralizers have Frobenius--Perron dimension $F(A)/2$ by \cite[Theorem 3.14]{DGNO} and \compref{thm:index}{239}{Theorem~III.3.5}, since $\operatorname{FPdim}\mathcal E=4$. This proves essential surjectivity. The factor $\mathcal U$ on either side centralizes the indicated current and splits off on the other side by \cite[Theorem 3.13]{DGNO}.

Now the extension object is supported on $\mathcal E\boxtimes\mathcal W'$ because $N$ lies in $\mathcal W'$. Hence $\mathcal W$ is obtained from $\mathcal E\boxtimes\mathcal W'$ by the same operation, with no $\mathcal U$ factor. We have
\[
     \operatorname{FPdim}\mathcal W=
     \frac{\operatorname{FPdim}\mathcal E\cdot\operatorname{FPdim}\mathcal W'}{d^2},
       \qquad d=1,\ 2
\]
for the tensor product and extension respectively. Thus weak integrality passes in either direction since these dimensions are algebraic integers. In particular $A$ is positive by \cref{lem:unitaryfactor}. The equivalence for the weakly group-theoretical property follows from \cite[Proposition 4.56]{DGNO} and \cite[Proposition 4.1]{ENO} as in the proof of \compref{prop:wgtcover}{249}{Proposition~IV.4.3}. Indeed $\mathcal E$ is nilpotent, and in the second case the extending current has trivial self-braiding by commutativity, giving a Tannakian subcategory. Conversely the extensions are strongly rational by \cite[Theorem 4.10]{CMSY}.

It remains to check the minimum in the extension case. By \compref{prop:interregular}{238}{Proposition~III.3.4} the effective charge is unchanged, hence the minimum is unchanged. In $B\otimes A$ it occurs only in the module $B^o\otimes A$ from \cref{lem:negativefour}, with a one-dimensional lowest space. The order-two current acts freely on this label because $N\ne A$. The free module on this label has a one-dimensional endomorphism algebra by adjunction, so is simple. At least one simple $V$-module attains the unchanged minimum. It must contain this label, so by adjunction it is the free module. This proves locality and uniqueness at the same time. The other summand on restriction has strictly larger lowest weight since $N$ is nontrivial and $A$ is positive. Thus the lowest space is still a line.
\end{proof}

\subsection{Effective classification with additional factors}\label{sec:productlist}

\begin{theorem}\label{thm:fiblist}
Consider regular VOAs $V$ of CFT type with a braided equivalence
\begin{equation}\label{eq:listproduct}
         \operatorname{Rep}(V)\simeq
                   \mathcal B\boxtimes\mathcal U\boxtimes\mathcal W .
\end{equation}
Take $\mathcal W$ weakly group-theoretical. Allow $\mathcal U$ to be trivial, a pseudo-unitary category with the Fibonacci rules or \compref{eq:seventhfusion}{144}{(IV.5.26)}, or the product of two braided equivalent pseudo-unitary Fibonacci categories. Allow the following choices of $\mathcal B$.
\begin{enumerate}
\item $\mathcal F_-^{\boxtimes m}\boxtimes\mathcal F_+^{\boxtimes p}$ for arbitrary $m,p\ge0$.
\item A non-pseudo-unitary factor with \compref{eq:seventhfusion}{144}{(IV.5.26)}.
\end{enumerate}
Given a rational upper bound on $c_{\rm eff}(V)$ and an integer upper bound on the number of distinct lowest weights modulo $\Z$, one can list these VOAs up to isomorphism with all the data of \compref{thm:arithmetic}{214}{Theorem~IV.2.1}. Given an entry of a list produced by \compref{thm:arithmetic}{214}{Theorem~IV.2.1}, one can decide whether it admits \eqref{eq:listproduct}, also for specified choices of the rules and the integers $m,p$.

For the strongly rational members, a rational upper bound on $c(V)$ can replace the bound on $c_{\rm eff}(V)$ if we keep the bound on the number of residues and also bound $m+p$ in \textup{(1)}. Alternatively, a rational upper bound on $c(V)$ and an integer rank bound suffice to list all the strongly rational members of both families.
\end{theorem}

A bound on $c(V)$ and the number of residues alone would not suffice in \textup{(1)}. For $V=Y^{\otimes m}$ with $m\ge1$, we have $c(V)=-22m/5$ and $r(V)=2^m$, while the lowest weights $-j/5$ for $0\le j\le m$ give at most five residues. Without self-contragredience even $c(V)=6$ and rank four allow infinitely many examples in \textup{(1)} with $m=p=0$ and pointed module category (\compref{prop:shiftfamily}{195}{Proposition~III.4.21}).

\begin{proof}
We first work with strongly rational VOAs, given upper bounds $C,r$ on effective central charge and rank. We may take $C\ge0$. In \textup{(1)} we have $2m+3p\le5C$ by \cref{thm:fibpower}. To turn a bound on $c(V)$ into one on $c_{\rm eff}(V)$, add $24m/5+6p/5$ in \textup{(1)} or $72/7$ in \textup{(2)} by \cref{thm:fibpower,thm:seventhsplit}. In \textup{(1)} use $24(m+p)/5$ if only the sum is bounded. A rank bound supplies such a bound since $2^{m+p}\le r(V)$. The possible $\mathcal U$ are unitary up to braided equivalence by \cref{thm:fibsplit,thm:seventhsplit}. Indeed the pivotal structure is unique for either ring, so pseudo-unitarity gives positive dimensions. Thus \eqref{eq:complementhyp} applies. In all cases there is a unique minimizing module with a one-dimensional lowest space, by \cref{lem:unitaryfactor,thm:fibpower,thm:seventhsplit}. We can therefore compute an integer upper bound $M$ for $F(V)$ from $C,r$ by \compref{thm:onemin}{190}{Theorem~III.4.16}\textup{(2)} with the trivial subcategory, since the number of residues is at most $r$.

\emph{Step 1. List the positive members.}
These have $\mathcal B$ trivial since positive dimensions restrict to every fusion subcategory. For $\mathcal U$ trivial use \compref{thm:wgt}{248}{Theorem~IV.4.1}. Otherwise choose one positive strongly rational realization $U$ of each possible ribbon reverse of $\mathcal U$. For each individual factor we can find these by \compref{thm:rankthree}{145}{Theorem~IV.6.1} with increasing integer charge bounds, using the fusion rules and twists to distinguish them. For the product take the tensor square of the realization of one reverse factor. Existence and sufficiency of these tests follow from \cref{thm:fibsplit} and Step~1 of \cref{thm:seventhsplit}.

Apply \cref{cor:coscandidates}\textup{(2)} to each $U$ with bounds $C,r$. Every coset on the resulting list is regular by \cref{thm:twocoset}. Thus the search for \compref{eq:finitegap}{44}{(I.5.15)} terminates on every entry. As in the proof of \cref{cor:coslist}, compute the $C_2$-dimension, identify the coset on the corresponding list of \compref{thm:arithmetic}{214}{Theorem~IV.2.1} and impose the actual bounds.

\emph{Step 2. List the nonpositive members.}
Take the positive strongly rational $A$ from Step~1 with the prescribed type of $\mathcal U$, using charge and rank bounds $C,4M$. Indeed effective charge is additive on tensor products and is unchanged by conformal extension by \compref{prop:interregular}{238}{Proposition~III.3.4}. In \textup{(1)} the rank identity from \eqref{eq:fibstable} is $r(V)=2^{m+2(p-d)}r(A)$, so $r(A)\le r(V)$. In \textup{(2)} the extension object has dimension at most two, so \compref{thm:index}{239}{Theorem~III.3.5} suffices.

For a fixed Virasoro minimal model of parameters $a,b$ use \compref{thm:arithmetic}{214}{Theorem~IV.2.1} with the bound $(a-1)(b-1)/2$ on its $C_2$-dimension from the singular vector \cite[Theorem 4.2.1 and Proposition 4.3.2]{GKvac}. Indeed the vacuum singular vector at level $(a-1)(b-1)$ makes the $(a-1)(b-1)/2$-th power of the class of $\omega$ vanish. Select the VOA generated by its conformal vector at the specified charge by checking the span of Virasoro words through a known strong generating bound. The simple quotient is unique.

In \textup{(1)} enumerate even codes and the homomorphisms to the simple currents satisfying \eqref{eq:wordtwist}, and form \eqref{eq:fibcode}. In \textup{(2)} use the models in \eqref{eq:negativefour}. For the last row take the simple conformal extensions with restriction \eqref{eq:NSbranches}. The proof of \cref{lem:negativefour} works for every such extension and identifies $P$ by restriction. Now form the tensor products and extensions of \eqref{eq:seventhext}. In both cases use \compref{thm:extlist}{245}{Theorem~IV.3.6} at each extension, keeping exactly the indicated decompositions by the multiplicity calculation there. By \cref{thm:fibpower,thm:seventhsplit} the prescribed categories occur and these constructions exhaust the list. Remove repetitions by the isomorphism test and impose the actual bounds.

\emph{Step 3. Lift the factors across a change of conformal vector.}
Let $V$ now be regular of CFT type and recall the correction in \compref{eq:correction}{46}{(I.6.1)} and \compref{prop:regreduction}{46}{Proposition~I.6.2}. Take $a\in V_1$ with $2a_1 v=L(1)v$ for $v\in V_1$ and put
\[
 \Omega=\omega+Ta,\qquad \sigma=e^{2\pi i a_0},\qquad U=(V^\sigma,\Omega).
\]
The corrected fixed algebra $U$ is strongly rational, with the same effective charge, and $r(U)=(\ord\sigma)^2 r(V)$. If $\sigma\ne1$, then $V=U\oplus J$ with $J$ the order-two current of half-integral, nonintegral $\Omega$-weights. We claim that the categorical condition in the theorem is equivalent for $V$ and $U$. It suffices to consider $\sigma\ne1$. In this case $\mathbf1,J$ generate a Tannakian subcategory, since the self-braiding of $J$ is trivial by commutativity and the product $J\boxtimes J\to\mathbf1$ is an isomorphism. This uses the braiding alone. The local modules for $\mathbf1\oplus J$ give $\operatorname{Rep}(V)$ by \compref{cor:regcat}{165}{Corollary~III.2.2} and its proof.

If $\operatorname{Rep}(U)$ has the chosen factors $\mathcal B,\mathcal U$, then $J$ belongs to the centralizer of their product since these factors have no nontrivial invertibles. Taking local modules preserves these factors. On its centralizer the neutral component of de-equivariantization is weakly group-theoretical if and only if the centralizer is. Indeed use \cite[Proposition 4.56]{DGNO} and closure under quotients, subcategories, group extensions and equivariantization \cite[Proposition 4.1]{ENO}.

Conversely we lift the generating labels to simples of $U$ centralizing $J$. Each simple of $V$ has two such lifts $Y,JY$, which are distinct. The multiplicity in a product downstairs is the sum of the two multiplicities at these lifts upstairs. In the Fibonacci case take a lift $Y$ of the nonunit label. By the free action and \compref{eq:reginduce}{163}{(III.2.2)},
\[
         Y^2=B+C Y,\qquad B,C\in\{\mathbf1,J\}.
\]
Replace $Y$ by $CY$ to get $C=\mathbf1$. Now $Y^\vee=BY$. Squaring this dual gives both $B+Y$ and $B+BY$, so $B=\mathbf1$ by freeness.

For \compref{eq:seventhfusion}{144}{(IV.5.26)} take a lift $m$ of $M$ and choose the lift $x$ of $X$ in its square. Thus
\[
         m^2=B+x,\qquad mx=Cm+Dx,\qquad B,C,D\in\{\mathbf1,J\}.
\]
We have $m^\vee=Bm$, hence $x^\vee=x$. Comparing the $x$-terms in the dual of $mx$ gives $B=\mathbf1$. Replace $m$ by $Dm$ to arrange $D=\mathbf1$. Comparing $m^2x$ with $m(mx)$ gives $x^2=C+Cx+Cm$. Since $x$ is self-dual, $C=\mathbf1$.

For either set of rules the lifted labels form a fusion subcategory mapped equivalently onto the given factor by braided induction, since their images are simple and distinct. Lift each of the chosen factors in this way. The lifts centralize one another since induction sends their double braidings to the identity and is faithful. Faithfulness also follows by restricting an induced morphism to the unit summand. The lifted factors are nondegenerate and hence split off by \cite[Theorem 3.13]{DGNO}. Their pseudo-unitarity is unchanged under equivalence. The assertion on centralizers proves the claim.

\emph{Step 4. Return to the given bounds.}
The unique minimizing module with lowest space a line for $U$ gives the same property for $V$ by \compref{eq:regtrace}{163}{(III.2.3)}. Indeed at the vacuum insertion each character of $V$ is a sum of characters of $U$ over a single orbit translated by the same simple current. The sums are disjoint. One must contain the unique minimizing label of $U$ because the effective charges agree. Thus from $C$ and the number of residues we can compute a rank bound $r$ by \compref{thm:onemin}{190}{Theorem~III.4.16}\textup{(2)} with the trivial subcategory. For $U$ we may use $C,4r$. On the resulting strongly rational list take a common integer bound $D\ge1$ for $\dim R_U$ and use $B_D$ from \compref{eq:BD}{43}{(I.5.13)}. Then
\[
                        \dim R_V\le D^{B_D+1}.
\]
Indeed $C_2(V)$ contains $C_2^U(U)$ and also $C_2^U(J)$ if the second summand is present, where the superscript specifies the acting VOA. Both summands are included in the same sum in \compref{eq:cn}{39}{(I.5.6)} for $n=2$ and the identity automorphism of $U$. The conformal shift leaves all these subspaces unchanged. Apply \compref{thm:arithmetic}{214}{Theorem~IV.2.1}. Test the categorical condition by computing the corrected $U$ and comparing with the strongly rational list. The correction is found by the displayed linear system in Step~3. One obtains a presentation for $U$ by the same kernel and finite-gap calculations, using \compref{eq:newone}{46}{(I.6.2)} and the weight comparison in \compref{thm:arithmetic}{214}{Theorem~IV.2.1} to compute each requested space. This also decides membership for any given entry by taking its effective central charge and rank as bounds.
\end{proof}

\begin{corollary}\label[corollary]{cor:effectivegenus}
Let $c$ be rational and let $\mathcal C$ be a modular tensor category specified by fusion rules, associativity and braiding matrices and twists over the algebraic numbers. Suppose $\mathcal C$ has rank at most three, is weakly group-theoretical or satisfies the categorical hypotheses of \cref{thm:fiblist}. One can compute the entire bulk genus of strongly rational VOAs with these data up to isomorphism. In particular one can decide existence and uniqueness. A factorization of $\mathcal C$ need not be supplied.
\end{corollary}

\begin{proof}
Take the union of the lists of \compref{thm:wgt}{248}{Theorem~IV.4.1}, \compref{thm:rankthree}{145}{Theorem~IV.6.1}, and \cref{thm:fiblist} with upper charge bound $\max(c,0)$ and rank bound $\rank\mathcal C$. Keep the strongly rational members of charge $c$, test ribbon equivalence by \compref{thm:algcat}{224}{Theorem~IV.2.9} and remove repetitions.
\end{proof}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\noindent\textbf{Funding.} This research received no funding.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Use of generative AI.} The author used ChatGPT Astra6.3 to assist with mathematical arguments, computations, literature searches, and the preparation and revision of the manuscript. For the second version of the original preprint, OpenAI Codex assisted with new arguments, source checks, computations and editing. OpenAI Codex also assisted in dividing that preprint into articles, revising arguments and exposition, and preparing the present manuscript. The author has not yet been able to understand this paper.

\renewcommand{\bibpreamble}{%
\noindent For works listed with an arXiv identifier, references to numbered statements, equations and pages use the version indicated here.\par\smallskip}

\end{document}